%% file: main.tex
\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
 pdfauthor={Haibo Lu},
 pdftitle={A spatial criterion for null controllability of Grushin heat flow at the minimal time},
 pdfsubject={Degenerate parabolic equations with measurable strip observations},
 pdfkeywords={Grushin operator, observability, minimal time, spherical moments}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\sphere}{\mathbb S^{n-1}}
\newcommand{\Tmin}{T_{\min}}
\newcommand{\la}{\lambda_0}
\newcommand{\cost}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathcal E}
\newcommand{\PP}{\mathcal P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\ang}{\vartheta}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\step}[2]{\par\smallskip\noindent\textbf{Step #1. #2.}\enspace}
\newcommand{\partproof}[1]{\par\smallskip\noindent\textbf{(#1)}\enspace}
\newcommand{\clause}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\begin{document}
\title[Null controllability of Grushin heat flow]{A spatial criterion for null controllability of Grushin heat flow at the minimal time}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\begin{abstract}
We consider Grushin heat flow on $\R^n\times\R^m$ with diffusivity
$|x|^{2\gamma}$ in the second factor, $\gamma>1$, and control on a
measurable strip $\omega\times\R^m$. We characterize null
controllability at each prescribed positive time.
At dyadic scales $N$ we compute integers $b_N$ from polynomial moments
of $\omega$ on a shrinking annulus. For thick $\omega$ the minimal time
is $\limsup b_N/N$, and control at time $T$ is possible exactly when
$b_N-NT$ is bounded above. A refinement gives an asymptotic equivalent
for the squared control cost near a positive unattained minimal time.
For $n\ge2$ we characterize angular data preserving control between
any two thick sections. Under bounds on angular integrals of squared
polynomials we classify measurable degrees of agreement ensuring
transfer at all positive times for $n\ge3$.
For $n\ge2$ we construct open sections whose angular moments
through increasing degrees equal a common smooth fraction times
spherical area moments. Only one attains their common minimal time.
\end{abstract}
\maketitle
\input{introduction}

\input{spatial}

\input{heat}

\input{comparison}

\input{fractions}

\input{transfer}

\input{sharpness}
\appendix
\input{bounded}

\input{oscillator}
\input{arithmetic}
\input{separation}
\input{interpolation}
\section*{Declaration of AI use}
OpenAI Codex was used extensively to assist with developing and checking
mathematical arguments, searching the literature, drafting and revising
the manuscript, and preparing and running reproducibility checks.
The mathematical conclusions rest on the arguments presented in the paper.
The author takes responsibility for the manuscript.

\input{references}
\end{document}

%% file: introduction.tex
\section{Introduction}

For a measurable set $\omega\subset\R^n$ we consider the equation
\begin{equation}\label{eq:pde}
 \partial_t u+\A u=\ind_\omega(x)v,\qquad
 \A=-\Delta_x-|x|^{2\gamma}\Delta_y,\qquad
 (x,y)\in\R^n\times\R^m,\quad \gamma>1 .
\end{equation}
Here $n,m\ge1$ and $\A$ is the nonnegative form realization. The
control acts at all $y$. The degeneracy at $x=0$ allows a large
transverse frequency to persist near the origin. Even for thick
sections in dimension $n=1$, the volume near zero matters for
control in finite time \cite[Theorem~1.4]{HWY}. For $n\ge2$ the
directions observed at a given radius also matter.

For $T>0$, null controllability means that every $L^2$ initial state
can be driven to zero by a control in space-time $L^2$ on $(0,T)$.
We denote by $\cost_\omega(T)$ the supremum over unit initial states of
the \emph{squared} least norm of such a control, allowing $+\infty$.
We write
\[
 \Tmin(\omega)=\inf\{T>0:\cost_\omega(T)<\infty\},\qquad
 \inf\varnothing=+\infty.
\]
A positive finite minimal time is \emph{attained} if control is
possible at that time. A set $\omega$ is thick if
$\inf_z|\omega\cap B_R(z)|>0$ for some $R>0$.

\subsection{A spatial test at a specified time}
We give a criterion in terms of integrals of polynomials over
$\omega$ in annuli about zero. All the polynomials to be integrated
can be specified before $\omega$ is known. The integer computed from
these integrals at one scale measures time in units of $1/N$, where
$N$ ranges over $2,4,8,\ldots$. Put
\begin{equation}\label{eq:parameters}
 p=1+\gamma,\qquad a=2/p,\qquad \alpha=1-a,\qquad
 s=1+\alpha,\qquad \kappa=2/\alpha.
\end{equation}
The test uses angular degree at most $2N$. For closer approximation
of the cost we allow degree $2Q$ with $Q\ge N$ dyadic. Define
\begin{equation}\label{eq:rings}
 \begin{gathered}
 d_{N,Q}=\lceil N Q^\alpha\rceil,\qquad
 R_{N,Q}=\max\{2^j:j\in\Z,\ 2^j\le (N Q^\alpha)^{1/p}/(16\sqrt N)\},\\
 S_{N,Q}=\{x:2^{-20d_{N,Q}}R_{N,Q}<|x|\le R_{N,Q}\}.
 \end{gathered}
\end{equation}
We omit the second index when $Q=N$. Thus $d_N=\lceil N^s\rceil$
and $R_N\asymp N^{-\alpha^2/2}$.

\begin{mainthm}\label{thm:fixed}
For each dyadic $N$ there is a finite arithmetic and sign test
which assigns $b_N(\omega)\in\{0,\ldots,N^2\}$ to every measurable
$\omega$. Its input consists of $O(N^{n-1}d_N^2)$ normalized polynomial
moments on concentric subannuli of $S_N$. Then, for every $T>0$,
\begin{equation}\label{eq:criterion}
 \cost_\omega(T)<\infty
 \quad\Longleftrightarrow\quad
 \omega\text{ is thick and }\ \sup_N\big(b_N(\omega)-NT\big)<\infty .
\end{equation}
In particular, for thick $\omega$,
\begin{equation}\label{eq:tmin}
                  \Tmin(\omega)=\limsup_N b_N(\omega)/N .
\end{equation}
On compact subintervals of $0<T<\infty$, for fixed thick $\omega$,
\begin{equation}\label{eq:envelope}
  1+\log(1+\cost_\omega(T))
       \asymp 1+\sup_N \big(b_N(\omega)-NT\big)_+ .
\end{equation}
The comparison includes infinite values.

Suppose now that $T_*=\Tmin(\omega)$ is positive, finite and
unattained. Fix $0<\nu<\alpha/a$ and take $Q$ to be the largest
dyadic number at most $N^{1+\nu}$. The same calculation at this
resolution gives nonnegative numbers $U_N(\omega,T)$ such that
\begin{equation}\label{eq:equivalent}
          \cost_\omega(T)\sim \sup_N U_N(\omega,T)
                         \qquad(T\downarrow T_*).
\end{equation}
The input at $N$ consists of $O(Q^{n-1}d_{N,Q}^2)$ moments in
$S_{N,Q}$. The outer radius still tends to zero.

For fixed $n,\gamma$ both calculations take polynomially many
operations per scale. Absolute errors at most $2^{-C d_{N,Q}}$
in the moments suffice, with $C=C(n,\gamma)$ sufficiently large.
One can instead use polynomially many adaptively chosen intersection
volumes with semialgebraic sets in $S_{N,Q}$. The same conclusions
hold for tests using polynomially many bit operations on dyadic
readings and parameter approximations. The individual integers
can change under rounding.
\end{mainthm}

The binary test in Appendix~\ref{sec:binarydata} may also change
the annuli in \eqref{eq:rings}. It uses rational $\nu$ for
\eqref{eq:equivalent}.
Construction~\ref{con:test} uses polynomials in the squared radius
on $40d_{N,Q}$ subannuli. Its sign tests cover a continuum of
frequencies without spectral data. The count excludes data acquisition.
In general, boundedness in \eqref{eq:criterion} still involves
infinitely many scales.

A simpler statistic distinguishes the three possibilities for the
infimum. For a thick set define
\begin{equation}\label{eq:volume}
 D(\omega)=\limsup_{r\downarrow0} r^\kappa
        \log\frac{|B_r(0)|}{|\omega\cap B_r(0)|}.
\end{equation}
Then $D(\omega)$ and $\Tmin(\omega)$ are simultaneously zero, finite
positive or infinite. We prove this and give a formula for the
infimum in terms of individual eigenspaces in
Proposition~\ref{prop:rate}. At equality in time, superpositions of
different energies can change the conclusion.

\subsection{What angular data determine}
Suppose now that $n\ge2$. Let $\sigma$ be probability area on
$\sphere$, and let $\PP_k$ consist of restrictions to the sphere of
real polynomials of degree at most $k$. We take $\PP_\infty$ to be
the union of the finite spaces. The angular data may have
nonuniform accuracy. Let $k(r)\le k'(r)$ take values in
$\{0,1,\ldots,\infty\}$ and let $0\le\epsilon(r)\le1$, all measurable
near zero.

We compare two sections $q_i=\ind_{\omega_i}$. They agree to the
specified accuracy if, for almost every sufficiently small $r$, they
have the same fraction $w(r)=\int q_i(r\ang)\dd\sigma(\ang)$ and
\begin{equation}\label{eq:schedule}
 \begin{aligned}
 L_r(P)&=\int_{\sphere}(q_1-q_2)(r\ang)P(\ang)\dd\sigma(\ang),\\
 L_r(P)&=0 &&(P\in\PP_{k(r)}),\\
 |L_r(P)|&\le\epsilon(r)w(r)\|P\|_\infty &&(P\in\PP_{k'(r)}).
 \end{aligned}
\end{equation}
When does this agreement preserve control between any two thick
sections? Only $k,k',\epsilon$ are prescribed. The fraction and
common moments may vary with the pair.

\begin{mainthm}\label{thm:transfer}
Let $n\ge2$ and $T>0$. The following conditions are equivalent.
\begin{enumerate}
\item For every pair of thick sections satisfying \eqref{eq:schedule},
control at $T$ for one implies control at $T$ for the other.
\item Every such pair with common minimal time $T$ has the same
attainment decision.
\item For every positive integer $B$ there is a positive integer $K$
such that, for all sufficiently large dyadic $N$, all the linear
programs of Construction~\ref{con:lp} with parameters $N,T,B,K$
are infeasible.
\end{enumerate}
For fixed $N,T,B,K$ the list is finite. Condition~\textup{(3)}
at fixed $T$ involves countably many lists. The only inputs from
\eqref{eq:schedule} are radial volumes of sets specified by an
interval, two capped degrees and a rounded tolerance. For fixed
$n,\gamma,T,B,K$ one may use rational programs of total bit length
at most $2^{N^C}$ per list, excluding the cost of supplying the volumes.
\end{mainthm}

We first compare sections on one annulus with full observation
elsewhere. Theorem~\ref{thm:fixed} identifies which other scales
we must check to retain control on one side. If transfer fails,
for any $\Psi(M)\to\infty$ we can choose a fixed pair so that
on the failing section $q_-$ the supremum $G_M(q_-,T)$ of costs
over transverse frequencies $M\le|\xi|^a\le2M$ is eventually at
most $\Psi(M)$ (Proposition~\ref{prop:join}).

\subsection{A sharp degree under bounds on angular integrals}
Theorem~\ref{thm:transfer} allows arbitrary angular concentration.
We now compare the observed integral of $|P|^2$ with
$w(r)\int |P|^2\dd\sigma$ up to a growing factor. Set
$Y=r^{-\kappa}$ and assume for large $Y$
\begin{equation}\label{eq:allowance}
 1\le V(Y)\le C Y,\qquad V(Y)\uparrow\infty,\qquad
 V(2Y)\le C V(Y).
\end{equation}
Let $L$ be a locally bounded integer-valued measurable function
with $L(Y)\ge cY^{1/s}$ for some $c>0$ and all large $Y$. Consider thick sections
$q=\ind_\omega$ satisfying, for almost every small $r$,
\begin{equation}\label{eq:distortion}
 \e^{-V(Y)}w(r)\int |P|^2\dd\sigma
 \le\int q(r\ang)|P(\ang)|^2\dd\sigma(\ang)
 \le \e^{V(Y)}w(r)\int |P|^2\dd\sigma,\qquad P\in\PP_{L(Y)} .
\end{equation}
Here $w(r)$ is the observed fraction. This is a finite family
of matrix inequalities at each radius. Even with arbitrarily
slow growth in \eqref{eq:allowance}, the required degree of
agreement can tend to infinity.

To distinguish cancellation from poor observation on a single
eigenspace, take the Fourier transform in $y$ at frequency $\xi$.
By dilation the generator is $XH$ with $X=|\xi|^a$ and
$H=-\Delta_z+|z|^{2\gamma}$. For $X>0$, the quotient in the
observability inequality on a unit vector $f$ of energy $\lambda$
is
\begin{equation}\label{eq:singleintro}
 \frac{2\lambda X\e^{-2\lambda TX}}
 {(1-\e^{-2\lambda TX})\int_{\sqrt X\omega}|f|^2\dd z}.
\end{equation}
We allow any vector in the entire eigenspace.

For a measurable degree $k(Y)\in\{0,1,\ldots,\infty\}$ put
\[
 E_c(U)=\{Y\in[U,2U]: k(Y)<c V(Y)^{1/s}\}.
\]
The condition on its Lebesgue measure will be
\begin{equation}\label{eq:exception}
 \text{for every $A>0$ there is $c>0$ such that}\quad
        |E_c(U)|\le\e^{-A U}\qquad(U\text{ sufficiently large}).
\end{equation}
For nondecreasing $k$ this is equivalent to
\begin{equation}\label{eq:degree}
             \liminf_{Y\to\infty} k(Y)V(Y)^{-1/s}>0.
\end{equation}
Indeed if the ratio tends to zero along a sequence $Y_j$, then
$[Y_j/2,Y_j]\subset E_c(Y_j/2)$ eventually for every $c>0$, by
doubling. The reverse implication follows by taking $E_c(U)$ empty.

\begin{mainthm}\label{thm:sharp}
Let $n\ge2$ and fix $V,L$ as in \eqref{eq:allowance}--\eqref{eq:distortion}.
We compare pairs of thick sections satisfying \eqref{eq:distortion}
whose angular moments agree exactly through degree $k(Y)$ for
almost every small $r$, including their fractions.
\begin{enumerate}
\item Under \eqref{eq:exception} the squared costs are comparable on
compact positive time intervals, including infinite values.
The constants may depend on the pair and the interval.
Thus control transfers at any given time. Of the two inequalities
in \eqref{eq:distortion}, only the lower one is needed.
\item Suppose $n\ge3$, $k$ is finite and nondecreasing, and
\eqref{eq:degree} fails. Given $T_0>0$
and $\psi(N)\to\infty$, there are two such open sections
$\omega_1,\omega_2$ containing the exterior of a ball, with common
minimal time $T_0$, such that only $\omega_1$ admits control at
$T_0$. For both sets
\[
 |b_N(\omega_i)-NT_0|\le\psi(N)\quad\text{eventually},
\]
and \eqref{eq:singleintro} at $T_0$ tends to zero as $X\to\infty$
uniformly over all energies and all unit vectors. Their common
fraction agrees almost everywhere with a smooth function
$w:[0,\infty)\to[0,1]$, positive for $r>0$, with
\[
 \lim_{r\downarrow0} r^\kappa\log(1/w(r))
                =\alpha(2\la T_0)^{1/\alpha},
\]
where $\la$ is the ground energy of $H$. If $V(Y)=O(\log Y)$
we can take $w$ nondecreasing. Moreover
\begin{equation}\label{eq:smallchange}
 \Delta(r)=\frac{\sigma\{\ang:r\ang\in\omega_1\triangle\omega_2\}}
                {w(r)}
   \ \longrightarrow\ 0\qquad\text{essentially as } r\downarrow0 .
\end{equation}
\item For $n\ge2$ let $k$ be finite and nondecreasing and suppose
\begin{equation}\label{eq:uniformdegree}
   \liminf_{Y\to\infty} k(Y)V(Y)^{-\delta_n}=0,\qquad
             \delta_n=\frac{n-s}{(n-1)s}.
\end{equation}
Then the conclusions of part~\textup{(2)} hold with
$\Delta(r)\le\exp(-k(Y)^s)$ and, for both $i$,
\[
 \int \ind_{\omega_i}(r\ang)P(\ang)\dd\sigma(\ang)
   =w(r)\int P\dd\sigma,\qquad P\in\PP_{k(Y)},
\]
at almost every sufficiently small radius.
\item Let $n\ge3$ and let $k$ be measurable. If \eqref{eq:exception}
fails, then for every sufficiently large $T_0$ there are two
thick measurable sections in the class with common minimal time
$T_0$ and opposite attainment decisions. For both sections
\eqref{eq:singleintro} at $T_0$ tends to zero as $X\to\infty$
uniformly over all energies and all unit vectors.
\end{enumerate}
\end{mainthm}

\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
Dimension & Degree $k$ & Common moments & Transfer in Theorem~\ref{thm:sharp} \\
\hline
$n\ge3$ & measurable & unspecified & all $T>0$ iff \eqref{eq:exception} \\
$n\ge3$ & nondecreasing & unspecified & any fixed $T>0$ iff \eqref{eq:degree} \\
$n\ge2$ & finite, nondecreasing & those of $w(r)\dd\sigma$ &
  can fail at any $T>0$ under \eqref{eq:uniformdegree}
\end{tabular*}

For $n=2$, \eqref{eq:exception} suffices but $\delta_2=1/\gamma<1/s$.
The sharp planar power and optimality of \eqref{eq:uniformdegree} are open.
Even in part~(3), no prescribed divergent allowance suffices
in \eqref{eq:criterion}.

\subsection{Background and method}
On a rectangle, Beauchard, Cannarsa and Guglielmi
\cite[Theorem~1]{BCG} showed that a strip separated from the
degeneracy fails to control in any time for $\gamma>1$.
Beauchard, Miller and Morancey \cite[Theorem~1.2]{BMM} proved
control in every positive time for an adjoining one-sided strip
when $\gamma\ge1$. At $\gamma=1$ on a ball times a bounded domain,
Dard\'e and Trabut \cite[Theorem~1.3]{DT} determined the infimum
time for open longitudinal sections in terms of the distance
from zero. On the whole space, Huang, Wang and Yu
\cite[Theorem~1.4]{HWY} considered thick sections with $n=1$ and
$\gamma>1$. For existence of a finite control time their sufficient
bound on the logarithm in \eqref{eq:volume} uses the factor $r^2$,
and their necessary bound uses $r^{2(1+\gamma)/(\gamma-1)}$.
The latter power is $\kappa$ in \eqref{eq:parameters}.
Proposition~\ref{prop:rate} proves that the bound with this power
is also sufficient, in all dimensions. In dimension one
Corollary~\ref{cor:line} gives the endpoint test
\eqref{eq:oned} using just the ground state.

Let us explain the proof of Theorem~\ref{thm:fixed}. At
$N\le X\le 2N$ we test functions of space and time in a prescribed
finite-dimensional space. We charge the squared error in the heat
equation as part of the denominator of the quotient. Least-squares
functionals also occur in numerical control of the heat equation
\cite{MP}. Here the purpose of the penalty is to compare a spatial
test with the optimal observability constant, including when the
latter diverges arbitrarily slowly. By Duhamel's formula the
observability constant bounds the polynomial test from above
up to the errors in \eqref{eq:easy}. For the converse we show
that, after a delay of order $1/N$ in physical time, a heat
solution admits an approximation
whose error in the equation is exponentially small in $N^s$.
Only finitely many energies can contribute appreciably to its
terminal norm. Thus we can undo the delay at bounded cost.
At resolution $Q$ the delay in physical time decreases to order
$1/Q$. We then recover the cost on a whole frequency interval
with relative error $O(N/Q)$, which leads to \eqref{eq:equivalent}.

The two sides of Theorem~\ref{thm:sharp} use different features
of the angular decomposition. In a single harmonic one can
separate time exponentials at a cost that a fixed delay offsets.
Across many degrees, however, the exponentials can approximate the
ground state signal at many directions simultaneously. We select
the directions so that this approximation is compatible with
positive quadrature for all the required low moments.

\clause{Organization}
Section~\ref{sec:spatial} gives the test. We prove the required
estimates for heat flow in Section~\ref{sec:heat} and compare the
two quotients in Section~\ref{sec:comparison}. Section~\ref{sec:fractions}
provides a reference fraction and a way to realize angular data by
sets. These enter the proofs of Theorems~\ref{thm:transfer}
and~\ref{thm:sharp} in Sections~\ref{sec:transfer}
and~\ref{sec:sharpness}. The appendices supply the bounded-frequency
and radial estimates, the calculation from volumes and the angular and
spectral estimates needed for Theorem~\ref{thm:sharp}.

\clause{Conventions and notation}
We use \eqref{eq:parameters} throughout. The indices $N,M$ for frequency
intervals and $Q$ for angular resolution are dyadic and at least
two. Unless stated otherwise $Q=N$. In uniform estimates we allow
$N\le Q\le N^{1+\nu}$ for a fixed $0<\nu<\alpha/a$. All measures and equalities of
sections are understood up to null sets. We allow measurable weights
$0\le q\le1$ and observe by multiplication by $\sqrt q$. We write
$q$ in place of $\omega$ in integrals, costs and thickness conditions,
so $|\omega\cap B|$ becomes $\int_B q$. Unless a normalization is
specified, spatial norms use Lebesgue measure. The constants in
$\lesssim$ and $\asymp$ may depend on $n,\gamma$. Other dependencies
in uniform estimates are indicated where they arise.

%% file: spatial.tex
\section{Polynomial moments on shrinking annuli}\label{sec:spatial}

We now specify the integer in Theorem~\ref{thm:fixed}. All
coefficients other than the moments of the observation can be
computed by integrating powers. We use the exact power
$|x|^{2\gamma}$ in the heat equation and polynomials on each
subannulus in the observation integral, even for irrational $\gamma$.

\subsection{Spatial data and trial functions}
Fix $N,Q$ as in \eqref{eq:rings} with $N\le Q\le N^{1+\nu}$.
Write $d=d_{N,Q}$, $R=R_{N,Q}$. In this section $v=x/R$,
$t=|v|^2$, and $\dd\pi(v)=\dd v/|B_1(0)|$. We use the norm in
$L^2(\R^n,\dd\pi)$, also for functions supported in the unit ball.
Put
\[
 J_l=\{v:2^{-l-1}<|v|^2\le 2^{-l}\},\quad 0\le l<40d,\qquad
 D_0=(\lceil p\rceil+20)d .
\]
The input table consists of the numbers
\begin{equation}\label{eq:moments}
 \int_{J_l} q(Rv)\,v^\beta(2^l|v|^2)^i\dd\pi(v),
 \quad |\beta|\le2Q,\quad\beta_n\le1,\quad 0\le i\le 2D_0+2d+7 .
\end{equation}
Here and below multi-indices are nonnegative. The restriction on
$\beta_n$ uses $v_n^2=t-\sum_{j<n}v_j^2$. Thus the number of entries
is $O(Q^{n-1}d^2)$. All the integrands multiplying $q$ in
\eqref{eq:moments} have modulus at most one.

We use the time variable $\tau$ in $[0,1]$, with physical time
$T\tau$. The intervals are $[0,Q^{-5}]$ and
$[2^{-j-1},2^{-j}]$ for $0\le j<5\log_2Q$. Write $\zeta_I$ for the
increasing affine map from $I$ onto $[-1,1]$. For the cutoff in
space take
\[
 \chi(t)=
 \begin{cases}
 1,&0\le t\le1/4,\\
 3u^2-2u^3,\quad u=4(1-t)/3,&1/4<t<1,\\
 0,&1\le t.
 \end{cases}
\]
Both $\chi$ and its first derivative are continuous. The spatial
functions, indexed by $\iota=(\beta,i,k)$, are
\begin{equation}\label{eq:basis}
 \phi_\iota(v)=\chi(t)v^\beta t^i t^{pk},\qquad
 |\beta|\le Q,\quad \beta_n\le1,\quad i,k\in\Z_{\ge0},\quad i+k\le d.
\end{equation}
The factors $t^{pk}$ arise from integration of the radial eigenvalue
equation. They belong locally to $H^2$ as functions of $v$.

\begin{definition}\label{def:trial}
An array $c=(c_{I,\iota,j})$ is admissible if for each $\iota$
the polynomials $\sum_{j=0}^d c_{I,\iota,j}\zeta_I^j$ agree at
common endpoints of successive intervals. Define
\begin{equation}\label{eq:trial}
 V_c(\tau,v)=\sum_{\iota}\sum_{j=0}^d
            c_{I,\iota,j}\zeta_I(\tau)^j\phi_\iota(v)
                    \quad(\tau\in I).
\end{equation}
For $\widetilde V_c$ use the same array and replace $t^{pk}$ on $J_l$
by its Taylor polynomial of degree $D_0$ about $3\cdot2^{-l}/4$.
Set $\widetilde V_c=0$ off the union of the $J_l$. We use the
Euclidean norm $|c|$ on the full array, including when the spatial
functions in \eqref{eq:basis} are linearly dependent.
\end{definition}

The observation of $\widetilde V_c$ is a quadratic form computed
from \eqref{eq:moments}. Indeed, $\chi^2$ has degree at most six on
each ring. In a product of two terms the exponent of $v_n$ is at
most two. Replacing $v_n^2$ increases the radial degree by at most
one. Thus the radial degree is at most $2D_0+2d+6+1$.
Lemma~\ref{lem:taylor} estimates the error and the coefficients
in the variable $2^lt$.

\begin{lemma}\label{lem:taylor}
For large $N$ and every admissible array,
\[
 \|V_c-\widetilde V_c\|_{L^2(\dd\tau\dd\pi)}\le 2^{-9d}|c|.
\]
The sum of the absolute coefficients of each Taylor polynomial in
the variable $2^lt$ is at most $2^{C_p d}$.
\end{lemma}

\begin{proof}
For $z=2^lt$ the function $2^{-lpk}z^{pk}$ is holomorphic on a
neighbourhood of $|z-3/4|\le1/2$, with modulus at most
$(5/4)^{pd}$. On the real interval $[1/2,1]$ the ratio of radii is
$1/2$. The geometric bound on the remainder is at most $2^{-20d}$.
Cauchy's estimate followed by the binomial expansion of
$(z-3/4)^j$ gives the coefficient bound. The omitted ball has
$\pi$-measure $2^{-20nd}$, so its contribution in norm per basis
function is at most $2^{-10nd}\le2^{-10d}$. The assertion follows
since the array size grows at most polynomially in $N$.
\end{proof}

\subsection{Testing the full frequency interval}
In the coordinates of \eqref{eq:trial} the operators for
$N\le X\le2N$ are
\begin{equation}\label{eq:operator}
 L_u=-R^{-2}\Delta_v+uN^p R^{2\gamma}|v|^{2\gamma},
          \qquad u=(X/N)^p\in[1,2^p].
\end{equation}
We use $\partial_\tau V_c$ on the individual time intervals. By
continuity it is also the weak derivative. The two terms of $L_u V_c$
are in $L^2$ because of the double zero of the cutoff at the boundary
and $p>2$.

\begin{construction}\label{con:test}
For an admissible array $c$, $T>0$, $1\le u\le2^p$ and the table
\eqref{eq:moments}, put
\begin{align}
 E(c)&=\|V_c(1)\|^2,\qquad W_{N,Q}=\lceil N Q^{\alpha/2}\rceil ,
                                                        \label{eq:E}\\
 A_q(c;T,u)
    &= T\int_0^1\|\sqrt{q(R\,\cdot)}\,\widetilde V_c\|^2\dd\tau
         +2^{W_{N,Q}}\int_0^1
               \|(\partial_\tau+T L_u)V_c\|^2\dd\tau
         +2^{-d}|c|^2,                                   \label{eq:den}\\
 F_{N,Q}(q,T)&=\max_{1\le u\le2^p,\ |c|=1}\frac{E(c)}{A_q(c;T,u)} .
                                                        \label{eq:F}
\end{align}
The maximum is over admissible arrays. We use real coefficients.
Allowing complex coefficients gives the same maximum by separating
real and imaginary parts. At $Q=N$ write $F_N=F_{N,N}$ and set
\begin{equation}\label{eq:bN}
 b_N(q)=\max\Big(\{0\}\cup
       \{j\in\{1,\ldots,N^2\}: F_N(q,j/N)>1\}\Big).
\end{equation}
For \eqref{eq:equivalent} take $Q$ as there. We use the rounded value
\begin{equation}\label{eq:rounded}
 U_N(q,T)=2^{-3d}\left\lceil 2^{3d}
                   \min\{F_{N,Q}(q,T),2^{2d}\}\right\rceil .
\end{equation}
\end{construction}

The denominator in \eqref{eq:den} is bounded below by $2^{-d}$
on the unit sphere. Hence the continuous quotient in \eqref{eq:F}
attains its maximum and tolerates small absolute errors in the input.
The exponents have different roles. We have $N/W_{N,Q}\to0$ and
$W_{N,Q}/d\to0$. The penalty for an error in the
equation thus dominates the exponential scale $N$ of the ground
state. The approximation constructed in Section~\ref{sec:comparison}
has exponentially small error on the larger scale $d$.

We record two elementary facts about the calculation. First, all
unweighted entries in \eqref{eq:E}--\eqref{eq:den} involve only
products of powers and polynomial time integrals. For example, for
$0\le r_1<r_2$ the integral of $|v|^\beta v^{2\mathbf b}$ on this annulus
with respect to $\pi$ is
\begin{equation}\label{eq:integrals}
 \frac{n(r_2^\lambda-r_1^\lambda)}{\lambda}
 \frac{\prod_i(1/2)_{b_i}}{(n/2)_{|\mathbf b|}},\qquad
 \lambda=n+\beta+2|\mathbf b|>0,\qquad
 (z)_k=z(z+1)\cdots(z+k-1).
\end{equation}
Odd monomials integrate to zero. The angular factor in
\eqref{eq:integrals} follows by integrating $v^{2\mathbf b}\e^{-|v|^2}$
in Cartesian and polar coordinates.

Second, for each grid time we need only decide whether
$A_q-E$ is positive semidefinite for every $u\in[1,2^p]$.
In a basis of admissible arrays its matrix $B(u)$ is quadratic in
$u$. The coefficients of $\det(zI+B(u))$ as a polynomial in $z$
must all be nonnegative. This is sufficient since a negative
eigenvalue gives a positive real root. Thus \eqref{eq:bN} requires
only signs of univariate polynomials on an interval. We give the
finite sign calculation and the alternative using volumes in
Appendix~\ref{sec:arithmetic}. Replacing $A_q-E$ by $b A_q-E$
tests $F_{N,Q}\le b$. Thus bisection on the integers in
$[0,2^{5d}]$ gives \eqref{eq:rounded} in $O(d)$ such tests.
The upper truncation is inactive for large $N$ by
$E(c)\le N^{C_{n,p,\nu}}|c|^2$ and $A_q(c;T,u)\ge 2^{-d}|c|^2$.

An absolute error $\eta$ in each entry of \eqref{eq:moments} changes
\eqref{eq:den} by at most $2^{C_{n,p}d}\eta |c|^2$ for $0<T\le N$,
by Lemma~\ref{lem:taylor} and the product expansion. Hence an error
of $2^{-C d}$, with $C$ sufficiently large, changes the denominator
by a relative $O(2^{-2d})$, uniformly in $u$ and $q$. In particular all
large scales have a positive denominator. Any exceptional initial
values of $b_N$ and $U_N$ can be set equal to zero. We verify
the limiting assertions for these inexact data in
Section~\ref{sec:comparison}.

%% file: heat.tex
\section{Transverse frequencies and short observations}\label{sec:heat}

The comparison with \eqref{eq:F} requires two different time
estimates. On each frequency interval we first estimate the size
of a heat solution a short time after observation begins. We then
show that only a fixed number of energies matter near the terminal
time. The first estimate allows exponential growth in $N^s$. The
second will bound the cost of a time shift of order $1/N$.

\subsection{Reduction to the oscillator}
For a weight $q$ the control operator is multiplication by
$\sqrt q$. Let $S(t)=\e^{-t\A}$ and define
$\mathcal R v=\int_0^T S(T-t)\sqrt q\,v(t)\dd t$. The optimal
constant in
\begin{equation}\label{eq:obs}
 \|S(T)f\|^2\le\cost_q(T)\int_0^T\|\sqrt q\,S(t)f\|^2\dd t
\end{equation}
is the squared cost. Indeed, if all initial data $u_0$ can be
controlled, the solution of $\mathcal R v=-S(T)u_0$ in
$(\ker\mathcal R)^\perp$ depends linearly on $u_0$ and has closed
graph. Its operator norm gives \eqref{eq:obs} by duality.
Conversely \eqref{eq:obs} bounds the functional
$\mathcal R^*f\mapsto-\langle f,S(T)u_0\rangle$ by
$\sqrt{\cost_q(T)}\|u_0\|$. Its Riesz representative in
$\overline{\operatorname{ran}\mathcal R^*}$ gives the required
control.

For $\rho\ge0$ let $H_\rho=-\Delta_x+\rho^2|x|^{2\gamma}$ be
defined by its nonnegative form and let $H=H_1$. Denote its ground
energy by $\la>0$ and choose the positive unit ground state $\Phi$.
We use the spectral properties proved in Appendix~\ref{sec:oscillator}.
For $X=\rho^a>0$,
\begin{equation}\label{eq:dilate}
 U_Xg(x)=X^{n/4}g(\sqrt X x),\qquad U_X^* H_\rho U_X=XH .
\end{equation}
Write $C_q(X,T)$ for the constant in \eqref{eq:obs} for $H_\rho$
on $\R^n$, including the free heat equation for $X=0$. For $X>0$
we use
\begin{align}
 q_X(z)&=q(z/\sqrt X),\qquad
 I_u(g)=\int_0^u\|\sqrt{q_X}\,\e^{-tH}g\|^2\dd t,             \label{eq:I}\\
 C_q(X,T)&=X\sup_{g\ne0}\frac{\|\e^{-TXH}g\|^2}{I_{TX}(g)},
 &G_N(q,T)&=\sup_{N\le X\le2N}C_q(X,T).                    \label{eq:fibers}
\end{align}
In \eqref{eq:I} we suppress the dependence on $q,X$. The factor
$X$ in \eqref{eq:fibers} comes from integration in physical time.

We will use the supremum over every real frequency, including zero.
For the full operator it satisfies
\begin{equation}\label{eq:global}
                 \cost_q(T)=\sup_{X\ge0} C_q(X,T).
\end{equation}
To see this, take the partial Fourier transform in $y$ in the closure
of the form $\|\nabla_x f\|^2+\||x|^\gamma\nabla_y f\|^2$ on
$C_c^\infty$. The transformed form is the integral of the forms of
$H_{|\xi|}$. For the core assertion one may first cut off in $x$
and smooth in $y$. Then the unweighted derivatives in $y$ are in
$L^2$, so that one can cut off in $y$ and smooth in $x$ on bounded
$x$ support. These approximations converge in the form norm in the
indicated order. The resolvent equations on the fibers, integrated
against the data and then against form tests, give the global form
bound and resolvent identity. Polynomial approximation in the
resolvent gives the same decomposition for $S(t)$.

For $\rho>0$ the semigroup is strongly continuous in $\rho$ by
\eqref{eq:dilate}. At $\rho=0$ one has
\[
 \|(1+H_\rho)^{-1}(1+H_0)g-g\|
                  \le\rho^2\||x|^{2\gamma}g\|
                   \quad(g\in C_c^\infty).
\]
Since $(1+H_0)C_c^\infty$ is dense, strong continuity holds for the
resolvent and hence for the semigroup. A strict violation of a
proposed bound at any one frequency thus persists for the same
test vector on an interval, by dominated convergence. Using this
vector as Fourier data on a bounded annulus of positive measure
proves the lower bound in \eqref{eq:global}. The upper bound follows
by integration.

At bounded frequencies the only obstruction is failure of thickness.
We give the proof in Appendix~\ref{sec:bounded}, including uniformity
as $\rho\downarrow0$.
\begin{proposition}\label{prop:bounded}
If $C_q(0,T)<\infty$ for some $T>0$, then $q$ is thick.
For thick $q$, $T_1>0$ and $X_1<\infty$,
\[
      \sup_{0\le X\le X_1,\ T\ge T_1}C_q(X,T)<\infty .
\]
\end{proposition}

\subsection{A delay governed by volume}
Let $F(r)=\int_{B_r(0)}q(x)\dd x$. The weight in the ground state
observation is $m_0(X)=\int q_X\Phi^2$. By
Lemma~\ref{lem:tails}, $\Phi(z)^2\asymp
(1+|z|)^{-(\gamma+n-1)}\exp(-a|z|^p)$. In particular, for every
fixed $\eta>0$ and large $X$,
\begin{equation}\label{eq:groundball}
 \begin{split}
 c_\eta X^{-C}\e^{-a\eta^p X} X^{n/2}F(\eta X^{-1/\kappa})
        &\le m_0(X)\\
        &\le C X^{n/2} F(\eta X^{-1/\kappa})
                    +C\e^{-c\eta^p X}.
 \end{split}
\end{equation}
For the lower bound we integrated on $|z|\le\eta X^{1/p}$, and
for the upper bound we used the tail outside this ball.
Consequently
\begin{equation}\label{eq:groundregime}
 D(q)\quad\text{and}\quad
 K_0=\limsup_{X\to\infty} X^{-1}\log(1/m_0(X))
\end{equation}
are simultaneously zero, finite positive or infinite. In fact
$K_0\le a\eta^p+\eta^{-\kappa}D(q)$ for every $\eta>0$.
For $K_0<\infty$ choose $\eta$ with $c\eta^p>K_0+1$ and use the
upper bound in \eqref{eq:groundball} for every sufficiently large
$X$. Then $D(q)\le\eta^\kappa K_0$, since $\eta X^{-1/\kappa}$
runs through all sufficiently small radii.

For $D(q)<\infty$ there is a constant $C_0$ such that
\begin{equation}\label{eq:mass}
                   F(r)\ge\e^{-C_0 r^{-\kappa}}
                   \qquad(0<r<r_0).
\end{equation}
We keep the constants uniform under \eqref{eq:mass} with fixed
$C_0,r_0$. We first give the iteration used to pass from a spectral
subspace to the entire solution. It will also apply in
Appendix~\ref{sec:bounded}.

\begin{lemma}\label{lem:iteration}
Let $P$ be a nonnegative self-adjoint operator, $B$ a contraction,
and $0<\theta<1$. Suppose $h>0$, $D_1,Y\ge1$, $Z=hD_1\ge1$ and
\[
 D_1^\theta Y\le C_1 Z,\qquad
     \log D_1+\log^+(1/h)\le C_1 Y .
\]
Assume that for every $u>0$, $\Lambda\ge2$ and
$v=\ind_{[0,\Lambda]}(P)v$,
\begin{equation}\label{eq:bandin}
 \|v\|^2\le
 \exp\big(C_1 Z+C_1\Lambda^\theta
              (Y+\log\Lambda+\log^+(1/u))\big)
          \int_0^u\|B\e^{-tP}v\|^2\dd t .
\end{equation}
Then
\[
 \|\e^{-hP}g\|^2\le \e^{C Z}\int_0^h\|B\e^{-tP}g\|^2\dd t,
\]
where $C$ depends only on $C_1,\theta$.
\end{lemma}
\begin{proof}
Choose $2^{\theta-1}<\varrho<1$. From $h$ back to zero divide
the interval into consecutive pieces of length $2u_j$, where
\[
 u_j=(1-\varrho)\varrho^j h/2,\quad
 \Lambda_j=A2^jD_1,\quad Z_j=(2\varrho)^j Z,\quad j\ge0 .
\]
For $A\ge2$ the exponent in \eqref{eq:bandin} is at most $LZ_j$,
with $L=C_2 A^\theta(1+\log A)$, since
$(1+j)(2^\theta/(2\varrho))^j$ is bounded. Write $g_t=\e^{-tP}g$.
On $[v,v+2u_j]$ apply \eqref{eq:bandin} to the projection of
$g_{v+u_j}$ through $\Lambda_j$. Throughout the second half, the
omitted part has norm at most $\e^{-u_j\Lambda_j}\|g_v\|$. As
$u_j\Lambda_j=(1-\varrho)A Z_j/2$, we obtain
\[
 \|g_{v+2u_j}\|^2\le \e^{L Z_j}
     \int_v^{v+2u_j}\|Bg_t\|^2\dd t+
          \e^{(L-cA)Z_j}\|g_v\|^2 ,
\]
after enlarging $C_2$ to absorb $2+2u_j\le2+2Z$.
Multiply by $\e^{-2LZ_j}$. Since $L/A\to0$, we can fix $A$
so that the coefficient of $\|g_v\|^2$ is at most
$\e^{-2L Z_{j+1}}$. The sum telescopes and the last remainder
tends to zero by contraction.
\end{proof}

The choice of radius for \eqref{eq:mass} depends on the length
of the delay. In particular, at fixed $h$ the exponent in the next
estimate is of order $X^s$, with a coefficient tending to zero as
$h\to\infty$.
\begin{lemma}\label{lem:delay}
Under \eqref{eq:mass}, fix $0<\nu<\alpha/a$. For sufficiently
large $X$ and $X^{-\nu}\le h\le X$,
\begin{equation}\label{eq:delay}
       \|\e^{-hH}g\|^2\le \exp(C h^{-\alpha}X^s) I_h(g).
\end{equation}
\end{lemma}
\begin{proof}
Take
\[
 D_1=(X/h)^s,\quad Y=X^\alpha h^a,\quad
 L=\sqrt X\,Y^{-1/\kappa},\quad
 Z=hD_1=L^p=D_1^{1/s}Y .
\]
The mass of $q_X$ on $B_L$ is at least $\e^{-C_0Y}$ by
\eqref{eq:mass}. Since $L$ is at most a power of $X$ and
$Y\ge X^{\alpha-a\nu}$ with $\alpha-a\nu>0$, the part where $q_X\ge\e^{-C_3Y}$ has volume
at least $\e^{-C_4Y}$ for suitable constants. The observation
estimate of Lemma~\ref{lem:band} on this set, followed by
multiplication by $\e^{C_3Y}$, gives \eqref{eq:bandin} for $P=H$,
$B=\sqrt{q_X}$ and $\theta=1/s$. We have $\log D_1+\log L+\log^+(1/h)\lesssim Y$.
Lemma~\ref{lem:iteration} now gives \eqref{eq:delay}.
\end{proof}

\subsection{Terminal energies and changes of time}
For each distinct eigenvalue $\lambda$ let $\Pi_\lambda$ be the
orthogonal projection onto the entire eigenspace $\E_\lambda$.
The projection through $J$ is denoted by $\Pi_{\le J}$.
We need estimates relative to the observed norm even when the
cost in \eqref{eq:fibers} is unbounded in $X$.

\begin{lemma}\label{lem:end}
Assume \eqref{eq:mass} and fix $T_1>0$. There are $J>\la$, $c>0$
such that for $X$ sufficiently large, $T\ge T_1$ and $I_{TX}(g)=1$,
with $t_1=\min(T_1,1)$, we have
\begin{align}
 \|(1-\Pi_{\le J})\e^{-vH}g\|&\le\e^{-X-\la v}
                   &&(v\ge t_1X/2),                            \label{eq:tail}\\
 I_\infty(g)&\le 1+C\e^{-cX}.                                 \label{eq:time}
\end{align}
Consequently, for $\Delta\ge0$ and large $N$,
\begin{align}
 G_N(q,T+\Delta)&\le \e^{-2\la N\Delta}G_N(q,T),              \label{eq:forward}\\
 G_N(q,T)&\le (1+C\e^{-cN})\e^{4JN\Delta}G_N(q,T+\Delta)
                         +C\e^{-cN}.                          \label{eq:back}
\end{align}
Inequality \eqref{eq:forward} holds for all weights $q$, every
dyadic $N$ and every $T>0$.
\end{lemma}

\begin{proof}
At $h=t_1 X/4$ the norm of the solution is at most $\e^{C_{t_1}X}$
by \eqref{eq:delay}. Above $J$ there is an additional factor
$\e^{-J(v-h)}$, and $v-h\ge v/2$ for $v\ge t_1X/2$. This proves
\eqref{eq:tail} for large enough $J$.

On the unit interval starting at $v_0=t_1 X/2$ the observed solution
through $J$ has bounded space-time norm by subtraction. The Gram
matrix on $[0,1]$ of the finitely many exponentials
$\e^{-\lambda t}$, $\lambda\le J$, is positive definite by linear
independence. Its least eigenvalue gives the same lower bound for
Hilbert space coefficients. Hence
\begin{equation}\label{eq:atv}
 \|\sqrt{q_X}\,\Pi_\lambda\e^{-v_0 H}g\|\le C_J
                                             \quad(\lambda\le J).
\end{equation}
Each coefficient decays on $[TX,\infty)$ by the factor
$\e^{-\lambda(v-v_0)}$. Integration, with \eqref{eq:tail} for
the remaining energies, proves \eqref{eq:time}.

Since $H\ge\la$, we have
$\|\e^{-(T+\Delta)XH}g\|^2\le\e^{-2\la X\Delta}\|\e^{-TXH}g\|^2$.
The denominator in \eqref{eq:fibers} is nondecreasing, so
\eqref{eq:forward} follows. In the other direction,
\[
 \|\e^{-TXH}g\|^2\le \e^{2JX\Delta}
      \|\e^{-(T+\Delta)XH}g\|^2+\e^{-2X-2\la TX}.
\]
We use \eqref{eq:time} to bound $I_{(T+\Delta)X}(g)$ and take
the supremum in \eqref{eq:fibers}. The normalization is legitimate
by \eqref{eq:delay} and injectivity of the semigroup.
\end{proof}

\subsection{A formula for the infimum}
For comparison with the endpoint test it is useful to know what
can already be obtained on individual eigenspaces. Define
\[
 m_\lambda(X)=\min_{\substack{f\in\E_\lambda\\\|f\|=1}}
                   \|\sqrt{q_X}\,f\|^2,\qquad
 r_\lambda=\limsup_{X\to\infty}
               \frac{\log(1/m_\lambda(X))}{2\lambda X}.
\]
For $\lambda=\la$ this notation gives $m_{\la}=m_0$.
A zero mass gives an infinite logarithm.

\begin{proposition}\label{prop:rate}
For every thick $q$,
\begin{equation}\label{eq:rate}
                   \Tmin(q)=\sup_\lambda r_\lambda .
\end{equation}
The numbers $\Tmin(q)$ and $D(q)$ in \eqref{eq:volume} are both
zero, both finite positive, or both infinite. For $D(q)<\infty$
one has $r_\lambda\le C(1+\lambda)^{-1/s}$, so a positive
finite supremum in \eqref{eq:rate} is a maximum on finitely many
levels.
\end{proposition}

\begin{proof}
By \eqref{eq:singleintro} and \eqref{eq:global},
$\Tmin(q)\ge\sup r_\lambda$. This includes the case $D(q)=\infty$
by \eqref{eq:groundregime}. Under \eqref{eq:mass}, applying
\eqref{eq:delay} to a unit eigenfunction with
$h=X(1+\lambda)^{-1/s}$ gives, for fixed $\lambda$ and large $X$,
\[
   m_\lambda(X)\ge 2\lambda
                 \exp(-2h\lambda-C h^{-\alpha}X^s).
\]
Since $h^{-\alpha}X^s=X(1+\lambda)^{\alpha/s}$ and
$\la>0$, this proves the asserted decay of the rates.

If $D(q)=0$, fix $\lambda$ and $\eta>0$. The $q_X$-mass on
$B_{\eta X^{1/p}}$ is at least $\e^{-\eps X}$ for every
$\eps>0$ and all sufficiently large $X$. On a subset of volume
at least $\e^{-2\eps X}$ the weight is then at least
$\e^{-3\eps X}$. Applying Lemma~\ref{lem:band} at fixed
$\Lambda\ge\max(2,\lambda)$ and $u=1$ yields
$2\lambda r_\lambda\le C\eta^p+C_\lambda\eps$.
Letting both parameters tend to zero gives $r_\lambda=0$.

Finally suppose $T>\sup r_\lambda+2\eps$ for some
$0<\eps<1/2$. With $I_{TX}(g)=1$ apply \eqref{eq:tail}
and \eqref{eq:atv} with $T_1=2\eps$. For each $\lambda\le J$,
\[
 \|\Pi_\lambda\e^{-TXH}g\|^2
      \le C_J^2 \e^{-2\lambda(T-\eps)X}/m_\lambda(X).
\]
There are finitely many such terms and each tends to zero
exponentially, even after multiplication by $X$. The rest is
bounded by \eqref{eq:tail}. Proposition~\ref{prop:bounded}
and \eqref{eq:global} give control at $T$. Positivity for
$0<D(q)<\infty$ follows from the ground state in
\eqref{eq:groundregime}.
\end{proof}

%% file: comparison.tex
\section{Comparison with the polynomial tests}\label{sec:comparison}

We compare $F_{N,Q}$ in \eqref{eq:F} with the supremum $G_N$
in \eqref{eq:fibers}. The upper bound on $F_{N,Q}$ holds for
arbitrary weights. For the reverse
direction we first derive the volume bound \eqref{eq:mass} whenever
the tests are bounded for times in a compact subinterval of
$(0,\infty)$. We keep $N\le Q\le N^{1+\nu}$ and write
$d=d_{N,Q}$ and $W=W_{N,Q}$.

\subsection{The error in the equation}
For $R=R_{N,Q}$ the map $f\mapsto |B_1(0)|^{1/2}R^{n/2}f(Rv)$
is unitary from $L^2(\dd x)$ to $L^2(\dd\pi)$. It conjugates
$H_\rho$ to $L_u$ in \eqref{eq:operator}, hence $L_u$ is unitarily
equivalent to $XH$ by \eqref{eq:dilate}. The physical observation
integral in $\tau,v$ contains the factor $T$.

\begin{lemma}\label{lem:easy}
Uniformly for $0\le q\le1$ and $0<T\le N$,
\begin{equation}\label{eq:easy}
 \sqrt{F_{N,Q}(q,T)}\le(1+O(2^{-W/3}))\sqrt{G_N(q,T)}+2^{-W/2}.
\end{equation}
\end{lemma}
\begin{proof}
Normalize $A_q(c;T,u)=1$ and let
$w(\tau)=\e^{-\tau T L_u}V_c(0)$. Duhamel's formula and contraction
give
\[
 \sup_{0\le\tau\le1}\|V_c(\tau)-w(\tau)\|
 \le\|(\partial_\tau+T L_u)V_c\|_{L^2(\dd\tau\dd\pi)}
 \le2^{-W/2}.
\]
Since $|c|\le2^{d/2}$, Lemma~\ref{lem:taylor} gives
\[
 \sqrt T\,\|\sqrt{q(R_{N,Q}\,\cdot)}\,w\|_{L^2(\dd\tau\dd\pi)}
 \le1+\sqrt N\big(2^{-W/2}+2^{-8d}\big).
\]
Applying \eqref{eq:fibers} to $w$ in these coordinates and
adding the terminal error gives \eqref{eq:easy}.
\end{proof}

\subsection{Approximating the delayed solution}
To use the reverse comparison at an endpoint we must approximate
the equation itself with an error exponentially small in $d$.
The following approximation has uniform constants on compact
positive time intervals.

\begin{lemma}\label{lem:trial}
There are $b,c_0>0$ such that, for all sufficiently large $N$,
$N\le X\le2N$, $T$ in a fixed compact subinterval of $(0,\infty)$,
and every unit vector $g=\ind_{[0,bQ^s]}(H)g$, the function
\[
 w(\tau,v)=|B_1|^{1/2} L^{n/2}
            (\e^{-\tau TXH}g)(Lv),\qquad L=\sqrt X\,R_{N,Q},
\]
has an admissible approximation satisfying
\begin{equation}\label{eq:approx}
 \sup_{\tau}\|V_c(\tau)-w(\tau)\|
 +\|(\partial_\tau+T L_u)V_c\|_{L^2(\dd\tau\dd\pi)}
       \le\e^{-c_0 d},\qquad |c|\le 2^{d/10}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:count}, the band has polynomial dimension.
Choose $b$ small enough that every angular degree in the band is
at most $Q$. It suffices to prove \eqref{eq:approx}, with room in
the exponents, on the orthonormal basis of separated eigenfunctions.
We estimate the spatial series, the cutoff and the time approximation
in turn.

\step{1}{The spatial series}
Let $\mu\le bQ^s$ be the eigenvalue, $\ell$ the angular degree and
$P_\ell$ the homogeneous harmonic whose restriction to the sphere
has norm one in $L^2(\sigma)$. For $n=1$ we give each sign mass
$1/2$. In the regular solution
\eqref{eq:regular} of Appendix~\ref{sec:oscillator} write the radial
factor as $C_{\ell,\mu} r^\ell f(r)$ with $f(0)=1$. At
$r=c_1(1+\mu)^{-1/2}$ with a sufficiently small fixed $c_1$,
\eqref{eq:regular} gives $|f(r)|\ge1/2$ by contraction. The
supremum bound of Lemma~\ref{lem:count} therefore gives
\[
 |C_{\ell,\mu}|\,L^\ell\le\e^{O(Q\log Q)} .
\]
The sum of absolute coefficients of $P_\ell$ has the same bound.
Indeed, the squared sum of an orthonormal basis of degree $\ell$
on the sphere is constant by rotation invariance and equals the
dimension. This bounds $P_\ell$ on the unit ball by a polynomial
in $N$. Tensor product Lagrange interpolation on an inscribed
cube at $\ell+1$ equally spaced points per side costs at most
$\e^{O(Q\log Q)}$ in coefficient norm.

In $f(Lr)$, each application of the integral operator in
\eqref{eq:regular} replaces $r^\beta$ by two powers with exponents
$\beta+2$ and $\beta+2p$. For an increment $h=2$ or $2p$ the
denominator is
\[
             (\beta+h)(\beta+h+n+2\ell-2),
\]
and the numerator is $-\mu L^2$ or $L^{2p}$, respectively.
At the $j$th application the denominator is at least
$2j(2j-1)$. Thus the absolute coefficient sum in that iterate
is bounded by $B^{2j}/(2j)!$, where
\begin{equation}\label{eq:major}
 B=(\mu L^2+L^{2p})^{1/2},\quad
 L\asymp d^{1/p},\quad
 B\le o(d)+(\sqrt2/16)^p d\le d/100
\end{equation}
for all sufficiently large $N$. In fact $d/Q\ge N/Q^a\ge N^{\alpha-a\nu}$, so
$Q\log Q=o(d)$ and
$\sqrt\mu L/d=O((Q/d)^{s/2})=o(1)$.
The series converges on the unit ball and satisfies the integral
equation there. Its coefficient sum is at most $\e^B$.
Beyond $\lfloor d/2\rfloor$ its tail is $O(\e^{-2d})$, also for
the first two Cartesian derivatives. In fact each exponent in the
tail lies between $2j$ and $2pj$ and the extra factors are
$O_p((1+j)^2)$, absorbed by $(2j)!\ge(2j/\e)^{2j}$.

Multiply the truncated series by
$|B_1|^{1/2}L^{n/2+\ell} C_{\ell,\mu}P_\ell(v)\chi(|v|^2)$.
To obtain \eqref{eq:basis} we expand the powers of $v_n^2$ by
$t-\sum_{i<n}v_i^2$. This costs at most $n^{\ell/2}$ in coefficient
sum and adds at most $\ell/2$ to the radial index. We have
$\lfloor d/2\rfloor+\ell/2\le d$. The resulting coefficients have
absolute sum at most $\exp(d/100+o(d))$. The approximation of the
cutoff eigenfunction has $H^2$ error $O(\e^{-d})$.

\step{2}{Removal of the exterior}
In the oscillator variable the cutoff differs from one only at
$r\ge L/2$. This is beyond $C(1+\mu)^{1/(2\gamma)}$, since
$(1+\mu)^{1/(2\gamma)}\lesssim Q^{1/p}=o(L)$. By Lemma~\ref{lem:tails}, the norm
there of the eigenfunction and of its radial derivative is bounded
by
\[
       \exp\big(O(Q\log Q)-c_2 L^p\big)\le \e^{-c_3 d}.
\]
In applying $L_u-X\mu$ to the cutoff eigenfunction, the only
remaining terms contain derivatives of the cutoff, with at most
one radial derivative of the eigenfunction. All scaling factors
grow at most polynomially. The same is true of the coefficients
of $L_u$ on the unit ball, so the spatial approximation has error
$O(\e^{-c_4d})$ both in norm and after applying $L_u-X\mu$.

\step{3}{Approximation in time}
Let $b_1=TX\mu$. On each dyadic interval $I=[m-l,m+l]$
with $m=3l$, the function $\exp(-b_1(m+l\zeta))$ has modulus
at most one on $|\zeta|\le2$. On the first interval
$[0,Q^{-5}]$ the same bound with a factor two holds, because
$b_1=O(Q^{1+s})$. The Taylor polynomial through $d$ has bounded
coefficient sum and error $O((d+1)2^{-d})$ on $[-1,1]$ including
one $\zeta$ derivative. We add the affine function that corrects
the two endpoint values. This gives a continuous approximation
with the same error bound up to a constant. Differentiation in
$\tau$ costs at most $2Q^5$. Multiplying by the spatial approximation
and using Step~2 gives \eqref{eq:approx} on each mode.
All polynomial losses in summing over the basis can be absorbed
by decreasing $c_0$ and using $\exp(d/100+o(d))\le2^{d/10}$.
\end{proof}

\subsection{Uniform comparison and the time grid}
A test on the ground state suffices to deduce the volume condition
needed to estimate the delay. Once it holds we can use
Lemma~\ref{lem:trial} on a band whose width depends on this delay.

\begin{proposition}\label{prop:comparison}
Fix a compact interval $[T_1,T_2]\subset(0,\infty)$. If
$F_{N,Q}(q,T_N)$ is bounded at some $T_N\in[T_1,T_2]$ for every
sufficiently large $N$, then $D(q)<\infty$. Under \eqref{eq:mass}
one has, uniformly on the interval,
\begin{equation}\label{eq:two}
  \e^{-CN/Q}G_N(q,T)\le F_{N,Q}(q,T)
       \le(1+\e^{-cN})G_N(q,T)
\end{equation}
for all sufficiently large $N$. The constants and the starting
scale can be chosen using only $n,\gamma,\nu,T_1,T_2,C_0,r_0$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:trial} with $g=\Phi$ at every
$X\in[N,2N]$. The actual observed integral in physical time is
at most $m_0(X)/(2\la X)$. By \eqref{eq:approx},
Lemma~\ref{lem:taylor} and $W=o(d)$, the trial satisfies
\begin{equation}\label{eq:groundtrial}
 E(c)^{1/2}\ge\e^{-\la TX}-\e^{-c_0d},\qquad
 A_q(c;T,u)\le C m_0(X)/X+\e^{-c_5d}.
\end{equation}
Since $d/N\to\infty$, boundedness of $F_{N,Q}(q,T_N)$ and
\eqref{eq:groundtrial} imply $m_0(X)\ge cX\e^{-2\la T_2 X}$ for all large $X$.
Now \eqref{eq:groundregime} gives $D(q)<\infty$.

For \eqref{eq:two} assume \eqref{eq:mass}. In \eqref{eq:fibers}
the choice $X=N$, $g=\Phi$ gives
$G_N(q,T)\ge2\la N\e^{-2\la T_2 N}$. Thus the additive term
in \eqref{eq:easy} can be absorbed. To obtain the other inequality,
take $X\in[N,2N]$ and normalize $I_{TX}(g)=X$, so the physical
observation integral is one. For $h=A N/Q$ with a constant $A\ge1$ to be chosen, we have
$X^{-\nu}\le h\le X$ for large $N$. By \eqref{eq:delay},
\begin{equation}\label{eq:size}
 \|\e^{-hH}g\|\le\sqrt X\exp(C h^{-\alpha}X^s).
\end{equation}
With $b$ from Lemma~\ref{lem:trial} let
$g'=\ind_{[0,bQ^s]}(H)\e^{-2hH}g$. Then
\[
 \|\e^{-2hH}g-g'\|\le
           \sqrt X\exp(C h^{-\alpha}X^s-bhQ^s).
\]
Here $h^{-\alpha}X^s\le2^s A^{-\alpha}NQ^\alpha$ and
$hQ^s=A NQ^\alpha$. Thus we can fix $A$ sufficiently large
that for all large $N$,
\[
 \|\e^{-2hH}g-g'\|\le \e^{-d},\qquad
 \|g'\|\le\exp\big(\min(c_0/2,1/20)d\big).
\]

By \eqref{eq:time} the observation integral for $g'$ in physical
time is at most $1+O(\e^{-cN})$. Indeed the shifted interval is contained
in $[0,\infty)$, and the discarded part has half-line observation
norm at most $\e^{-d}/\sqrt{2\la X}$. By homogeneity apply
\eqref{eq:approx} to $g'$. Since $W=o(d)$, both penalty terms
in \eqref{eq:den} are $O(\e^{-c d})$. Lemma~\ref{lem:taylor} and the norm
error in \eqref{eq:approx} give
\[
 A_q(c;T,u)\le1+O(\e^{-cN}),\qquad
 \|\e^{-TXH}g'\|\le E(c)^{1/2}+\e^{-c_6d}.
\]
For large $N$ the band contains the fixed levels $\lambda\le J$
of Lemma~\ref{lem:end}. On these levels undoing the delay costs
at most $\e^{2hJ}$ in norm. On the other levels we use
\eqref{eq:tail} on the original input. Hence
\[
 \|\e^{-TXH}g\|
 \le\e^{2hJ}\big((1+O(\e^{-cN}))\sqrt{F_{N,Q}(q,T)}+\e^{-c_6d}\big)
                 +\sqrt X\,\e^{-X-\la TX}.
\]
Both additive errors are $O(\e^{-cN}\sqrt{G_N(q,T)})$, using
the ground lower bound with $T$ itself. Taking the supremum and
using $h=A N/Q\ge N^{-\nu}$ proves \eqref{eq:two}.
\end{proof}

We now justify the choice of $b_N$ in \eqref{eq:bN}, the last
index with $F_N(q,j/N)>1$ or zero if none exists. We track $T$
to estimate the logarithm of the cost.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
We allow inexact evaluations of $F_{N,Q}$ throughout this proof.
More precisely, let $\widehat F_{N,Q}\ge0$ satisfy
\begin{equation}\label{eq:perturb}
  |\widehat F_{N,Q}-F_{N,Q}|\le C Q^{-1}F_{N,Q}+2^{-2d}
                           \qquad(0<T\le N)
\end{equation}
for all large $N$. This includes the stated errors in the moments.
We use $\widehat F_{N,N}=\widehat F_N$ in \eqref{eq:bN}
and $\widehat F_{N,Q}$ in \eqref{eq:rounded}.

\clause{Necessity}
If $\cost_q(T)<\infty$, Proposition~\ref{prop:bounded} gives
thickness. For all $j/N\ge T$ on the grid, \eqref{eq:forward}
and \eqref{eq:easy} give
\[
  \widehat F_N(q,j/N)
     \le C\e^{-2\la(j-NT)}\cost_q(T)+o(1)
\]
with a uniform remainder. The right side is less than one for
large $N$ and $j-NT$ above a fixed constant.

\clause{Sufficiency}
Suppose $q$ is thick and $b_N(q)\le NT+B$ with $B\ge0$.
For large $N$ the grid includes
$T_N=(\lfloor NT+B\rfloor+1)/N$, and
$\widehat F_N(q,T_N)\le1$. Proposition~\ref{prop:comparison}
gives $D(q)<\infty$ and $G_N(q,T_N)\le C$. The backward estimate
\eqref{eq:back} applies with $0<T_N-T\le(B+1)/N$. Thus
$G_N(q,T)$ is uniformly bounded. By Proposition~\ref{prop:bounded}
and \eqref{eq:global} this proves \eqref{eq:criterion}.

If $T$ exceeds the limsup in \eqref{eq:tmin}, then $b_N(q)-NT$
is eventually negative. If $T$ is below it, $b_N(q)-NT$ is
unbounded above. This proves \eqref{eq:tmin} also for zero and infinite
infima.

\clause{Logarithm of the cost}
For \eqref{eq:envelope} we may assume the infimum is finite,
so $D(q)<\infty$. Fix $0<T_1\le T\le T_2$. By \eqref{eq:tmin},
$b_N/N$ is eventually bounded, and $b_N<N^2$. When $b_N>NT$,
we have $\widehat F_N(q,b_N/N)>1$. Hence \eqref{eq:easy} and
\eqref{eq:forward} give
\[
           G_N(q,T)\ge c\,\e^{2\la(b_N-NT)} .
\]
For the other direction let $j=\max(b_N+1,\lceil NT\rceil)$.
Then $j/N$ stays in a compact positive interval,
$\widehat F_N(q,j/N)\le1$ and $j-NT\le 1+(b_N-NT)_+$.
Using \eqref{eq:two} followed by \eqref{eq:back} gives
\[
           G_N(q,T)\le C\exp\big(4J(b_N-NT)_+\big).
\]
The bounded frequencies contribute a bounded amount uniformly
by Proposition~\ref{prop:bounded}. Taking the supremum proves
\eqref{eq:envelope}.

\clause{Asymptotic equivalent}
For $Q$ as in \eqref{eq:equivalent}, \eqref{eq:two} and
\eqref{eq:perturb} give, uniformly for $T\in[T_*,T_*+1]$,
\begin{equation}\label{eq:uniformrel}
           U_N(q,T)=\big(1+O(N^{-\nu})\big)G_N(q,T).
\end{equation}
Here $D(q)<\infty$, and the ground lower bound
$G_N(q,T)\ge 2\la N\e^{-2\la (T_*+1)N}$ absorbs the additive
errors including the rounding in \eqref{eq:rounded}.
Since $T_*$ is unattained, $\cost_q(T)\to\infty$ as $T\downarrow T_*$.
Indeed any uniform bound in \eqref{eq:obs} would pass to the limit
by strong continuity. For any fixed $N_0$, the costs at $X\le N_0$
are bounded uniformly on this time interval by
Proposition~\ref{prop:bounded}. The finitely many $U_N$ with
$N<N_0$ are bounded by \eqref{eq:rounded}. Hence for $T$ sufficiently
close to $T_*$ the two suprema in \eqref{eq:global} and
\eqref{eq:equivalent} are determined by $N\ge N_0$, taking $N_0$
dyadic and large. Their ratio is $1+O(N_0^{-\nu})$ by
\eqref{eq:uniformrel}. Let $N_0\to\infty$.
Appendix~\ref{sec:arithmetic} proves the operation bounds and
\eqref{eq:perturb} for the other implementations.
\end{proof}

%% file: fractions.tex
\section{A reference fraction and realization by sets}\label{sec:fractions}

For $B\equiv1$ the radial weight \eqref{eq:benchmark} has cost
bounded above and below by positive constants at all large
frequencies at a prescribed time. We prove this estimate and show
how to replace weights by indicators while preserving \eqref{eq:moments}.

\subsection{Observation in one angular component}
We write $\dd\beta(r)=|\sphere|r^{n-1}\dd r$ for the radial measure,
using probability area in the angular variable. The following
coefficient estimate will allow us to use observation on only a
radial part of the domain. Its constant for a fixed eigenvalue is
independent of the other coefficients in the same harmonic.

\begin{lemma}\label{lem:cauchy}
Let $\mathcal L$ be a finite set of distinct positive energies.
For Hilbert space vectors $v_\mu$,
\begin{equation}\label{eq:extract}
 \|v_\lambda\|^2\le 2\lambda
  \prod_{\mu\in\mathcal L\setminus\{\lambda\}}
           \left|\frac{\mu+\lambda}{\mu-\lambda}\right|^2
 \int_0^\infty\left\|\sum_{\mu\in\mathcal L}
                       \e^{-\mu t}v_\mu\right\|^2\dd t .
\end{equation}
For subsets of the spectrum in one angular degree the prefactor
at $\lambda$ is at most
$\exp(C(1+\lambda)^{1/s}\log(2+\lambda))$. If $n=1$, the bound
holds for subsets of the entire spectrum.
\end{lemma}
\begin{proof}
The scalar Gram matrix is $(1/(\mu+\nu))_{\mu,\nu\in\mathcal L}$.
Its determinant is
$\prod_{\mu<\nu}(\nu-\mu)^2/\prod_{\mu,\nu}(\mu+\nu)$.
Indeed, after clearing denominators in the matrix with independent
row and column variables the numerator is alternating in each
list. Degree comparison leaves a constant times the two Vandermonde
products. The residue at the last row variable equal to the negative
of the last column variable reduces the constant to that in one
smaller dimension, starting with one. The principal minor divided
by the determinant gives the diagonal entry of the inverse, which
is the squared coefficient norm in \eqref{eq:extract}. Pairing with
a unit vector gives the vector estimate.
For $\mu\le2\lambda$ the logarithm of each factor is at most
$C\log(2+\lambda)$ by Lemma~\ref{lem:count}, and there are
$O((1+\lambda)^{1/s})$ such terms in one degree. For the remaining
terms the sum of the logarithms is bounded by
$C\lambda\sum_{\mu>2\lambda}1/\mu\lesssim(1+\lambda)^{1/s}$,
by dyadic summation and $s>1$. In dimension one the same lemma
gives the gap and counting bounds for both parities together.
\end{proof}

We use \eqref{eq:extract} to compare two angular probabilities.
A lower bound on integrals of squares allows a corresponding loss
in each coefficient. After a fixed delay the higher harmonics
are small enough to offset this loss.

\begin{lemma}\label{lem:angularshift}
Let $n\ge2$ and let $\nu,\nu'$ be probability measures on
$\sphere$. Suppose their moments agree through degree $k\ge0$.
Consider a finite sum
\[
 u(t,\ang)=\sum_i c_i \e^{-\mu_i t}Y_i(\ang)
\]
in which each index is a radial level and a member of an orthonormal
basis of harmonics in its degree $\ell_i$, with the corresponding
energy $\mu_i$. Suppose for some $D\ge0$ that
\begin{equation}\label{eq:nu}
 \int |P|^2\dd\nu\ge \e^{-D}\int|P|^2\dd\sigma
                \quad(P\in\PP_{\max_i\ell_i}).
\end{equation}
There is a constant $C$ depending only on $n,\gamma$ such that
for every $h\ge C(1+D/(1+k)^s)$,
\begin{equation}\label{eq:angularshift}
 \int_h^\infty\!\int |u|^2\dd\nu'\dd t
                \le C\int_0^\infty\!\int |u|^2\dd\nu\dd t .
\end{equation}
\end{lemma}
\begin{proof}
Normalize the integral on the right to one, omitting the trivial
zero case. By \eqref{eq:nu} and orthogonality for $\sigma$, we can
apply Lemma~\ref{lem:cauchy} in each harmonic to get
\[
 |c_i|^2\le\exp\big(D+
                  C(1+\mu_i)^{1/s}\log(2+\mu_i)\big).
\]
For $\ell_i> k/2$ we have $\mu_i\ge c(1+k)^s$ by
Lemma~\ref{lem:count}. Also $\|Y_i\|_\infty\le C(1+\mu_i)^C$
by the constant diagonal of the projection onto its harmonic
space. Thus for $h$ as stated with a sufficiently large constant,
\[
 \sum_{\ell_i> k/2}
       \frac{|c_i|\|Y_i\|_\infty \e^{-h\mu_i}}{\sqrt{2\mu_i}}
       \le C\sum_i \e^{-\mu_i}\le C' ,
\]
by the polynomial count. The part with $\ell_i>k/2$ is therefore
bounded on $[h,\infty)$ in either space-time norm. For the other
part the norms agree, since its squared modulus has degree at most
$k$. Subtraction and the triangle inequality prove
\eqref{eq:angularshift}.
\end{proof}

In one dimension the time sum can include both parities. We obtain
an endpoint test involving only the ground state even for an
asymmetric section.

\begin{corollary}\label{cor:line}
If $n=1$ and $q$ is thick, then for $T>0$
\begin{equation}\label{eq:oned}
 \cost_q(T)<\infty\quad\Longleftrightarrow\quad
             \sup_{X\ge1} X\e^{-2\la TX}/m_0(X)<\infty .
\end{equation}
\end{corollary}
\begin{proof}
Necessity follows from \eqref{eq:singleintro}. Conversely, the
bound in \eqref{eq:oned} gives $K_0\le2\la T$, hence $D(q)<\infty$
by \eqref{eq:groundregime}. We show that every eigenvalue
$\lambda>\la$ is greater than $3\la$. On the half-line the
Dirichlet form domain has codimension one in the Neumann form
domain, so the first Dirichlet eigenvalue is no larger than the
second Neumann eigenvalue. With $G=\e^{-\la r^2/2}$,
\[
  (\Phi'G-\Phi G')'=(r^{2\gamma}-\la^2 r^2)\Phi G .
\]
The right hand side changes sign once from negative to positive,
and the Wronskian vanishes at zero and infinity. Thus
$-\Phi'>\la r\Phi$ on the positive half-line. Pairing
$H(r\Phi)=\la r\Phi-2\Phi'$ with the positive first Dirichlet
state gives the strict bound.

A unit excited state $\Psi_\lambda$ has a finite set $Z_\lambda$
of simple zeros by Lemma~\ref{lem:tails} and uniqueness. Thus
$|\Psi_\lambda|/\Phi\gtrsim_\lambda\min(1,\dist(\cdot,Z_\lambda))$,
with comparability near each zero. Removing intervals of radius
$c_\lambda m_0(X)$ about these zeros discards
at most half the ground mass, since $q_X\Phi^2$ is bounded.
Hence $m_\lambda(X)\ge c_\lambda' m_0(X)^3$.
In \eqref{eq:extract} use $v_\mu=\sqrt{q_X}\Pi_\mu g$ and
pass to the full spectrum by contraction with decay $\e^{-\la t}$.
With $I_{TX}(g)=1$, \eqref{eq:time} gives, for each fixed
$\lambda>\la$,
\[
 X\|\Pi_\lambda\e^{-TXH}g\|^2\le
    C_\lambda X\e^{-2\lambda TX}/m_0(X)^3
    \le C_{\lambda,T} X^{-2}\e^{-2(\lambda-3\la)TX}.
\]
The ground term is bounded by the same extraction and the
hypothesis. We use this argument only through $J$ of
Lemma~\ref{lem:end}, then \eqref{eq:tail} and
Proposition~\ref{prop:bounded}.
\end{proof}

\subsection{A smooth fraction at a given minimal time}
From now on $n\ge2$. Fix $T_0>0$ and set
\begin{equation}\label{eq:benchmark}
 K_*=2\la T_0,\qquad D_*= \alpha K_*^{1/\alpha},\qquad
 w(r)=Y^{3/2+\alpha}B(Y)\e^{-D_*Y},\qquad Y=r^{-\kappa}
\end{equation}
for all sufficiently small $r$. Here $B\ge1$ is smooth,
nondecreasing and $B(2Y)\le2 B(Y)$ for large $Y$.
We may pass from \eqref{eq:benchmark} to $w=1$ on a fixed
small interval of radii, keeping $0\le w\le1$, and then use
full observation. We also write $w$ for the radial weight
$x\mapsto w(|x|)$. All weights with this fraction obey
\eqref{eq:mass} with the same constants.

The next observation identifies the radii that suffice for control
of this weight. For $X>0$ and fixed $0<b_-<b_+$ put
\begin{equation}\label{eq:zone}
          \mathcal J_X=\{r:b_-X\le r^{-\kappa}\le b_+X\}.
\end{equation}
We choose $b_-<K_*^{-\kappa/p}<b_+$.

\begin{lemma}\label{lem:saddle}
For every weight $q$ with fraction \eqref{eq:benchmark} we have
\begin{align}
 m_0(X)&\asymp X B(X)\e^{-K_* X},                              \label{eq:saddle}\\
 \int_{|z|/\sqrt X\notin\mathcal J_X} q_X(z)\Phi(z)^2\dd z
       &\le C\e^{-(K_*+c)X}.                                 \label{eq:off}
\end{align}
For large $X$, $C_q(X,T_0)\ge c/B(X)$. We have the reverse bound
$C_q(X,T_0)\le C/B(X)$ if $q=w$ on the radii $\mathcal J_X$.
More generally it suffices that for almost every
$r\in\mathcal J_X$ there is an integer $k\ge0$ such that
$q(r\ang)\dd\sigma(\ang)/w(r)$ agrees with $\sigma$ through
degree $k$ and
\begin{equation}\label{eq:saddlelower}
             q(r\ang)\ge w(r)\exp(-C_0(1+k)^s)
                            \quad\text{a.e.\ in angle}.
\end{equation}
The bounds are uniform over the angular choices for fixed $C_0$.
\end{lemma}
\begin{proof}
Write $|z|=X^{1/p}t$. Then $Y=Xt^{-\kappa}$ and the exponential
factor in the integral is given by
\[
 \varphi(t)=a t^p+D_*t^{-\kappa},\qquad
 t_* = K_*^{1/p},\qquad \varphi(t_*)=K_* .
\]
Indeed $t_*^{p+\kappa}=D_*/\alpha$ and $t_*$ is the unique
minimum, with $\varphi''(t_*)>0$. On any compact subinterval
of $0<t<\infty$ the density in $\dd t$ is comparable to
\[
       X^{(1-\gamma)/p+3/2+\alpha} B(X)\e^{-X\varphi(t)}
           =X^{3/2} B(X)\e^{-X\varphi(t)}
\]
by Lemma~\ref{lem:tails} and the doubling bound on $B$.
On a neighbourhood of $t_*$ the integral of
$\exp(-X(\varphi-K_*))$ is comparable to $X^{-1/2}$ by quadratic
upper and lower bounds. Off the interval in \eqref{eq:zone} the
phase exceeds $K_*$ by a fixed positive amount. The density there,
while the formula for $w$ applies, is bounded by a polynomial in
$X,t,t^{-1}$ times $\e^{-X\varphi(t)}$ since $B(Y)\le C(1+Y)$.
Integration costs at most a polynomial times the exponential with
a slightly smaller gap, as $\e^{-\varphi}$ is integrable against
these powers. Beyond the cut for $w$ we have $|z|\gtrsim\sqrt X$
and the ground tail is $O(\exp(-c X^{p/2}))$ in squared norm.
This proves \eqref{eq:saddle} and \eqref{eq:off}.

The ground state gives the lower cost bound. To prove the upper
bound, normalize $I_{TX}(g)=1$ at $T=T_0$. Apply Lemma~\ref{lem:angularshift} at
$r=|z|/\sqrt X\in\mathcal J_X$ with
$\dd\nu=q(r\ang)\dd\sigma/w(r)$ and $\nu'=\sigma$.
Condition \eqref{eq:saddlelower} gives \eqref{eq:nu} for all
degrees. Multiplying by $w(r)$ and integrating in the scaled
radius, we obtain from \eqref{eq:time}
\[
 \int_h^\infty\!\int_{|z|/\sqrt X\in\mathcal J_X}
       w(|z|/\sqrt X)|\e^{-tH}g|^2\dd z\dd t\le C .
\]
The inequality passes from finite spectral sums to $g$ by
contraction with decay $\e^{-\la t}$ and boundedness of the two
weights. By orthogonality we may now apply \eqref{eq:extract}
in each harmonic starting at $h$. On these radii every fixed radial
eigenfunction has absolute value comparable to $\Phi$ for large $X$
by Lemma~\ref{lem:tails}. Its squared mass with weight $w$ on this
region is thus at least $c_\lambda m_0(X)$ by \eqref{eq:off}.
For $\lambda\le J$ we sum over the finitely many harmonics and
undo the shift at cost at most $\e^{Jh}$ in norm to get
\[
             \|\Pi_\lambda g\|^2\le C_J/m_0(X).
\]
The upper bound follows from \eqref{eq:fibers}, \eqref{eq:saddle}
and \eqref{eq:tail}.
\end{proof}

Suppose a modified fraction $w$ satisfies \eqref{eq:mass},
\eqref{eq:off} and the lower bound in \eqref{eq:saddle}.
Under the angular hypotheses of Lemma~\ref{lem:saddle} on
$\mathcal J_X$, its proof still gives $C_q(X,T_0)\le C/B(X)$.
It suffices there to have $q=w$ or agreement of the normalized
law with $\sigma$ through $k$ together with \eqref{eq:saddlelower}.
The lower cost bound at a given $X$ uses only the upper bound in
\eqref{eq:saddle} at that $X$.

For individual eigenspaces these three radial bounds suffice
with finitely many moments. Let $\ell_J$ be the largest angular
degree at energies $\lambda\le J$ in Lemma~\ref{lem:end}.
Assume $q(r\ang)\dd\sigma(\ang)$ agrees with $w(r)\dd\sigma$
through $2\ell_J$ for almost every $r\in\mathcal J_X$. Agreement
through a degree tending to infinity as $r\downarrow0$ suffices
for large $X$. This covers all angular products in $|f|^2$ for
$f\in\E_\lambda$, $\lambda\le J$. Orthogonality and
Lemma~\ref{lem:tails} then give $m_\lambda(X)\ge c_J m_0(X)$.
For $\lambda>J$ we apply \eqref{eq:tail} to the pure input
normalized by observation. Hence
\begin{equation}\label{eq:pure}
 \sup_\lambda\frac{2\lambda X\e^{-2\lambda T_0X}}
     {(1-\e^{-2\lambda T_0X})m_\lambda(X)}
          \le C/B(X).
\end{equation}
This conclusion holds for whole eigenspaces even at an accidental
coincidence of radial eigenvalues of different degrees.

\subsection{Preserving the tables by indicators}
The annuli $S_N$ shrink to zero, so only finitely many of them
contain any fixed positive radius. This will let us realize all
the tests at once. We give the measure-theoretic argument for
a finite set of possible labels, so that it applies also to a
pair of indicators.

\begin{lemma}\label{lem:binary}
Let $\mathcal B$ be finite and
$p_b(r,\ang)\ge0$, $b\in\mathcal B$, be jointly measurable, with
$\sum_b p_b=1$. At each $r>0$ let a finite list of bounded angular
functions be given, measurably in $r$, with measurably varying
length. There is a measurable label $b(r,\ang)\in\mathcal B$ such
that, for almost every $r$, every $b_0\in\mathcal B$ and every
function $P$ on the list,
\[
 \int_{\sphere}\ind_{\{b(r,\ang)=b_0\}}P(\ang)\dd\sigma(\ang)
        =\int_{\sphere} p_{b_0}(r,\ang)P(\ang)\dd\sigma(\ang).
\]
\end{lemma}
\begin{proof}
First fix a radius. In the product of the unit balls of
$L^\infty(\sigma)$ consider the compact convex set of probability
vectors of functions satisfying the given integral equalities.
Compactness here is in the weak star topology, which is metrizable
on these balls since $L^1(\sigma)$ is separable.
Successively maximize a countable separating family of continuous
linear functionals from $L^1(\sigma)^{\mathcal B}$, retaining all
maximizers at each step. The nested compact faces have a unique
common point, which is extreme. If two coordinates were bounded
below by a positive number on a set of positive area, split this set
into more pieces of positive area than there are moment conditions
on one coordinate. This is possible since $\sigma$ is nonatomic.
A nonzero bounded linear combination of their indicators has all
the prescribed test integrals zero. Adding and subtracting small
multiples in the two coordinates contradicts extremality. Thus
the chosen vector is a label almost everywhere.

For measurability, work in the fixed compact metric space of
probability vectors before the integral constraints. For any fixed
compact subset, the minimum there of the sum of absolute errors in
the finitely many equations is measurable in $r$. Indeed it is the
infimum over a fixed countable dense subset, with the equations
extended by zero where absent. Consequently the event that a face
meets a fixed closed superlevel set of the next functional is
measurable. Induction gives measurable maximizing values. Testing
intersection with any fixed closed subset at every step gives
measurability of the unique limit by compactness. To obtain a
joint representative, average each chosen coordinate on refining
finite angular partitions generating the Borel sets. The averages
are jointly measurable by weak star measurability, and converge
almost everywhere in angle at each radius by differentiation
along the partitions. Taking the limiting label where it exists
and a fixed label elsewhere proves the assertion.
\end{proof}

For a single weight we take labels $0,1$ and include in the list
a basis of $\PP_{2N}$ whenever $r\in S_N$. This preserves
\eqref{eq:moments} for every $N$. We may include the constant
function and any additional finite degree at each radius.
For a pair $q_1,q_2$ of weights take labels $(i,j)\in\{0,1\}^2$
with probabilities
\begin{equation}\label{eq:couple}
 p_{11}=\min(q_1,q_2),\quad p_{10}=q_1-p_{11},\quad
 p_{01}=q_2-p_{11},\quad p_{00}=1-\max(q_1,q_2).
\end{equation}
Since $p_{10}+p_{01}=|q_1-q_2|$, including the constant function
preserves $\int |q_1(r\ang)-q_2(r\ang)|\dd\sigma(\ang)$.
When $k'<\infty$ in \eqref{eq:schedule}, we include a basis
through $k'$. When $k<k'=\infty$, we include a basis through
$k$. The tolerance through all degrees is equivalent to
\begin{equation}\label{eq:tv}
 \int|q_1(r\ang)-q_2(r\ang)|\dd\sigma(\ang)\le \epsilon(r)w(r).
\end{equation}
Indeed continuous functions approximate the sign of the difference
in $L^1$ of its absolute measure with sup norm at most one, and
polynomials are uniformly dense in the continuous functions.
When $k=\infty$ the weights coincide in angle almost everywhere,
and \eqref{eq:couple} gives identical labels in the two coordinates.
Thus in each case Lemma~\ref{lem:binary} preserves all the
conditions in \eqref{eq:schedule}.

For Theorem~\ref{thm:sharp}(2) and (3) the probabilities will vary
continuously on intervals of radii and will be bounded away
from zero locally. Under these extra hypotheses we can choose
open sets. We retain moment equations for the labels themselves
to prescribe also the measure of the symmetric difference.

\begin{lemma}\label{lem:open}
Let $I\subset(0,\infty)$ be an open interval, $n\ge2$, and
$p_0,\ldots,p_m$ probabilities as in Lemma~\ref{lem:binary}.
Assume that $r\mapsto p_i(r,\cdot)$ is continuous in $L^\infty$
on $I$ and that on compact subintervals all $p_i$ have a common
positive lower bound. For every finite $k$ the moments of all
labels through degree $k$ can be realized by disjoint open subsets
of $I\times\sphere$, at every radius except a countable set.
\end{lemma}

\begin{proof}
Let $P$ be the column of a real basis of $\PP_k$, of length $l$.
It suffices to construct the sets near each $r_0\in I$.
Indeed one can take maximal dyadic intervals of length at most
one whose closures lie in such neighbourhoods. Their interiors
are disjoint and cover $I$ up to dyadic endpoints.

We first reserve small disjoint patches on the sphere to adjust
the moments. For each $1\le i\le m$ choose $l$ points at which
the vectors of values of $P$ form a basis. Linear independence
gives such points, and by perturbation we may take all $ml$
points distinct. About each point take a small coordinate box
centred there. In a box for $i$ assign label $i$ where the
first coordinate is below a parameter and label zero where it is
above. At parameter zero the derivative of the vector of integrals
of $P$ for label $i$ is the integral of $P$ against the coordinate
density on the middle slice. After division by the integral of
the density, this vector tends to the vector at the centre as
the box shrinks. This includes one-dimensional charts.
Consequently the derivative of the map from the $ml$ parameters
to all the patch moments for labels $1,\ldots,m$ is invertible,
by its block diagonal form.

Let $A$ be the complement of the closed boxes. We can correct
$p_i(r_0,\cdot)$ on $A$ to match the desired full moments after
the assignment at parameter zero. In fact the error for each
label is $O(\sigma(A^c))$ and
$\int_A PP^t\dd\sigma$ has uniformly bounded inverse for small
boxes. Adding a linear combination of the entries of $P$ on $A$
with coefficients of that order corrects each moment vector.
The corrections sum to zero because the errors do. By the positive
lower bounds these are still probabilities for small enough boxes.

Fix the boxes. On $A$ the corrected moments can be approximated
arbitrarily closely by a partition into disjoint open sets up to
a null set. To see this, divide $A$ into small open pieces of
small diameter up to boundaries of zero area, using a fine
Cartesian grid. In each piece cut successive slices by one
coordinate with areas equal to the integrals of the corrected
probabilities there. Coordinate level sets have zero area, and
the errors in the moments tend to zero by uniform continuity of
$P$. Use one such partition, fixed in $r$. By the inverse function
theorem the patch parameters can absorb all sufficiently small
errors. Taking the partition sufficiently fine, we can thus
realize the target moments on a neighbourhood of $r_0$ with
parameters continuous in $r$. Label zero has the required moments
by subtraction. Strict inequalities in the boxes and the fixed
open pieces in $A$ give the asserted open sets.
\end{proof}

%% file: transfer.tex
\section{Transfer of control between thick sections at a given time}\label{sec:transfer}

When does \eqref{eq:schedule} guarantee transfer for every pair of
thick sections? We start on one annulus. If the first section has
a large quotient and the second a bounded one, we must retain
control on the second at other scales. Full observation elsewhere
leaves only finitely many scales to check.

For example, put $Y=r^{-\kappa}$. By Theorem~\ref{thm:fixed},
agreement in \eqref{eq:schedule} with
\[
 k'(r)\ge cY^{1/\alpha},\qquad
 \epsilon(r)\le\exp(-bY^{s/\alpha})\qquad (b,c>0)
\]
near zero suffices for transfer between thick sections at every
positive time. Indeed, we can multiply every $R_N$ by a fixed dyadic factor
$\eta\in(0,1]$. Lemma~\ref{lem:trial} still applies, since
$L^p\asymp_\eta d_N$ in \eqref{eq:major} and the upper bound on
$L$ only improves. For $\eta$ small enough we have $k'\ge2N$
and $\epsilon\le2^{-C d_N}$ throughout the resulting $S_N$,
since $Y\ge(16/\eta)^\kappa N^\alpha$. The two tables
\eqref{eq:moments} differ by at most this error, by
\eqref{eq:schedule} and the unit bound on their integrands.
For general data we need to account also for the locations of
radii with lower accuracy.

\subsection{Comparison on a single annulus}
For a dyadic $N$ put
\begin{equation}\label{eq:neighbours}
 \Gamma_N=\{M:S_M\cap S_N\ne\varnothing\},\qquad
             \Gamma_N^0=\{M\in\Gamma_N:M\le N^3\}.
\end{equation}
The set $\Gamma_N$ is finite and $\min\Gamma_N\to\infty$.
In fact the outer radii tend to zero and every fixed annulus has
positive inner radius. We take $N$ large enough that the data of
\eqref{eq:schedule} are specified throughout $S_N$.

Call $q_+,q_-$ an admissible pair on $S_N$ if they are weights
satisfying \eqref{eq:schedule} there, including equality of fractions,
and both are one off $S_N$. The sign $+$ denotes the section for
which we impose upper bounds. For integers $B,K\ge1$ consider the
feasibility problem
\begin{equation}\label{eq:local}
 \begin{gathered}
 q_+,q_-\ \text{admissible on }S_N,\\
 F_M(q_+,T)\le B\quad(M\in\Gamma_N^0),\qquad F_N(q_-,T)\ge K .
 \end{gathered}
\end{equation}
We will show that the assertion
\begin{equation}\label{eq:uniform}
 \text{for every $B$ there is $K$ such that \eqref{eq:local}
 is infeasible for all sufficiently large $N$}
\end{equation}
is equivalent to the infeasibility condition in Theorem~\ref{thm:transfer}.
We first explain its meaning for the equation.

\begin{proposition}\label{prop:join}
If \eqref{eq:uniform} holds, control at $T$ transfers to every
thick section agreeing to the specified accuracy with a thick
section controllable at $T$. If \eqref{eq:uniform} fails, there are
two fixed thick sets obeying \eqref{eq:schedule} with common
minimal time $T$ and opposite attainment decisions. Given any
$\Psi(M)\to\infty$, the failing set can be chosen so that
$G_M(q_-,T)\le\Psi(M)$ eventually.
\end{proposition}

\begin{proof}
Suppose transfer fails for a pair of thick sections. For the
controllable section $D(q_+)<\infty$ by Proposition~\ref{prop:rate}. The
fractions agree near zero, so $D(q_-)<\infty$ too. By
Propositions~\ref{prop:bounded} and~\ref{prop:comparison},
$F_M(q_+,T)$ stays bounded for large $M$ and $F_N(q_-,T)$ is
unbounded along a sequence $N\to\infty$. On replacing both
sections by one off $S_N$, we leave $F_N(q_-,T)$ unchanged
and do not increase any $F_M(q_+,T)$. This contradicts
\eqref{eq:uniform}.

For the converse we construct a pair on each of a sequence of
annuli, limit the increase of the cost, and then pass to fixed
indicators.

\step{1}{All neighbouring scales}
If \eqref{eq:uniform} fails, there is an integer $B\ge1$ such
that for every integer $K\ge1$ and every $N_0$ there exists a
dyadic $N\ge N_0$ for which \eqref{eq:local} is feasible.
For such a pair replace each weight by
\[
                 (1-\rho_N)q+\rho_N,\qquad \rho_N=2^{-4d_N}.
\]
These weights are still admissible. The upper bounds persist.
The change in $A_{q_-}$ at scale $N$ is at most
$C_T N^C\rho_N|c|^2$, since the pointwise Taylor remainder in
the proof of Lemma~\ref{lem:taylor} bounds the observed basis
functions uniformly. Relative to $2^{-d_N}|c|^2$ this is $o(1)$.

For $M>N^3$ both new weights satisfy
\[
 G_M(q,T)\le \rho_N^{-1}
             \frac{2\la M}{\exp(2\la MT)-1}.
\]
Indeed the quotient for full observation is diagonal in the
eigenfunctions and $z/(\e^{Tz}-1)$ decreases for $z>0$.
The right side tends uniformly to zero since $d_N=O(N^s)$
and $s<2$. By \eqref{eq:easy}, $F_M(q,T)\le1$ there for large
$N$. Hence $F_M(q_+,T)\le B$ on \emph{all} of $\Gamma_N$, and
$F_N(q_-,T)\ge(1-o(1))K$.

\step{2}{Prescribing the size of a failure}
For each integer $j>B+1$ we first fix $K\ge 2j$ and then choose
$S_N$ as in Step~1 with $\min\Gamma_N\ge j^2$ and
$\inf_{M\in\Gamma_N}\Psi(M)\ge j^2$.
For $0\le t\le1$, the pair
$q_+,(1-t)q_++tq_-$ remains admissible. The maximum of
$F_M((1-t)q_++tq_-,T)$ over $M\in\Gamma_N$ is continuous in
$t$ by \eqref{eq:den}--\eqref{eq:F} and finiteness of the set of
indices. We can choose $t$ so that the maximum equals $j$.

Between successive choices we insert another annulus $S_L$ on
which both sections are the same radial weight \eqref{eq:benchmark}
with $T_0=T$ and $B(Y)=1$. In this use of \eqref{eq:benchmark}
the constant function is independent of the bound $B$ in
\eqref{eq:local}. With full observation outside $S_L$, both
quotients $F_M$ are bounded uniformly for large $M$ by monotonicity,
Lemma~\ref{lem:saddle} and \eqref{eq:easy}. At $M=L$ they are
bounded below by a fixed positive constant, by
\eqref{eq:two} applied to the radial weight on the whole space.
The test at $L$ sees only $S_L$.

\step{3}{A fixed pair}
In both choices take the indices so late that their sets of
neighbours are successively disjoint. This is possible by
\eqref{eq:neighbours}. Each $S_M$ meets at most one selected
annulus. Use the chosen sections on the selected annuli and
observe everywhere else. The values of $F_M$ agree with those
for the corresponding single extension, or for full observation.
Lemma~\ref{lem:binary} with \eqref{eq:couple} gives two indicator
sections preserving these values and \eqref{eq:schedule}. They
contain the exterior of a ball up to a null set.

On the first section $F_M(q_+,T)$ is bounded for large $M$.
By Proposition~\ref{prop:comparison}, $D(q_+)<\infty$ and
$G_M(q_+,T)$ is bounded. Control at $T$ follows by \eqref{eq:global}
and Proposition~\ref{prop:bounded}. Equal fractions near zero give
$D(q_-)=D(q_+)$, so \eqref{eq:two} applies to both. The lower bound
at the inserted indices $L$ and \eqref{eq:forward} preclude
any smaller time on the first section. On the second,
$G_M(q_-,T)$ is unbounded, but is at most $Cj$ on the neighbours
of the $j$th chosen failure and bounded elsewhere for large $M$.
Thus $G_M(q_-,T)\le\Psi(M)$ eventually, and
$G_M(q_-,T)=O(1+\sqrt M)$. By \eqref{eq:forward} control holds
at every larger time.
\end{proof}

\subsection{Finite linear programs from the angular accuracy}
We next eliminate the functions $q_\pm$ from \eqref{eq:local}.
It is enough to approximate all the quotients involved there
with a uniform error tending to zero. The explicit mesh sizes
below allow very irregular measurable degree and tolerance
functions.

\begin{construction}\label{con:lp}
Fix $N,T,B,K$ as in \eqref{eq:local}, and set
\begin{equation}\label{eq:mesh}
       H_*=2^{N^8},\qquad h=H_*^{-100(n+1)}.
\end{equation}
We use the following finite data.

\clause{Radial cells}
Divide the interval of radii of $S_N$ into intervals of length at
most $h$, using the mesh $h$ and all endpoints of the rings
in \eqref{eq:moments} for $M\in\Gamma_N^0$. Within each interval
group the radii by the three values
\[
  d_1=\min(k,H_*),\qquad d_2=\min(k',H_*),\qquad
  e=h\lceil\epsilon/h\rceil .
\]
For each resulting cell $A$ use its volume
$\int_A \dd(r^n)$, given to absolute error $h^4$ and clipped to
be nonnegative. Denote the reading by $v_A$ and the midpoint
of the underlying interval by $r_A$. A zero reading can be used
without deciding whether the cell is empty.

\clause{Directions}
Take cubes of the Cartesian mesh $h^2$ in $\R^n$ with centres
in $1/2<|x|<1$. Project their centres radially to the sphere,
using equal weights $1/J$ for the resulting list
$\theta_1,\ldots,\theta_J$. Repeated directions are allowed.
One may move each direction by at most $h^2$ to a rational point
on the sphere, using stereographic coordinates.

\clause{Variables on each cell}
Choose $0\le a_i^+,a_i^-\le1$ and let
$m=(2J)^{-1}\sum_i(a_i^++a_i^-)$. Use two signed vectors
$\xi^1,\xi^2\in\R^J$ subject to the linear constraints
\begin{equation}\label{eq:grid}
 \begin{aligned}
  \sum_i|\xi^1_i|&\le h,\qquad \sum_i|\xi^2_i|\le e m+h,\\
  \sum_{i=1}^J\left(\frac{a_i^+-a_i^-}{J}-\xi_i^l\right)
                    \theta_i^\beta&=0
                    &&(|\beta|\le d_l,\ l=1,2).
 \end{aligned}
\end{equation}
Absolute values are implemented with upper bounds on both signs.
The variables are separate for each cell.

\clause{Observation integrals}
For each $M\in\Gamma_N^0$ use full observation off $S_N$.
In the part on $S_N$, the normalized integral of a spatial factor
$f(v)$ in \eqref{eq:den} is replaced by
\begin{equation}\label{eq:quadrature}
       R_M^{-n}\sum_A v_A\,\frac1J
          \sum_{i=1}^J a_i^\pm(A) f(r_A\theta_i/R_M).
\end{equation}
The function $f$ includes its ring restriction at scale $M$.
The factor $R_M^{-n}$ corresponds to $\dd\pi(v)$.
Other terms in \eqref{eq:den} and the numerator are unchanged.
Write $\widehat A_\pm$ for the resulting denominators at the
scale under consideration.

\clause{Inequalities}
At each $M\in\Gamma_N^0$ take finite $h$-nets in $[1,2^p]$ and
in the unit sphere of real admissible arrays at that scale.
For example, round in orthonormal coordinates to a mesh
$h/(4\sqrt{D})$ in dimension $D$, then normalize the nonzero
vectors. Impose at every net pair the inequality
\begin{equation}\label{eq:upperlp}
                   E(c)\le B\widehat A_+(c;T,u).
\end{equation}
For each net pair at $N$ use a separate linear feasibility program,
consisting of \eqref{eq:grid}, \eqref{eq:upperlp} and the one
additional inequality
\begin{equation}\label{eq:lowerlp}
                   E(c)\ge K\widehat A_-(c;T,u).
\end{equation}
\end{construction}

The nets in Construction~\ref{con:lp} give approximations
within fixed additive slack in \eqref{eq:local}. To justify this
slack, the important point is that every feasible angular array
must yield sections obeying the \emph{exact} constraints even for
degrees exceeding $H_*$. We give the conversion in detail.

\begin{lemma}\label{lem:grid}
The maxima in \eqref{eq:F} for an admissible pair in
\eqref{eq:local} can be matched to absolute error $o(1)$ by the
corresponding net maxima with \eqref{eq:grid} and
\eqref{eq:quadrature}. Conversely, for every array satisfying
\eqref{eq:grid} there is an admissible pair with the same error
bound. Both bounds are uniform in $M\in\Gamma_N^0$, in the angular
data and in the choices of the sections or arrays, for fixed $T$.
\end{lemma}

\begin{proof}
We first transfer bounded angular densities to and from the grid.
We then restore exact agreement, and finally estimate the error
in the quotients.

\step{1}{Averages on the sphere}
For $0\le f\le1$ on the sphere there are numbers $0\le a_i\le1$
such that, for every Lipschitz $P$,
\begin{equation}\label{eq:cubes}
 \left|\int fP\dd\sigma-\frac1J\sum_i a_i P(\theta_i)\right|
           \le C h^2(\|P\|_\infty+\Lip(P)).
\end{equation}
Conversely any such array gives a density with this property.
Indeed, extend $f$ constantly along rays and average it on the
cubes. The symmetric difference between their union and the
annulus $1/2<|x|<1$ has volume $O(h^2)$. The directions on each
cube vary by $O(h^2)$. These facts give \eqref{eq:cubes} after
normalization by the volume of the annulus. Conversely, extend the
array constantly on each cube and by zero elsewhere and take the
normalized radial average on the annulus.

For $P\in\PP_d$, $\Lip(P)\le C(1+d)^2\|P\|_\infty$ by restricting
to great circles and estimating the Fourier coefficients by the
supremum. Since the directions form a $Ch^2$-net, for $d\le H_*$
we have
\[
    \|P\|_\infty\le(1+C h^2 H_*^2)\max_i|P(\theta_i)|.
\]
Averaging an admissible pair in $r$ with measure $\dd(r^n)$ on a
cell preserves agreement through $d_1$ and the bound with $e$
through $d_2$. Apply \eqref{eq:cubes} to both averages, using
zero densities on null cells. The resulting difference functional
on the grid has norm at most $h$ on $\PP_{d_1}$ and $em+h$ on
$\PP_{d_2}$ for the grid sup norm, since $h^2 H_*^2=o(h)$.
By finite-dimensional Hahn--Banach these bounds are equivalent
to the existence of the two vectors in \eqref{eq:grid}.

\step{2}{Exact constraints at all degrees}
Conversely, lift the arrays in \eqref{eq:grid} by
\eqref{eq:cubes}. Denote the two lifted densities by $f_+,f_-$.
Their difference on the two polynomial spaces has norm at most
$C h$ and $em+C h$, respectively, for the spherical sup norm.
Their average fraction differs from $m$ by $O(h^2)$.

Let $J_H$ be the integral operator with kernel
$c_H(1+\ang\cdot\theta)^H$, normalized to have integral one,
and use $H=H_*$ in this step. It is a positive self-adjoint
contraction on $L^2$ and a contraction on $L^\infty$. Its range
lies in $\PP_H$, and it preserves each $\PP_d$ as a subspace.
Indeed, averaging a monomial of degree $j$ at fixed
$\ang\cdot\theta=u$ amounts to substituting
$\theta=u\ang+\sqrt{1-u^2}\,\eta$ with $\eta$ uniform on the
unit sphere of $\ang^\perp$. The odd moments of $\eta$ vanish
and its moments of order $2l$ are linear combinations of products
of $l$ entries of $I-\ang\ang^t$. This follows by polarizing
the $2l$th moment of a linear form. The averaged monomial thus
has degree at most $j$ in $\ang$.
Under the kernel the variable $(1+u)/2$ has beta parameters
$H+(n-1)/2,(n-1)/2$. Hence
\begin{equation}\label{eq:smooth}
             \|J_H P-P\|_\infty\le C H^{-1/2}\Lip(P)
\end{equation}
by Cauchy--Schwarz and $|\ang-\theta|^2=2(1-u)$.

Write $g_\pm=J_H f_\pm$. For any radius in the cell the bounds
on $g_+-g_-$ now hold through the full degrees $k,k'$, with
right sides $C h$ and $\epsilon m+C h$. In fact
$J_H P\in\PP_{\min(d,H)}$ for $P\in\PP_d$ and $e\le\epsilon+h$.
If $k'=\infty$, the bound holds also for every bounded measurable
test by the range and contraction properties.

We correct the signed difference using orthogonal projection
$P_l$ onto $\PP_l$ in $L^2(\sigma)$. Its kernel is bounded by
$\dim\PP_l\le C(1+l)^{n-1}$ by rotation invariance on the diagonal
and Cauchy--Schwarz. Thus the sup norm of $P_l(g_+-g_-)$ is
at most $C(1+l)^{n-1}$ times the difference norm on $\PP_l$.
At radius $r$ set
\[
   l=\begin{cases}
          d_2,&\epsilon<h^{1/4},\\
          d_1,&\epsilon\ge h^{1/4},
       \end{cases}
 \qquad
 v=P_l(g_+-g_-),\qquad \eta=h^{1/8},\qquad
 q_\pm=(1-\eta)(g_\pm\mp v/2)+\eta/2 .
\]
In both cases $\|v\|_\infty\le C H^{n-1}h^{1/4}=o(\eta)$.
The weights belong to $[0,1]$, have common fraction
$(1-\eta)(m+O(h^2))+\eta/2$, and agree through $k$.
If a corrected degree is at least $H$, the difference is zero
since $g_+-g_-\in\PP_H$. For $\epsilon<h^{1/4}$ there is
agreement through $k'$. For $\epsilon\ge h^{1/4}$ we have the
stronger estimate $\|v\|_\infty\le C H^{n-1}h$. The error
$O(H^{n-1}h)$ in the tolerance bound is absorbed by
$\epsilon\eta/2\ge h^{3/8}/2$. Thus \eqref{eq:schedule} holds
exactly, including \eqref{eq:tv}. All choices on a cell depend
measurably on $r$.

\step{3}{Errors in the quotients}
We have $d_M=O(N^6)$ for $M\le N^3$. On each ring the spatial
factors in a product of observed functions and their first
derivatives in radius and direction are bounded by
$2^{O_{n,p}(N^6)}=H_*^{o(1)}$. This follows from the coefficient
bound of Lemma~\ref{lem:taylor} and the factors $2^l,R_M^{-1}$
in normalization. All ring boundaries used in this estimate were
included in the radial partition. The number of cells is
$O(H_*^2 h^{-2})$, so the accumulated error of the volume readings
is $O(H_*^2 h^2)$. In the forward construction the variation in
radius is at most $h$ times the derivative bound and the angular
error is given by \eqref{eq:cubes}. In the reverse construction
we also use \eqref{eq:smooth} and the correction of size $O(\eta)$.
Including the polynomial number of terms and the factors $R_M^{-n}$
in \eqref{eq:quadrature}, the absolute error in each observed
form on unit arrays is at most $H_*^{-1/2+o(1)}$.

For fixed $T$ the norms of all matrices in \eqref{eq:E}--\eqref{eq:F}
and their $u$ derivatives are bounded by $H_*^{o(1)}$. This
follows from \eqref{eq:basis}, the polynomial time degrees on
intervals of length at least $M^{-5}$, and $W_M\le O(N^6)$.
For the Laplacian of $t^{pk}$, the smallest positive $pk$ is
greater than two. The same denominator lower bound
$2^{-d_M}=H_*^{-o(1)}$ holds on unit arrays in both calculations,
since the quadrature weights are nonnegative. Therefore the
quotient error tends to zero, and the Lipschitz constant in the
unit array and $u$ is at most $H_*^{o(1)}$. Replacing the two
compact sets by the stated nets costs another $o(1)$.
\end{proof}

For fixed $n,p,T,B,K$ we can use rational programs with at most
$2^{N^C}$ bits for the list at $N$, given dyadic volume readings.
We impose \eqref{eq:grid} exactly using rational directions.
Stereographic coordinates from either pole are bounded on the
opposite hemisphere, so $O(\log(1/h))$ bits per coordinate
suffice before taking powers.
In \eqref{eq:upperlp} and \eqref{eq:lowerlp} round the entries of
the two denominator expressions and the numerator to absolute
precision $h^{2n+10}$ per coefficient. Each row uses at most
$O(H_*^2 h^{-2})$ cells and $O(h^{-2n})$ directions per cell.
Since $0\le a_i^\pm\le1$, the total rounding error per form at
a net point is $O(H_*^2 h^8)=o(h)$. The denominators remain positive,
and the quotient errors in Lemma~\ref{lem:grid} are still $o(1)$.

For these approximations one can use the binary choices in
Appendix~\ref{sec:arithmetic} consistently on all scales.
The underlying intervals end at dyadic mesh points or ring and annulus
boundaries, fixed before reading the angular data. Ring boundaries
in radius involve at most a factor $\sqrt 2$. In evaluating
\eqref{eq:quadrature} use the polynomial of the specified ring.
Integrals off $S_N$ use \eqref{eq:integrals}. An orthonormal basis
for the nets can be obtained by rational orthogonalization followed
by normalization. The coefficient bounds in Step~3 allow the
rounding with polynomially many bits of $p,T$ once the integer
parameters have been fixed. The array dimensions are polynomial in
$N$, so each net has at most $2^{N^C}$ points. The numbers of
cells, directions and monomials in \eqref{eq:grid} and the bit
lengths of the powers of their coordinates obey the same bound.
Increasing $C$ accounts for the full list at $N$. Condition~(3)
of Theorem~\ref{thm:transfer} still involves infinitely many scales.

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
\partproof{1 $\Rightarrow$ 2}
Apply the transfer property at the common minimal time.

\partproof{2 $\Rightarrow$ 3}
If the linear programs are feasible for some fixed $B$, arbitrarily
large $K$ and arbitrarily late scales for each such $K$, the
reverse implication in Lemma~\ref{lem:grid} gives
\eqref{eq:local} with $B+1,K-1$ at arbitrarily late scales.
Proposition~\ref{prop:join} then gives a pair with opposite
attainment decisions at the common minimal time $T$.

\partproof{3 $\Rightarrow$ 1}
If transfer fails, Proposition~\ref{prop:join} implies failure
of \eqref{eq:uniform}. For a fixed $B$ and every $K$, we then
have \eqref{eq:local} with $B,K+1$ on arbitrarily late scales.
By Lemma~\ref{lem:grid} some program with $B+1,K$ is feasible
on arbitrarily late scales. This contradicts the third condition.
\end{proof}

%% file: sharpness.tex
\section{Angular agreement and cancellation at the minimal time}\label{sec:sharpness}

We prove Theorem~\ref{thm:sharp}. In part~(1) we compare observations
after a fixed delay in oscillator time. In parts~(2) and (3) we
choose a smooth fraction for which single energies are well observed.
We concentrate angular mass near directions where high harmonics
interpolate prescribed values, so their time exponentials can cancel
the ground state signal. A smaller part of the mass distinguishes
the sections. Part~(4) uses a measurable modification of the fraction.

\subsection{Transferring a bound outside a small set of radii}
The available degree $L(Y)$ can be as small as a constant times
$Y^{1/s}$. We first reduce to a band of energies of order $X$
on radii where $Y$ is at least a fixed multiple of $X$.
For this reduction we use the estimate of
Appendix~\ref{sec:amplification} on angular polynomials of higher
degrees. On the resulting band Lemma~\ref{lem:angularshift} will
give a comparison uniform in the common moments.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(1)}]
Fix the two thick sections $q_1,q_2$ and write $F(r)$ for their
common volume on small balls. They have the same $D$ in
\eqref{eq:volume}. If it is infinite both costs are infinite for
every time by Proposition~\ref{prop:rate}. Otherwise assume
\eqref{eq:mass} and fix $T_2\ge T\ge T_1>0$.
Write $I_u^{(i)}$ for \eqref{eq:I} with $q_i$.
We give the reduction and comparison in three steps.

\step{1}{Radii contributing to the cost}
Let $t_1=\min(1,T_1)$ and fix the terminal cutoff $J_0$ of
Lemma~\ref{lem:end}.
For small constants $\eta,\delta>0$ consider first the frequencies
with
\[
                F(\eta X^{-1/\kappa})\ge \e^{-\delta X}.
\]
For each section the scaled weight on $B_{\eta X^{1/p}}$ is at
least $\e^{-3\delta X}$ on a set of volume at least
$\e^{-2\delta X}$ for large $X$. Apply Lemma~\ref{lem:band} at
$\Lambda=\max(2,J_0)$ and $u=1$ to a unit eigenvector with
$\lambda\le J_0$. The observed mass of this vector is at least
$\exp(-C\eta^p X-C_{J_0}\delta X)$ for large $X$, absorbing the
logarithmic terms. Choose $\eta,\delta$ so small that
$C\eta^p+C_{J_0}\delta<\la t_1/2$. For $I_{TX}^{(i)}(g)=1$,
\eqref{eq:atv} and decay from $t_1 X/2$ to $TX$ give
\[
 X\|\Pi_\lambda\e^{-TXH}g\|^2\le
 C_{J_0} X\exp\big(-\lambda t_1 X+\la t_1 X/2\big).
\]
By \eqref{eq:tail} both costs at these frequencies are $O(\e^{-cX})$.

At the remaining frequencies choose $A$ so large that
$C_0 A^{-\kappa}<\delta/2$ in \eqref{eq:mass}. Then
\[
   F(A X^{-1/\kappa})-F(\eta X^{-1/\kappa})
                         \ge \tfrac12\e^{-\delta X/2}.
\]
In scaled radii $v=|z|$ there is thus a measurable set
$I\subset[\eta X^{1/p},A X^{1/p}]$ of length at least $\e^{-CX}$
on which $w(v/\sqrt X)\ge\e^{-CX}$. Indeed the radial density
and the interval length are bounded by powers of $X$.
Here $Y\asymp X$.

\step{2}{A fixed delay before truncation}
At $v\in I$ put $r=v/\sqrt X$ and
$\dd\nu=q_1(r\ang)\dd\sigma/w(r)$. Its density is at most $\e^{CX}$.
By \eqref{eq:allowance} and the lower bound in \eqref{eq:distortion},
$A_l$ of Lemma~\ref{lem:amplify} is at most $CX$ for some
$l\asymp X^{1/s}$ independent of $v\in I$. By monotonicity
below $l$ and \eqref{eq:amplify} above it, every polynomial of
degree at most $C\Lambda^{1/s}$ satisfies
\[
  \|P\|_{L^2(\sigma)}^2\le
  \exp\big(CX+C\Lambda^{1/s}(X^{1-1/s}+\log\Lambda)\big)
                  \|P\|_{L^2(\nu)}^2\qquad(\Lambda\ge2).
\]
We use this estimate in Step~2 of Lemma~\ref{lem:band} on the
radii $I$, with an additional factor $\e^{CX}$ for $1/w$.
For every unit radial factor of energy at most $\Lambda$,
\eqref{eq:vector} and \eqref{eq:radmass} give
\[
  \int_I |R|^2\dd\beta\ge
       \exp\big(-CX-C\Lambda^{1/s}(\log X+\log\Lambda)\big).
\]
Indeed we can use lower radius one for large $X$, and the length
of $I$ occurs only as a cubic factor in \eqref{eq:radmass}.
After the time interpolation of Step~3 of Lemma~\ref{lem:band}
we obtain \eqref{eq:bandin} for $P=H$, $B=\sqrt{(q_1)_X}$ with
\[
 h=1,\quad D_1=Z=X,\quad\theta=1/s,\quad Y_{\rm iter}=X^{1-1/s},
\]
where $Y_{\rm iter}$ denotes the parameter called $Y$ in
Lemma~\ref{lem:iteration}. The lemma applies since
$D_1^\theta Y_{\rm iter}=X$ and $\log X=O(Y_{\rm iter})$.
Thus $I_{TX}^{(1)}(g)=1$ implies $\|\e^{-H}g\|\le\e^{C_1 X}$.

\step{3}{Angular comparison}
Choose a large constant $K$, then a small $b>0$ and finally
$a_0>1$ sufficiently large. Set $g'=\Pi_{\le b X}\e^{-a_0H}g$.
We have
\[
 \|\e^{-a_0H}g-g'\|\le\exp((C_1-b(a_0-1))X)\le\e^{-X},\qquad
 \|g'\|\le\e^{C_1 X},\qquad I_\infty^{(1)}(g')\le 2
\]
by \eqref{eq:time} and contraction with decay $\e^{-\la t}$.
For $b\le1$ and $K$ large enough,
\[
 \int_0^\infty\!\int_{|z|>K X^{1/p}}|\e^{-tH}g'|^2\dd z\dd t
                 \le\e^{-c X}.
\]
In fact each normalized mode in the band has norm at most
$\exp(C X^{1/s}\log X-c_2 K^p X)$ there by
Lemma~\ref{lem:tails}, since $1/(2\gamma)<1/p$, and there are
polynomially many modes.

When $|z|\le K X^{1/p}$ we have $Y\ge K^{-\kappa}X$.
Choose $b$ so small that $L(Y)$ covers all degrees in the band
by Lemma~\ref{lem:count}. To use \eqref{eq:exception} take
$A K^{-\kappa}>2C_1+2$ and let $c$ be the resulting constant.
For $U_j=2^jK^{-\kappa}X$ discard the radii with
$Y\in\bigcup_{j\ge0}E_c(U_j)$. Their contribution to either
half-line observation of $g'$ is at most
\[
 C X^C\e^{2C_1 X}\sum_{j\ge0}\e^{-A U_j}\le\e^{-X}
\]
for large $X$. Indeed the scaled volume element in $Y$ is
$C_{n,\kappa} X^{n/2}Y^{-1-n/\kappa}\dd Y$, and on the band
$\|\e^{-tH}g'\|_\infty\le C X^C\e^{-\la t}\|g'\|$
by Lemma~\ref{lem:count} and the constant diagonal of the
projection onto each harmonic degree (Step~1 in the proof of
Lemma~\ref{lem:trial}).

At the remaining radii with $w(r)>0$ apply
Lemma~\ref{lem:angularshift} to $\e^{-tH}g'$ in angle, with
$\dd\nu=q_1(r\ang)\dd\sigma/w(r)$ and
$\dd\nu'=q_2(r\ang)\dd\sigma/w(r)$. We can use
$\lfloor cV(Y)^{1/s}\rfloor\le k(Y)$ as the degree of agreement,
so \eqref{eq:nu} holds with $D=V(Y)$ and a common delay $h$
suffices. The zero fractions
contribute nothing. Integrating with the common fraction and
radial measure and adding the two discarded contributions gives
$I_\infty^{(2)}(\e^{-hH}g')\le C$.
The levels through $J_0$ lie in the band for large $X$.
Reversing the delays on those levels and applying \eqref{eq:tail}
to the rest gives
\[
 X\|\e^{-TXH}g\|^2
       \le C\e^{2J_0(a_0+h)} C_{q_2}(X,T)+X\e^{-2X-2\la TX}.
\]
Interchanging the two sections and using Step~1,
Proposition~\ref{prop:bounded} and \eqref{eq:global} proves the
claim. Both full costs have a common positive lower bound from
the ground test at $X=1$, so bounded additive errors are harmless.
\end{proof}

\subsection{Cancellation in many directions at once}
We want to cancel the time signal of the ground state by a sum
of higher modes on a prescribed set of radii. The angular
distribution must still integrate polynomials up to a growing
degree as uniform area does. The next two propositions give the
spectral and angular ingredients. We defer their proofs to
Appendices~\ref{sec:separation} and~\ref{sec:interp}.

Write $\lambda_{\ell,j}$ for the $j$th radial energy in angular
degree $\ell$, starting at $j=0$ as in
Appendix~\ref{sec:oscillator}. We need separation of energies
within short blocks of successive degrees. Different blocks
may use the same energy.

\begin{proposition}\label{prop:separated}
There are constants $0<b_1<b_2$, $0<\eta_0<1$, $c,A>0$ with
the following property. Fix $0<\eta\le\eta_0$ and take $R$
sufficiently large depending on $\eta$. Divide
$[R^s,(1+\eta)R^s]$ into $m=\lceil(\log R)^2\rceil$ equal
intervals. Take any block of at most $R^{1-a/2}$ consecutive
integer degrees in $[b_1R,b_2R]$. One can select energies
$\lambda_{\ell,j}\in[R^s,(1+\eta)R^s]$, at least $c\eta R/m$
in each degree of the block in the middle half of each
interval, with pairwise gaps at least $R^{-A}$ throughout
the selection.
\end{proposition}

For $n\ge3$ and an integer $P>1$ let $\mathcal M_P$ be the
union of the meridians of azimuth $j\pi/P$ in the first two
coordinates, including the set $x_1=x_2=0$. For $P=1$ in all
dimensions put $\mathcal M_1=\varnothing$.
It will be useful to require the cancelling harmonics to vanish
on $\mathcal M_P$.

An example on $\mathbb S^2$ illustrates the two angular
conditions. Take $P=3$ and
\[
 Y_5(x)=3\sqrt6\,(3x_1^2x_2-x_2^3)
                    \left(x_3^2-\frac{x_1^2+x_2^2}{8}\right).
\]
This polynomial is harmonic since the two terms in its Laplacian
are opposite multiples of $3x_1^2x_2-x_2^3$. It vanishes on
$\mathcal M_3$ and equals one at the six points of heights
$\pm1/\sqrt3$ and azimuths $\pi/6+2j\pi/3$, $j=0,1,2$.
Equal masses there integrate $\PP_2$ as uniform area, by summing
the first two Fourier modes and averaging the two heights.

Combining degrees allows more nodes than the dimension of any
one harmonic space. For each copy $b$, \eqref{eq:distance} bounds
the squared time error in approximating $\e^{-\la t}$, averaged
over caps about the nodes with the quadrature weights. The factors
$\xi_{i,b}$ will be radial ratios at one or two radii. Write
$i=(\ell,j)$, $\mu_i=\lambda_{\ell,j}$.

\begin{proposition}\label{prop:interpolation}
Let $R\to\infty$ and take positive integers $J,d,P$ such that
\begin{equation}\label{eq:batch}
 \frac{J}{R^s}\to\infty,\quad J\le R^{s+a/4},\quad
 d\to\infty,\quad P=o(R),\quad d^{n-1}P J=o(R^n).
\end{equation}
Take $P=1$ when $n=2$. Suppose $\epsilon>0$ depends on $R$ with
$\log(1/\epsilon)/J\to\infty$. Let $\mathcal B$ have one or two
elements. For $b\in\mathcal B$ and all $i$ with
\[
     b_1 R\le\ell\le b_2 R,\qquad R^s\le\mu_i\le2R^s
\]
give real numbers $\xi_{i,b}$ with
$\max_{i,b}|\log|\xi_{i,b}||=o(J)$.
For all sufficiently large $R$ there are probability densities
$v_b$ and real harmonics $Y_i$ of the respective degrees $\ell$
such that
\begin{align}
 &0\le v_b\le C\epsilon^{1-n},\qquad
   \int v_b Q\dd\sigma=\int Q\dd\sigma
                        \qquad(Q\in\PP_d),                    \label{eq:design}\\
 &Y_i|_{\mathcal M_P}=0,\qquad
     \sum_i(\|Y_i\|_\infty+\Lip(Y_i))\le\e^{CJ},              \label{eq:harmonic}\\
 &\int_0^\infty\!\int\left|\e^{-\la t}+
           \sum_i \e^{-\mu_i t}\xi_{i,b}Y_i(\ang)\right|^2
          v_b(\ang)\dd\sigma(\ang)\dd t\le \e^{-cJ/R^s}
                            \qquad(b\in\mathcal B).           \label{eq:distance}
\end{align}
\end{proposition}

To explain the last condition in \eqref{eq:batch}, each angular
formula will use $O(d^{n-1})$ points. In degrees of size $R$
there are of order $R^{n-1}/P$ harmonics available for the
construction, with order $R$ radial choices per harmonic. We
group radial levels and harmonics into lists of length $J$.
The determinant estimate in Appendix~\ref{sec:interp} requires
more such lists than points. The time approximation there uses
a power series of length $J$ in the energy variable. The ratio
$J/R^s$ may diverge arbitrarily slowly.

\subsection{Choice of degrees and scales}
We now choose the parameters in Proposition~\ref{prop:interpolation}.
We use the prescribed $T_0$ in \eqref{eq:benchmark} and the region
$\mathcal J_N$ from \eqref{eq:zone}. The factor $B$ will be
chosen after the sequence of dyadic $N$ tending to infinity. Put
\[
     W=V(b_- N),\qquad K=k(b_+N).
\]
By doubling $V(b_+N)\le C W$ and by \eqref{eq:allowance}
$W=O(N)$. In the two cases below we take $R\to\infty$ and
$d\to\infty$ with
\begin{equation}\label{eq:angularscale}
  R^s=o(W),\qquad P=o(R),\qquad d^{n-1}P=o(R^{n-s}).
\end{equation}
Here $d$ is the degree in \eqref{eq:design} and $R$ determines
the energy interval. They are independent of the parameters
$d_N,R_N$ of the spatial test.

\clause{Case 1. Common moments left unspecified in part (2)}
Choose a sequence with $K=o(W^{1/s})$. Indeed, along a sequence
$Y\to\infty$ where the ratio in \eqref{eq:degree} tends to zero,
take the largest dyadic $N\le Y/b_+$. Then $k(b_+N)\le k(Y)$
and $V(Y)\le C W$. Take
\[
    R=\big((1+K)W^{1/s}\big)^{1/2},\qquad
    d=\lceil\log(2+R)\rceil,\qquad P=1+\max(K,d).
\]
We have \eqref{eq:angularscale} since $K=o(R)$ and
$n-s>1$ for $n\ge3$.

\clause{Case 2. Moments prescribed by spherical area in part (3)}
By \eqref{eq:uniformdegree}, the same dyadic choice gives
$K=o(W^{\delta_n})$ on a sequence. Take
\[
  d=K+\lceil\log(2+W)\rceil,\qquad P=1,\qquad
  R=\big(d^{(n-1)/(n-s)}W^{1/s}\big)^{1/2}.
\]
Since $d^{(n-1)/(n-s)}=o(W^{1/s})$, this gives
\eqref{eq:angularscale} in every dimension $n\ge2$.

In either case we may take $J/R^s\to\infty$ so slowly that
\eqref{eq:batch} holds and $J=o(W)$. Set
\begin{equation}\label{eq:width}
 \begin{gathered}
  A_N=\sqrt{N(J+\log N)},\qquad Z_N=\min(W,A_N),\\
  \epsilon_N=\exp(-Z_N/(8n)),\qquad
  \rho=\tfrac14\exp(-d^s).
 \end{gathered}
\end{equation}
Thus $J+R\log R=o(Z_N)$, $\log N=o(A_N)$ and
$Z_N\le A_N=o(N)$. We will use $\epsilon_N$ as an angular
radius, $\e^{-A_N}$ as a relative width in the radial variable
and $\rho$ as the mass of the part that differs between the
two angular laws.

\subsection{A common fraction and two thin annuli}
When $V$ grows at most logarithmically, the radial factors relative
to $\Phi$ vary little enough on $\mathcal J_N$ to use
\eqref{eq:benchmark} as it stands. For larger losses we arrange
that at $X=N$ almost all the ground mass comes from two thin
annuli. Using both annuli will give a lower bound on the ground
mass at every nearby real frequency.

In \eqref{eq:benchmark} choose $B$ with $B(Y)\to\infty$,
$B(Y)\le\log(2+Y)$ eventually and
\begin{equation}\label{eq:slowB}
 \begin{aligned}
 \log B(N)&=o(\psi(N)) &&\text{on all dyadic scales},\\
 \log B(N)&=o(\min(d^s,J/R^s)) &&\text{on the chosen sequence}.
 \end{aligned}
\end{equation}
For example take thresholds $Y_j$ with $Y_{j+1}\ge8Y_j$ and
$\log Y_j\ge j+2$. Choose each $Y_j$ so large that for $N\ge Y_j$
we have $\psi(N)\ge j^2$, and on the chosen sequence also
$d^s,J/R^s\ge j^2$.
Starting at one, add on each $[Y_j,2Y_j]$ a smooth nondecreasing
step of height one, rescaled from the same step on $[1,2]$.
Then $B(2Y)\le2 B(Y)$ and
$|B^{(l)}(Y)|\le C_l Y^{-l}$ for $l\ge1$.
Thus \eqref{eq:benchmark} extends smoothly by zero at $r=0$ with
all derivatives zero there. It is strictly increasing for small
positive $r$, since the logarithmic derivative in $Y$ is
$-D_*+O(1/Y)$. In a small interval where the expression is
increasing and strictly below one, interpolate to one with a
smooth nondecreasing cutoff.

Write $w_0$ for this fraction. The next lemma describes the
modification and the estimates from Lemma~\ref{lem:saddle} that
it retains. In the statement $A_N$ is as in \eqref{eq:width}.

\begin{lemma}\label{lem:twoshells}
There is a smooth fraction $0<w(r)\le1$ for $r>0$, equal to one
for large $r$, flat at zero with $w(0)=0$, such that
\begin{align}
 \log w(r)&=-D_*Y+o(Y),                                      \label{eq:wlimit}\\
 m_0(X)&\ge cX B(X)\e^{-K_*X}\quad(X\text{ large}),\qquad
 m_0(M)\le C M B(M)\e^{-K_*M}\quad(M\text{ large dyadic}).    \label{eq:dyadsaddle}
\end{align}
For this fraction \eqref{eq:mass} and \eqref{eq:off} hold. For each $N$
on the chosen sequence there are disjoint intervals of radii
$I_{N,b}$, $b\in\{-,+\}$, in $\mathcal J_N$ such that
\begin{equation}\label{eq:missed}
    \int_{|z|/\sqrt N\notin\bigcup_b I_{N,b}}
         w(|z|/\sqrt N)\Phi^2\dd z
                        \le C m_0(N)\e^{-c A_N}.
\end{equation}
We can take each interval to have relative length $O(\e^{-A_N})$.
Alternatively, when $V(Y)=O(\log Y)$, we can take $w=w_0$ and
use just one interval $I_{N,-}=\mathcal J_N$, with no length
restriction.
\end{lemma}

\begin{proof}
The alternative follows from Lemma~\ref{lem:saddle} since $A_N=o(N)$.
For the construction with two intervals put
\[
 b_0=K_*^{-\kappa/p},\qquad x=X/N,\qquad y=Y/(b_0N).
\]
The phase in the proof of Lemma~\ref{lem:saddle} satisfies
\begin{align*}
 D_*Y+a X^{1/a}Y^{-\alpha/a}
      &=K_* X+N G(x,y),\\
 G(x,y)&=K_*\big(\alpha y+a x^{1/a}y^{-\alpha/a}-x\big),
                                           \tag{7.10a}\label{eq:phase}\\
 G_x(x,y)&=K_*\big((x/y)^{\alpha/a}-1\big).
\end{align*}
For each $x>0$, $G(x,\cdot)$ is minimized at $y=x$.
In a fixed small neighbourhood of $(1,1)$ we have
$G(x,y)\asymp (x-y)^2$ and the ground mass for $w_0$ in $\dd y$
is comparable to
\begin{equation}\label{eq:localmass}
       N B(N)\e^{-K_*X}\,\sqrt N\e^{-N G(x,y)}\dd y ,
\end{equation}
by the same change of variables as in Lemma~\ref{lem:saddle}.

\step{1}{Redistributing the mass}
Set $\delta_N=(A_N/N)^{1/2}$, $y_\pm=1\pm\delta_N$,
$l_N=\e^{-A_N}$ and $I_{N,b}=\{r:|y-y_b|<l_N\}$.
We have $\delta_N\to0$ and $N l_N\to0$. Take smooth functions
$0\le\chi,\zeta\le1$ with $\chi=1$ on $[-1/4,1/4]$,
$\chi=0$ off $(-1/2,1/2)$, and $\zeta$ supported in $(-1,1)$
with positive integral. Near $Y=b_0N$ multiply $w_0$ by
\begin{equation}\label{eq:twoshells}
   \exp\left(-A_N\chi\left(\frac{y-1}{\delta_N}\right)\right)
       +\sum_{b\in\{-,+\}}
          \frac{\exp(N G(1,y_b))}{l_N\sqrt N}
                \zeta\left(\frac{y-y_b}{l_N}\right).
\end{equation}
These changes lie inside $\mathcal J_N$ for large $N$. Since
the centres $b_0N$ are dyadically separated, fixed small relative
neighbourhoods for the changes are disjoint. We omit finitely many
initial $N$ and leave $w_0$ unchanged elsewhere.

We have $N G(1,y_b)=O(A_N)$. The multiplier lies between
$\e^{-A_N}$ and $\e^{C A_N}$, and for each fixed $j$ its $j$th
derivative in $r$ is bounded by $N^{C_j}\e^{C_j A_N}$. Thus
\eqref{eq:wlimit} holds, $w<1$ in these neighbourhoods and
every derivative of $w$ tends to zero at zero. We retain
\eqref{eq:mass} by integrating on $[r/2,r]$.
To prove \eqref{eq:off} as in Lemma~\ref{lem:saddle}, on small
radii we replace $D_*$ in the upper estimate by
$D_*-\varepsilon$ for fixed $\varepsilon>0$ as small as necessary.
The phase still has a positive gap above $K_*$ outside
$\mathcal J_X$, by continuity and growth at both ends.
This argument gives the same conclusion outside any fixed
smaller relative neighbourhood of the minimizer $Y=b_0 X$.

\step{2}{All real frequencies}
At $X=N$, \eqref{eq:localmass} gives a contribution comparable
to $N B(N)\e^{-K_*N}$ from each bump, since $G(1,y)$ varies
by $O(l_N)$ on its support. For the first term of
\eqref{eq:twoshells}, on $|y-1|\le\delta_N/4$ the multiplier
is $\e^{-A_N}$, and further out in the fixed neighbourhood
$N G(1,y)\ge c A_N$. Integrating the Gaussian bound and using
the exterior gap proves \eqref{eq:missed} and the upper estimate
at $M=N$. At all other large dyadic $M$ the fraction agrees with
$w_0$ near $b_0 M$ in a fixed relative neighbourhood. The same
upper estimate follows there by Lemma~\ref{lem:saddle} and the
exterior gap.

If $|x-1|\le3\delta_N/4$, use the bump at $y_+$ for $x\ge1$
and the one at $y_-$ for $x<1$. As the minimizer $y=x$ moves
from $1$ towards $y_b$, we have $G(x,y_b)\le G(1,y_b)$ by the
sign of $G_x$. Thus \eqref{eq:localmass} and $N l_N=o(1)$ give
the required lower bound. For $X$ outside
all these ranges, the interval $|Y/(b_0 X)-1|\le X^{-1/2}$
misses every support of the cutoffs $\chi$ for large $X$.
Indeed when $X\asymp N$ we have $\delta_N\sqrt X\to\infty$.
On this interval $w\ge w_0$, and the quadratic minimum gives
the lower bound in \eqref{eq:dyadsaddle}.
\end{proof}

\subsection{Cancellation on the selected intervals}
We use the one-interval choice in Lemma~\ref{lem:twoshells}
when $V(Y)=O(\log Y)$, and otherwise use both intervals.
Let $\mathcal B$ index the intervals used. Before choosing the
angular distributions we specify the radial ratios in
Proposition~\ref{prop:interpolation}.

For each index $i$ there take the unit radial factor $R_i$
positive near infinity. Let $c_i>0$ be the ratio of its leading
constant to that of $\Phi$ in Lemma~\ref{lem:tails}.
The functions $g_i=R_i/(c_i\Phi)$ satisfy
\begin{equation}\label{eq:outerflat}
 \sup_{v>0}|g_i(v)|\le\e^{CR\log R},\qquad
 |\log g_i(v)|\le C R^s N^{-\alpha},\quad
 |(\log g_i)'(v)|\le C v^\gamma
                 \quad(v/\sqrt N\in\mathcal J_N).
\end{equation}
Indeed $v\asymp N^{1/p}$ there, while
$(1+\mu_i)^{1/(2\gamma)}\lesssim R^{1/p}=o(N^{1/p})$.

With two intervals let $r_b$ be the radius corresponding to $y_b$
in Lemma~\ref{lem:twoshells} and put $\xi_{i,b}=g_i(\sqrt N r_b)$.
The change of $\log g_i$ across each scaled interval is at most
$C N\e^{-A_N}$ by \eqref{eq:outerflat}. With one interval put
$\xi_{i,-}=1$. Then $Z_N\le W=O(\log N)$ and
$R^s N^{-\alpha}\le\e^{-c Z_N}$. In both cases
\begin{equation}\label{eq:radialreplacement}
 \max_{i,b}|\log \xi_{i,b}|=o(J),\qquad
 |g_i(v)-\xi_{i,b}|\le\e^{-cZ_N}
                      \quad(v/\sqrt N\in I_{N,b}),
\end{equation}
since $R^s=o(J)$, $J=o(Z_N)$ and $\log N=o(A_N)$.

Use Proposition~\ref{prop:interpolation} with these factors to
choose $v_b,Y_i$. In Case~1 we also use the normalized density
$v_{\mathcal M}$ on the set of azimuths within $\epsilon_N$ of a
multiple of $\pi/P$, with all other coordinates unrestricted.
This density is at most $C/\epsilon_N$. It integrates
$\PP_{2P-1}$ as uniform area. Indeed rotation averaging over
$2P$ equal increments eliminates all the nonconstant azimuthal
modes in these polynomials, and the other coordinates retain
their original distribution.

On $I_{N,b}$ take probability densities $f_1,f_2$ given by
\begin{align}
 \text{Case 1}\qquad
 f_2&=(1-\rho-\epsilon_N)v_b+\rho v_{\mathcal M}+\epsilon_N,
        & f_1&=(1-\rho-\epsilon_N)v_b+\rho+\epsilon_N ,
                                                        \label{eq:laws1}\\
 \text{Case 2}\qquad
 f_2&=(1-\epsilon_N)v_b+\epsilon_N,
        & f_1&=(1-\rho)f_2+\rho .                       \label{eq:laws2}
\end{align}
Both laws agree with $\sigma$ on $\PP_d$ and with each other on
$\PP_{k(Y)}$. In Case~1 the $v_b$ term is common and
$2P-1\ge\max(d,K)$. In Case~2 both laws match $\sigma$ through
$k(Y)$ since $k(Y)\le d$.
By \eqref{eq:design} and \eqref{eq:width},
\begin{equation}\label{eq:lawsbounds}
 \e^{-Z_N}\le f_i\le \e^{Z_N},\qquad
                 f_1\ge\rho\ge\e^{-C(1+d)^s},\qquad
                 \int|f_1-f_2|\dd\sigma\le2\rho .
\end{equation}
In Case~2 $4\rho\le\exp(-k(Y)^s)$.

Let $q_i^{[N]}=w(r)f_i(\ang)$ on the intervals $I_{N,b}$,
and $q_i^{[N]}=w$ elsewhere. These are weights by
\eqref{eq:wlimit} and $Z_N=o(N)$.
On $I_{N,b}$ the first law matches $\sigma$ through $d$ and
satisfies \eqref{eq:saddlelower} with $k=d$ by \eqref{eq:lawsbounds}.
Thus Lemma~\ref{lem:twoshells} and the extension of Lemma~\ref{lem:saddle}
give $C_{q_1^{[N]}}(X,T_0)\lesssim1/B(X)$ for all large $X$.
We next test $q_2^{[N]}$.

\begin{lemma}\label{lem:bad}
On the chosen sequence $F_N(q_2^{[N]},T_0)/B(N)\to\infty$.
\end{lemma}
\begin{proof}
Use the initial state
\begin{equation*}\tag{7.17a}\label{eq:mixedtrial}
          g(z)=\Phi(z)+\sum_i c_i^{-1} R_i(|z|)Y_i(z/|z|).
\end{equation*}
Consider $\e^{-tH}g(z)/\Phi(z)$ in $L^2(0,\infty)$ in time.
By \eqref{eq:harmonic} and \eqref{eq:outerflat} its norm is
bounded everywhere by $\exp(o(Z_N))$. For $|z|/\sqrt N\in I_{N,b}$
its distance to the sum in \eqref{eq:distance}, evaluated at
$\ang=z/|z|$, is at most $\e^{-c Z_N}$ by
\eqref{eq:radialreplacement} and $J=o(Z_N)$.
On the support of $v_{\mathcal M}$ in Case~1 the distance to
$\e^{-\la t}$ is at most $\e^{-c Z_N}$, since every $Y_i$
vanishes at a point of angular distance at most $\epsilon_N$.
By \eqref{eq:distance}, the mean squared time norm on each of
these radii against $f_2$ is therefore at most
\[
 C\big(\exp(-c J/R^s)+\ind_{\{\text{Case 1}\}}\rho+\e^{-c Z_N}\big)
              \le C\exp\big(-c'\min(d^s,J/R^s)\big).
\]
The term $\epsilon_N\exp(o(Z_N))$ from uniform area is included
in $\e^{-c Z_N}$.

We integrate with the ground mass at $X=N$, using
\eqref{eq:missed} and $A_N\ge Z_N$ off the selected intervals.
It follows that $I_\infty(g)\le C m_0(N)\exp(-c'\min(d^s,J/R^s))$
with a possible decrease of $c'$. The terminal squared norm is at
least $\e^{-2\la T_0N}$ by orthogonality to the ground state.
Hence
\[
 G_N(q_2^{[N]},T_0)
       \ge c\exp(c'\min(d^s,J/R^s))/B(N)
\]
by \eqref{eq:dyadsaddle}. The lemma follows from \eqref{eq:slowB}
and \eqref{eq:two}, uniformly under the common volume bound.
\end{proof}

\subsection{Open sections and the resolution in time}
To limit the quotients independently, we choose windows
$\mathcal W_N$ of test indices so that the unions of annuli
$\bigcup_{M\in\mathcal W_N} S_M$ are disjoint across selected scales $N$.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(2) and (3)}]
We use Case~1 for part~(2) and Case~2 for part~(3). The remaining
steps are common to both cases.

\step{1}{Interpolation on disjoint intervals}
Choose fixed $0<c_1<1<C_1$ such that
\[
 \mathcal W_N=\{M:c_1N\le M\le C_1N\}
\]
contains every dyadic $M$ for which $\mathcal J_X$ meets
$\mathcal J_N$ for some $X\in[M,2M]$. Such constants exist by
\eqref{eq:zone}. For the weight $(1-t)w+tq_2^{[N]}$ the maximum
of $F_M(\cdot,T_0)$ over $M\in\mathcal W_N$ is continuous in
$0\le t\le1$. At zero it is $O(1/B(N))$ by Lemmas~\ref{lem:saddle}
and~\ref{lem:twoshells}, \eqref{eq:easy} and doubling. At one it exceeds $B(N)$ by
Lemma~\ref{lem:bad}. Fix $t_N\in(0,1)$ for which the maximum
equals $B(N)$.

For large $N$ the annulus of radii $\mathcal J_N$ is contained in
$S_N$, since these radii are comparable to $N^{-\alpha/2}$ and
$0<\alpha^2<\alpha$. The finite unions
$\bigcup_{M\in\mathcal W_N} S_M$ shrink to the origin. Pass to a
subsequence $N_j$ so that both these unions and the corresponding
index intervals are successively disjoint. On each selected
$\mathcal J_N$ use
\[
                q_i=(1-t_N)w+t_N q_i^{[N]},\qquad i=1,2,
\]
and put $q_i=w$ elsewhere. The fractions and required moments
still agree. The bounds \eqref{eq:distortion} hold for all
polynomial degrees by \eqref{eq:lawsbounds} and $V(Y)\ge W\ge Z_N$
on each selected interval.

\step{2}{Control of all frequencies}
The tests for $q_2$ with $M\in\mathcal W_{N_j}$ have exactly the
same data as for the corresponding single interpolation. If $M$
is outside all these intervals, $q_2=w$ on $\mathcal J_X$
for every $X\in[M,2M]$. For $q_1$, \eqref{eq:saddlelower}
and the required uniform moments hold at every small radius
with the local choice of $d$ on the selected intervals. Hence
Lemmas~\ref{lem:saddle} and~\ref{lem:twoshells}, \eqref{eq:two}
and doubling give
\begin{equation}\label{eq:slow}
 \begin{gathered}
 \frac{c}{B(M)}\le G_M(q_i,T_0)\le C B(M)\quad(i=1,2),\\
 G_M(q_1,T_0)\le C/B(M),\qquad
 \limsup_M G_M(q_2,T_0)=\infty .
 \end{gathered}
\end{equation}
For the lower bounds take $X=M$ in \eqref{eq:dyadsaddle}
and use the ground state.

\step{3}{Realization by open sets}
On each selected $I_{N,b}$ use the coupling \eqref{eq:couple}
with probability $1-\rho$ and independent labels with marginals
$q_1,q_2$ with probability $\rho$. The probability of unequal
labels, integrated over the sphere, is at most
$2\rho w+2\rho w=4\rho w$ by \eqref{eq:lawsbounds}. All four
probabilities are locally bounded below by positive constants
uniformly in angle on the open interval, since
$0<t_N<1$ and $q_i^{[N]}\le1/2$ there for large $N$. They vary
continuously in $L^\infty(\sigma)$ with radius. On the remaining
intervals with $0<w<1$ we use the same binary label for both
sections, with probability $w$ of one.

Apply Lemma~\ref{lem:open} on the interiors of these intervals
and of their complements. Subdivide also at the endpoints of
the $S_M$, at dyadic radii and at the transition
to full observation. The subdivision is locally finite away from
zero. On each piece we retain moments through the maximum of
$0$, all $2M$ with the piece in $S_M$ and, near zero, the local
$d$ when present and the suprema of $k(Y),2L(Y)$ on the piece.
This maximum is finite by local boundedness. We take the two unions
of the corresponding open labels and include the open exterior of
full observation. We have preserved \eqref{eq:distortion} since
$|P|^2$ has degree at most $2L(Y)$ for $P\in\PP_{L(Y)}$.
The fractions and prescribed moments are unchanged almost
everywhere. The bound on the unequal labels gives
\eqref{eq:smallchange} and the stronger assertion in part~(3).

The tables \eqref{eq:moments} for $Q=M$ are unchanged as well.
Thus \eqref{eq:slow} holds for the indicators, with possibly
different fixed constants, by \eqref{eq:two}. Its lower bounds
and \eqref{eq:forward} preclude control before $T_0$, and the
upper bounds give control after $T_0$ by the same estimate and
Proposition~\ref{prop:bounded}. At $T_0$ only the first section
admits control. In both cases the moments integrate as uniform
area times $w$ through a degree tending to infinity, since
$d\to\infty$ and $L(Y)\to\infty$ on the intervening intervals.
Thus \eqref{eq:pure} proves the assertion on single energies.

\step{4}{The size of the excess}
Let $H_M=C_2(1+\log B(M))$. On the grid $j/M\ge T_0+H_M/M$
we have $F_M(q_i,j/M)<1$ by \eqref{eq:easy}, \eqref{eq:forward}
and \eqref{eq:slow}, if $C_2$ is sufficiently large. At
$j=\lfloor MT_0-H_M\rfloor$ the same forward estimate, now
applied from $j/M$ to $T_0$, gives
\[
     G_M(q_i,j/M)\ge \e^{2\la H_M} c/B(M).
\]
The lower test times $\lfloor MT_0-H_M\rfloor/M$ tend to $T_0$
and hence stay in a compact positive interval for large $M$.
By \eqref{eq:two}, increasing $C_2$ gives $F_M(q_i,j/M)>1$.
Thus $|b_M(q_i)-MT_0|\le H_M+1=o(\psi(M))$ by
\eqref{eq:slowB}. This proves both parts.
\end{proof}

\subsection{Insufficient degrees on a measurable set of radii}
In Theorem~\ref{thm:sharp}(4) the degree may be small on a
measurable set $E$ with no interior. As $x$ starts to move away from $1$,
the minimizer $y=x$ in \eqref{eq:phase} approaches one of the
two side intervals.
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
Central frequency & $(x,y)$ & Motion of the minimizer & Half-width in $y$ \\
\hline
Dyadic $N$ in Lemma~\ref{lem:twoshells} & $(X/N,Y/(b_0N))$ &
  $1-\delta_N\ \longleftarrow\ 1\ \longrightarrow\ 1+\delta_N$ & $\e^{-A_N}$ \\
Real $X_0$ in part~(4) & $(X/X_0,Y/(b_0X_0))$ &
  $1-\delta\ \longleftarrow\ 1\ \longrightarrow\ 1+\delta$ & $X_0^{-2}$
\end{tabular*}
\end{center}
The sign of $G_x$ at the corresponding centre gives the lower bound
in \eqref{eq:dyadsaddle} for real $X$ near $N$. We need the upper
bound only at dyadic $M$. In part~(4) a fixed $\delta>0$ replaces
the shrinking offset $\delta_N$. The high harmonics are small near the
meridians, so at $X_0$ each annulus can carry ground mass comparable
to $\e^{-X_0^{1/4}}$ times that on $E$.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(4)}]
We treat frequencies near and far from the selected centres separately.

\step{1}{A small set on which to change the observation}
By failure of \eqref{eq:exception} there are $A>0$, $U\to\infty$
and $c_U\to0$ with $|E_{c_U}(U)|>\e^{-A U}$. Partition $[U,2U]$
into at most $2U\e^U$ equal intervals of length at most $\e^{-U}$.
On one of them, with midpoint $Y_0$, the part $E$ belonging to
$E_{c_U}(U)$ satisfies
\begin{equation}\label{eq:deficient}
 |E|\ge\e^{-(A+2)U},\qquad |Y-Y_0|\le\e^{-U}\ (Y\in E),\qquad
 K=\sup_E k=o(W^{1/s}),\qquad W=V(U/2).
\end{equation}
The last estimate follows by doubling. Choose any $T_0$ large
enough that $D_*>A+4$ in \eqref{eq:benchmark}. Set
\[
 b_0=K_*^{-\kappa/p},\qquad X_0=Y_0/b_0,\qquad
       x=X/X_0,\qquad y=Y/Y_0 .
\]
The selected frequencies $X_0$ are real. Pass to a subsequence
with successive $Y_0$ having ratios tending to infinity.

We impose lower bounds on $R$ and $P$ to limit the delay needed
on the two additional annuli. Set
\[
 \begin{gathered}
 R=\max\{((1+K) W^{1/s})^{1/2}, W^{1/s}/\log(2+W)\},\\
 d=\lceil\log(2+R)\rceil,\qquad
 P=1+\max\{K,d,\lceil R/\log(2+R)\rceil\}.
 \end{gathered}
\]
We still have \eqref{eq:angularscale} and now
$W/P^s=O((\log(2+W))^{2s})$. We take $J/R^s\to\infty$ so slowly
that \eqref{eq:batch} holds and $J=o(W)$. Put
\[
 Z=\min(W,\sqrt{X_0 J}),\qquad \epsilon_0=\e^{-Z/(8n)},\qquad
 \rho=\tfrac14\e^{-d^s}.
\]
Thus $J=o(Z)$ and $Z=o(X_0)$. As in \eqref{eq:slowB} take
$B\to\infty$ so slowly that
$\log B(X_0)=o(\min(d^s,J/R^s))$ on this sequence, retaining
$B(2Y)\le2B(Y)$ and $B(Y)\le\log(2+Y)$ for large $Y$.
Write $w_0$ for the resulting reference fraction.

\step{2}{Three contributions to the ground mass}
With the phase $G$ in \eqref{eq:phase}, formula
\eqref{eq:localmass} holds with $X_0$ in place of $N$.
Choose a small fixed $\delta>0$, less than $1/8$, so that the
formula applies for $|x-1|,|y-1|\le 2\delta$. With
$y_\pm=1\pm\delta$ require also
$G(1,y_\pm)<\alpha K_*/4$. Modify $w_0$ as follows at every
selected scale, omitting finitely many initial scales.

On $|y-1|<\delta/2$ put
\[
        w=w_0\,\frac{\ind_E(Y)}{\sqrt{X_0}\, |E|/Y_0}.
\]
On each of the two intervals $|y-y_\pm|<X_0^{-2}$ put
\[
        w=w_0\, X_0^{3/2}\exp(X_0 G(1,y_\pm)-X_0^{1/4}).
\]
Use $w=w_0$ elsewhere. These definitions concern disjoint
intervals. We have $w\le\e^{-cY}$ at small radii by
\eqref{eq:deficient}, $D_*>A+4$ and $D_* b_0=\alpha K_*$.
We retain \eqref{eq:mass}, since for every large $Y$ there
is an interval of length at least $cY$ in $[Y,4Y]$ on which
$w=w_0$. Here we used the separation of successive $Y_0$.

At $X=X_0$ the ground mass on $E$ is comparable to
$X_0 B(X_0)\e^{-K_* X_0}$ and on each side interval it is
comparable to this amount times $\e^{-X_0^{1/4}}$. Indeed the
change of $X_0G$ on each of these sets is $o(1)$, and the factors
multiplying $w_0$ normalize the lengths in \eqref{eq:localmass}.
The remaining mass is $O(\e^{-(K_*+c)X_0})$ by the phase gap.
To include other selected scales in this estimate, first restrict
$Y/Y_0$ to a fixed compact interval in $(0,\infty)$ containing
one in its interior. Outside a sufficiently large such interval
the bound $w\le\e^{-cY}$ and the ground tail give the gap as
in Lemma~\ref{lem:saddle}. Inside it there are no other
modifications for large $X_0$.

For every sufficiently large real $X$ we can select a radial
set $D_X$ with $|z|\asymp X^{1/p}$ on $|z|/\sqrt X\in D_X$
and
\begin{equation}\label{eq:reserve}
 \int_{|z|/\sqrt X\in D_X}w(|z|/\sqrt X)\Phi^2\dd z
         \ge c X B(X)\e^{-K_*X}\times
   \begin{cases}
    \e^{c\sqrt X},&D_X\text{ on a side interval},\\
    1,&\text{otherwise}.
   \end{cases}
\end{equation}
The offsets $\delta_N$ in \eqref{eq:twoshells} tend to zero.
Here the side intervals have fixed centres $1\pm\delta$.
For $|x-1|\le X_0^{-1/2}$ take the radii of $E$, where
$X_0G(x,y)=O(1)$. For $X_0^{-1/2}<|x-1|\le3\delta/4$ take
the side interval with the sign of $x-1$. Throughout
the segment from $1$ to $x$, $G_x(\cdot,y_\pm)$ has modulus at
least $c_\delta$ and sign opposite to $x-1$. Hence
$G(1,y_\pm)-G(x,y_\pm)\ge c_\delta|x-1|$, which suffices
even after the loss $X_0^{1/4}$ in the exponent.
For $X$ outside all these ranges use the interval
$|Y/(b_0 X)-1|\le X^{-1/2}$ excluding the two side intervals
of any intersecting scale. Their relative lengths are
$O(X^{-2})$, so the quadratic minimum for $w_0$ gives
\eqref{eq:reserve} also in this case.

\step{3}{The two angular laws}
At $X_0$ apply Proposition~\ref{prop:interpolation} with one
copy and cap radius $\epsilon_0$. For the factors $\xi_i$ use
$g_i(\sqrt{X_0}Y_0^{-1/\kappa})$ as in \eqref{eq:outerflat}.
Here $\max_i|\log\xi_i|=O(R^s X_0^{-\alpha})=o(J)$.
On the radii of $E$ the logarithms vary by $O(X_0\e^{-U})$
by \eqref{eq:deficient} and the derivative bound in
\eqref{eq:outerflat}. Since $J=o(U)$, we have
$|g_i(\sqrt{X_0}r)-\xi_i|\le\e^{-c U}$. Use the densities
\eqref{eq:laws1} on $E$ with $\epsilon_0$ in place of
$\epsilon_N$. On the two side intervals take for both densities
\[
           (1-\epsilon_0)v_{\mathcal M}+\epsilon_0 ,
\]
where $v_{\mathcal M}$ also uses angular width $\epsilon_0$.
Use uniform area elsewhere. Multiplication by $w$ gives weights
$q_1,q_2$. On all three sets the densities lie in
$[\e^{-Z},\e^Z]$, with $Z\le W\le V(Y)$ and $Z=o(X_0)$.
Thus $q_i\le1$ and \eqref{eq:distortion} holds. Agreement through
$k(Y)$ on $E$ follows from $K<P$. Everywhere outside the union
of the exceptional sets the two weights coincide.

For $q_2$ use the trial \eqref{eq:mixedtrial} at $X_0$ with the
harmonics just chosen.
On $E$ the same proof bounds the mean squared time norm after
division by $\Phi$ by $C\exp(-c\min(d^s,J/R^s))$. On each side
interval it is bounded by a constant. Indeed all $Y_i$ vanish
on $\mathcal M_P$, and the factors $\epsilon_0$ in the uniform
part and in the width dominate $\exp(o(Z))$ from the coefficients
and the global bound in \eqref{eq:outerflat}. On all remaining
radii this global estimate alone suffices by the exponential gap
at $X_0$. Thus
\[
 C_{q_2}(X_0,T_0)\ge
 \frac{c}{B(X_0)\big(\exp(-c\min(d^s,J/R^s))
                          +\exp(-X_0^{1/4})\big)}
                              \longrightarrow\infty .
\]

\step{4}{Control of the first weight and passage to sets}
Use the argument of Lemma~\ref{lem:saddle} on $D_X$ in
\eqref{eq:reserve}. On $E$ the first density is at least $\rho$
and integrates $\PP_d$ as uniform area. Thus a fixed delay in
Lemma~\ref{lem:angularshift} suffices there, as it does on
unmodified radii. On a side interval we have agreement with
uniform area through $2P-1$ and a lower bound $\epsilon_0$,
so we can take
\[
   h=C(1+Z/P^s)\lesssim 1+(\log(2+W))^{2s}=o(\sqrt X).
\]
After normalization $I_{T_0 X}^{(1)}(g)=1$, angular
comparison followed by \eqref{eq:extract} gives for every fixed
$\lambda\le J_0$, with $J_0$ the terminal cutoff in
Lemma~\ref{lem:end},
\[
 \|\Pi_\lambda g\|^2
       \int_{|z|/\sqrt X\in D_X} w(|z|/\sqrt X)\Phi^2\dd z
                                    \le C_{J_0}\e^{2J_0 h}.
\]
Here the comparison of the fixed radial factors with $\Phi$
is uniform on the indicated radii by Lemma~\ref{lem:tails}.
The additional factor $\e^{c\sqrt X}$ in \eqref{eq:reserve}
absorbs this loss on the side intervals. Together with
\eqref{eq:tail} we obtain $C_{q_1}(X,T_0)\le C/B(X)$.

For both weights the angular laws on $D_X$ match $\sigma$ through
a degree tending to infinity. As in the proof of \eqref{eq:pure},
the bound \eqref{eq:reserve} thus holds up to fixed factors for the
observed mass of each unit eigenvector through $J_0$. Together
with \eqref{eq:tail} above $J_0$ this gives \eqref{eq:pure}.
By \eqref{eq:rate} both infima
are at most $T_0$. The upper bound for the ground mass at $X_0$
excludes a smaller time by \eqref{eq:singleintro}.

Finally apply Lemma~\ref{lem:binary} with \eqref{eq:couple},
retaining the tables for every $M$, the moments through $2L(Y)$
and the finite moments through $K$ on each $E$. The two labels
agree off the sets $E$, even where $k=\infty$. We have preserved
the fractions, \eqref{eq:distortion} and the moments needed for
\eqref{eq:pure}. For each weight, replacement by its indicator preserves the set
of control times by Theorem~\ref{thm:fixed}. The indicators are
one outside a ball up to null sets, completing the proof.
\end{proof}

%% file: bounded.tex
\section{Uniform control at bounded frequencies}\label{sec:bounded}

We prove Proposition~\ref{prop:bounded}. The possible lack of
analyticity of $|x|^{2\gamma}$ at the origin affects only a bounded
number of cubes in the proof. On the other cubes we will propagate
smallness by polynomial interpolation. For the remaining cubes we
use a three-ball estimate with a bounded potential.

Necessity at $X=0$ follows by testing the free heat inequality on
all translates of one fixed nonzero Gaussian. Its terminal norm
is independent of the centre. The solution has a uniform supremum
bound and the squared norm outside a ball about the centre tends
to zero uniformly for $0\le t\le T$ as the radius tends to infinity.
Thus the integral of $q$ on each sufficiently large ball has a
common positive lower bound.

For sufficiency we may use a thick set $E$ on which $q$ is bounded
below by a positive number. Such a set is obtained by keeping
values at least half the lower bound for the mean on the balls
in the thickness condition. Tile space by cubes of a fixed side
large enough that $|E\cap Q|\ge c>0$ in each cube. Write
$V=\rho^2|x|^{2\gamma}$ and fix an upper bound $\rho_1$ for $\rho$.

\subsection{Analytic estimates away from zero}
For $\Lambda\ge1$, let $f=\ind_{[0,\Lambda]}(H_\rho)f$ and
\[
 W(x,t)=\cosh(t\sqrt{H_\rho})f(x).
\]
Then $\Delta_{x,t} W=VW$, $W(x,0)=f(x)$ and $W_t(x,0)=0$.
Interior elliptic regularity gives $W\in C^2$ locally, since $V$
is locally $C^1$. In particular $|W|^2$ is subharmonic. For any fixed $a_0>0$,
\begin{equation}\label{eq:cosh}
 \|W\|_{L^2(\R^n\times[-a_0,a_0])}
             \le C_{a_0}\e^{a_0\sqrt\Lambda}\|f\|.
\end{equation}
Only cubes meeting $\{V\le2\Lambda\}$ are needed to account for
at least half the squared mass of $f$, since
$\int V|f|^2\le\Lambda\|f\|^2$.

Let $Q^+$ denote the cube enlarged by two units on all sides.
If $Q$ is among the cubes just selected and $Q^+$ is at distance
at least one from zero, then
\begin{equation}\label{eq:Vbounds}
   |\partial^\beta V|\le C^{|\beta|+1}|\beta|!\,\Lambda
                                             \quad\text{on }Q^+ .
\end{equation}
Indeed $V\le C(\Lambda+1)$ there by comparison with a point of
$Q$ and the bound on $\rho$. On complex polydiscs of small fixed
radius about these points, $\sum_j z_j^2$ stays in the right
half-plane and has modulus comparable to $|x|^2$. Cauchy's
inequality gives \eqref{eq:Vbounds}. The same estimates hold on
any one fixed cube with the distance condition, regardless of the
selection.

To derive analytic bounds for $W$, put
\[
 L=\sqrt\Lambda,\qquad M_Q=\|W\|_{L^2(Q^+\times(-2,2))}.
\]
Between nested boxes with intervening distance $\delta\le1$,
integration by parts with a squared cutoff gives
\[
 \|\nabla v\|_{\rm in}\le C(\delta^{-1}\|v\|_{\rm out}
                               +\delta\|\Delta v\|_{\rm out})
\]
in $L^2$. To estimate derivatives through order $k$ use $k$
successive boxes with $\delta=c/(k+L)$, retaining a fixed
neighbourhood of $Q\times[-1,1]$. All differentiations are
justified by interior regularity on these boxes. If $A_j$ is
the largest norm of an order $j$ derivative on the $j$th box,
then by \eqref{eq:Vbounds} and the product rule,
\[
 A_{j+1}\le C\left((k+L)A_j+
  \frac{L^2}{k+L}\sum_{i=0}^j \binom ji C^{i+1}i! A_{j-i}\right)
                                         \quad(0\le j<k).
\]
Induction gives $A_j\le(C_1(k+L))^j M_Q$. Indeed after division
by the latter bound the sum is controlled by a geometric series
since $\binom ji i!\le k^i$ and $C_1$ can be taken large.
Taking a fixed number of additional derivatives for Sobolev
embedding, and using $(k+L)^k\le k^k\e^L$, yields
\begin{equation}\label{eq:analytic}
       |\partial^\beta W|\le
       C^{|\beta|+1}|\beta|!\,\e^{CL}M_Q
\end{equation}
on a fixed neighbourhood of $Q\times\{0\}$. In particular the
Taylor series gives a holomorphic extension on polydiscs of
uniform positive radius, bounded by $A=C\e^{CL}M_Q$.

\subsection{From a measurable subset to a cube}
For a polynomial $P$ of degree at most $k$ on a cube $Q$ and a
measurable $F\subset Q$ with $|F|=\eta|Q|>0$ we have
\begin{equation*}\tag{A.3a}\label{eq:ray}
       \|P\|_{L^\infty(Q)}\le (C/\eta)^k\|P\|_{L^\infty(F)}.
\end{equation*}
After rescaling to the unit cube and discarding a null set in
$F$, a ray from any point meets $F$
in length at least $c\eta$, by polar integration. We can choose
$k+1$ points there with mutual spacing at least $c'\eta/k$
when $k>0$, by successive exclusion. In increasing order the
absolute Lagrange denominators are at least
$(c'\eta/k)^k i!(k-i)!$ for $0\le i\le k$. Summation gives the
bound. On a complex polydisc of radius twice the side about the
centre, tensor interpolation on equally spaced real grids costs
another factor $C^k$ by the same denominators.

In $Q\cap E$ we have $|f|\le C\|f\|_{L^2(Q\cap E)}$ on a subset
of fixed positive relative volume in $Q$, by Chebyshev's
inequality. Subdivide $Q$ into small equal cubes of side $l$.
At least one of them has the same lower bound on relative
volume. If $|f|\le b$ on this subset, Taylor approximation from
\eqref{eq:analytic}, followed by \eqref{eq:ray} and tensor
interpolation, gives
\[
      \sup_{\text{polydisc of radius }2l}|f|
                  \le C_2^{k+1}b+2^{-k}A .
\]
Here $l$ is fixed small enough that the Taylor remainder on this
polydisc, bounded by $A(C l)^{k+1}$, is still at most
$2^{-k}A$ after interpolation, increasing the fixed bound $A$
if necessary. Choosing $k$ at the balance of the two terms gives
$C A^{1-\theta}b^\theta$ for a fixed $0<\theta<1$. The cases
$b\ge A$ and $b=0$ follow directly or by a limit.
The intersection of the polydisc with $\R^n$ contains each
face-adjacent cube.
Repeating the estimate a bounded number of times proves, for some
uniform $0<\theta_1<1$,
\begin{equation}\label{eq:cube}
 \|f\|_{L^2(Q)}\le C\e^{CL}M_Q^{1-\theta_1}
                            \|f\|_{L^2(Q\cap E)}^{\theta_1}.
\end{equation}
For the holomorphic extension the same proof gives
\eqref{eq:cube} with $\sup_{D_Q}|f|$ on the left, for a small
polydisc $D_Q$ of fixed radius about the centre of $Q$.

\subsection{Crossing the origin}
We propagate the holomorphic form of \eqref{eq:cube} from one
fixed cube $Q$ away from zero to all excluded cubes. Let $x_0$
be its centre. On a smaller polydisc in $D_Q$ about $x_0$, $V$ is
holomorphic and bounded by a constant depending on the cube
and $\rho_1$. Applying $-\Delta_x+V$ successively on $j$ nested
polydiscs with equal decreases of radius gives
\[
 |H_\rho^j f|\le (Cj)^{2j}\sup_{\rm original\ polydisc}|f|
\]
on the polydisc of half the radius, by Cauchy's estimates.
The Taylor coefficients of $W$ at $t=0$ in even orders are
$H_\rho^j f/(2j)!$, and the odd ones vanish. This follows from
the equation and \eqref{eq:analytic}. Summing the series for
small $|t|$, and using \eqref{eq:cosh}, gives
\begin{equation}\label{eq:smallbox}
 \sup_{B_{r_1}(x_0,0)} |W|\le
       C\e^{CL}\|f\|^{1-\theta_1}\|\ind_E f\|^{\theta_1}
\end{equation}
for a fixed $r_1>0$.

To interpolate between concentric balls we use coordinates $z$ centred at $(x_0,0)$, dimension
$D=n+1$, with $V$ expressed in these coordinates. Take fixed
$r_3>r_2>r_1$ such that all the excluded cubes at height zero
lie at distance at least one from the boundary inside $B_{r_2}$.
Both $V$ and $\nabla V$ are bounded uniformly on $B_{r_3+1}$.
For a real solution define
\[
 H(r)=\int_{\partial B_r}W^2,\qquad
 E(r)=\int_{B_r}(|\nabla W|^2+V W^2)
                         =\int_{\partial B_r} W\partial_\nu W .
\]
Integration by parts gives
\begin{align*}
 H'(r)&=(D-1)H(r)/r+2E(r),\\
 rE'(r)&=(D-2)E(r)+2r\int_{\partial B_r}|\partial_\nu W|^2
                       +\int_{B_r}(2V+z\cdot\nabla V)W^2 .
\end{align*}
For the second identity integrate the divergence of
$z(|\nabla W|^2+VW^2)-2(z\cdot\nabla W)\nabla W$.
The identities also hold on summing over real and imaginary
parts. One can include a constant component $\varepsilon$ with
zero potential to keep the surface integral positive, and let
$\varepsilon$ decrease to zero at the end.
Since $E(r)\ge0$, $\int_{B_r}W^2\le rH(r)/D$. By
Cauchy--Schwarz it follows that
$(rE(r)/H(r))'\ge-Cr$. Hence
$\log(H(r)/r^{D-1})+C r^2$ is convex in $\log r$ for a
sufficiently large $C$.

The bound \eqref{eq:smallbox} controls $H(r_1)$, and subharmonicity
and \eqref{eq:cosh} give $H(r_3)\le C\e^{CL}\|f\|^2$.
Convexity bounds $H(r_2)$ by the corresponding geometric mean
times a constant. Using the volume bound and subharmonicity
again, we obtain a bound
$C\e^{CL}\|f\|^{1-\theta_2}\|\ind_E f\|^{\theta_2}$ for the
norm on the excluded cubes, with $\theta_2>0$ fixed.

On the other selected cubes sum the squares in \eqref{eq:cube}
by H\"older's inequality, using bounded overlap and \eqref{eq:cosh}.
Since at least half the squared mass is in the selected cubes,
with $\theta=\min(\theta_1,\theta_2)$ we obtain
\[
  \|f\|^2\le C\e^{CL}\|f\|^{2-2\theta}\|\ind_E f\|^{2\theta},
 \qquad
  \|f\|^2\le C\e^{C\sqrt\Lambda}\|\sqrt q\,f\|^2 .
\]
Apply the estimate with $\sqrt q$ to $\e^{-tH_\rho}f$ and integrate for
$0<t<\min(u,\Lambda^{-1})$. The full norm is at least
$\e^{-1}\|f\|$ there. This gives \eqref{eq:bandin} with exponent
$1/2$, $h=T_1$, $D_1=\max(1,T_1^{-2})$, $Y=1$, allowing the
constants to depend on $T_1$. Lemma~\ref{lem:iteration} proves
the uniform bound at $T_1$. Monotonicity in time completes the
proof of Proposition~\ref{prop:bounded}.

%% file: oscillator.tex
\section{The radial oscillator and observation on a measurable set}
\label{sec:oscillator}

We give the spectral estimates used in the delay argument and in
the construction at a smooth fraction. The bound on gaps needed
for the delay concerns a single angular degree. The estimates on
the radial tails will also be used for eigenvalues in many
different degrees.

\subsection{The equation at zero and at infinity}
The form domain of $H$ embeds compactly into $L^2$ by local
compactness and
$\int_{|z|>L}|f|^2\le L^{-2\gamma}\langle Hf,f\rangle$ in form
notation. Hence the spectrum is discrete and positive. In dimension
$n\ge2$, separation into spherical harmonics gives the operators
\begin{equation}\label{eq:radial}
 H^{(\ell)}R=-R''-\frac{n-1}{r}R'+V_\ell R,\qquad
 V_\ell(r)=r^{2\gamma}+\ell(\ell+n-2)r^{-2}
\end{equation}
on $L^2(\dd\beta)$. We use radial factors of unit norm and unit
angular factors in $L^2(\sigma)$. For $n=1$ we take $\ell=0,1$
for even and odd functions, with Neumann and Dirichlet conditions
at zero, respectively. The angular factors are $1$ and
$\operatorname{sgn} z$, and $\dd\beta=2\dd r$.

Writing $R$ as a multiple of $r^\ell f$ and $D=n+2\ell$, the
regular solution for energy $\mu$ is given by
\begin{equation}\label{eq:regular}
 f(r)=1+\int_0^r t^{1-D}\int_0^t
       u^{D-1}(u^{2\gamma}-\mu) f(u)\dd u\dd t .
\end{equation}
On a short interval this is a contraction and gives $f=1+O(r^2)$,
$f'=O(r)$. For $n\ge2$ the other branch, by reduction of order,
has leading behaviour $r^{2-n-\ell}$ in $R$, or $\log r$ for $D=2$,
and has infinite gradient energy. The regular branch is in the
local form domain, as is also seen by cutting off near zero with
a logarithmic cutoff when $D=2$. For $n=1$ the initial conditions
select \eqref{eq:regular}. Thus eigenvalues in each degree are
simple. The first radial state in each degree can be taken positive
on $(0,\infty)$ by minimization on absolute values and uniqueness
at an interior double zero. The ground state is simple and has
degree zero, by the positive angular term for $n\ge2$ and the
half-line form inclusion and uniqueness for $n=1$. Write
$\lambda_{\ell,j}$ for the increasing energies in a degree,
starting at $j=0$, so $\la=\lambda_{0,0}$.

We first give the counting and separation estimates. In particular
a radial expansion through $\Lambda$ in a fixed harmonic has
$O(\Lambda^{1/s})$ time exponents.

\begin{lemma}\label{lem:count}
For $\Lambda\ge2$ the largest degree and the number of radial
eigenvalues in each degree through $\Lambda$ are $O(\Lambda^{1/s})$.
The total dimension is $O(\Lambda^{n/s})$, and the unit radial
factors satisfy $\|R\|_\infty\le C\Lambda^{n/4}$. In each degree
the gaps through $\Lambda$ are at least $c\Lambda^{-C}$.
For $n=1$ this gap estimate holds for the two parities together,
and there are no coincidences.
\end{lemma}

\begin{proof}
We prove the count and then bound a gap by estimating an
approximate eigenfunction with small Cauchy data.

\step{1}{Counting and the supremum bound}
For $\ell>0$, $n\ge2$, the minimum of $V_\ell$ is
$c_\gamma[\ell(\ell+n-2)]^{\gamma/(1+\gamma)}$.
This gives the degree bound. If $R(v)=0$, then
\begin{equation}\label{eq:poincare}
 \int_u^v |R|^2\dd\beta\le(v-u)^2\int_u^v |R'|^2\dd\beta ,
\end{equation}
by integration from $v$ and monotonicity of $r^{n-1}$.
Partition $[0,(2\Lambda)^{1/(2\gamma)}]$ into
$O(\Lambda^{1/s})$ cells of length at most $(4\Lambda)^{-1/2}$.
At most half the squared mass of a unit vector in the radial
spectral subspace lies beyond this interval. Were it zero at
every right endpoint, at most a quarter would lie inside by
\eqref{eq:poincare}. This proves the radial count. The dimension
of the harmonics of degree $\ell$ is
$\binom{n+\ell-1}{\ell}-\binom{n+\ell-3}{\ell-2}$ for $n\ge2$,
with the second term zero for $\ell<2$, by harmonic decomposition.
Summation gives the total count.

For a normalized separated eigenfunction $\Psi$ of energy $\mu$,
the extension $W(z,t)=\e^{\sqrt\mu t}\Psi(z)$ satisfies
$\Delta_{z,t}W=|z|^{2\gamma}W$. The subharmonic mean inequality for
$|W|^2$ on balls of radius $\Lambda^{-1/2}$ about $(z,0)$ gives
$|\Psi(z)|^2\le C\Lambda^{n/2}$. Integration in angle gives the
assertion on $R$.

\step{2}{Small Cauchy data}
Consider two energies $\mu,\mu-\delta$ with $0<\delta\le1$ in one
degree. Let $P$ denote polynomial bounds $C\Lambda^C$ which may
increase during the proof. If the angular term is positive, let
$r_*$ be the minimum point of $V_\ell$. Then $c\le r_*\le P$.
The weighted Wronskian of the two unit radial factors at $r_*$ has
absolute value at most $C\delta$, by integrating its derivative
from zero and using Cauchy--Schwarz. The smaller singular value of
their matrix of values and derivatives at $r_*$ is at most the
square root of the absolute determinant. Thus there is a real
combination $h$ of norm one with
$|h(r_*)|+|h'(r_*)|\le C\sqrt\delta$. For degree zero take $r_*=0$
and choose a combination vanishing there. Its derivative vanishes
as well. In either case
\begin{equation}\label{eq:gaperror}
       (H^{(\ell)}-\mu)h=g,\qquad
       \|g\|\le\delta,\qquad\|g\|_\infty\le P\delta .
\end{equation}

For $n=1$ work on the whole line for any pair of normalized
eigenfunctions. At equal energy their Wronskian is constant and
zero, since the functions and derivatives are square integrable.
This excludes a coincidence. For a positive gap integrate from
$-\infty$ to zero, taking a sequence along which the Wronskian
tends to zero. The same singular value argument gives small
Cauchy data at zero and \eqref{eq:gaperror} on the line. The
following right-hand estimate then applies to both half-lines.

\step{3}{Propagation from the minimum}
On the interval $[r_-,r_+]=\{V_\ell\le\mu\}$ the function
$E=h'^2+(\mu-V_\ell)h^2$ is nonnegative, with
\[
 E'=-2(n-1)h'^2/r - V_\ell' h^2 - 2g h'.
\]
To the right of $r_*$ we have $(\sqrt E)'\le |g|$.
To the left, $-(\sqrt E)'\le(n-1)\sqrt E/r+|g|$.
These inequalities follow first with $E+\varepsilon$ under
the square root. Since $r_+\le P$ and the left interval occurs
only when $r_-\ge c\Lambda^{-1/2}$, integration gives
$|h'|+|h|\le P\sqrt\delta$ throughout. Integration by parts on
the complementary intervals now gives
\[
 \int_{V_\ell>\mu}\big(|h'|^2+(V_\ell-\mu)|h|^2\big)\dd\beta
                          \le P\delta ,
\]
using the turning point values and $\|h\|=1$. The endpoint terms
at zero and infinity vanish by regularity and the form bounds,
using a sequence at infinity. On $(0,r_-)$ apply \eqref{eq:poincare}
to $h-h(r_-)$. From $r_+\ge c>0$ up to
$(2\Lambda+2)^{1/(2\gamma)}$ integrate $h'$ from $r_+$ and use
Cauchy--Schwarz. Beyond that point $V_\ell-\mu\ge1$.
These bounds give $1\le P\delta$ as desired.
\end{proof}

For a unit radial eigenfunction of energy $\mu\le\Lambda$ set
\[
 k(r)=\sqrt\Lambda+(1+\ell)/r+r^\gamma,\qquad U=(R,R'/k).
\]
Equation \eqref{eq:radial} gives $|U'|\le C k |U|$,
since $|k'|/k\le C/r$. There is an $r_0$ between
$c/\sqrt\Lambda$ and $(4\Lambda)^{1/(2\gamma)}$ with
$|R(r_0)|\ge c\Lambda^{-C}$. Indeed the inner mass is small
by Lemma~\ref{lem:count} for small $c$, and the outer mass is
at most $1/4$. For $0<\eta\le1\le L$ we obtain
\begin{equation}\label{eq:vector}
  |U(r)|\ge
   \exp\{-C L^p-C\Lambda^{1/s}
       (1+\log L+\log\Lambda+\log(1/\eta))\}
                          \quad(\eta\le r\le L)
\end{equation}
by integration of $k$ from $r_0$. We used
$\sqrt\Lambda L\le C(\Lambda^{1/s}+L^p)$ and the degree bound.

\begin{lemma}\label{lem:tails}
A radial eigenfunction has finitely many positive zeros, all simple.
Take its sign positive near infinity. Put
$U_\mu=(1+\mu)^{1/s}$. There is $a_{\ell,\mu}>0$ with
$|\log a_{\ell,\mu}|\le C U_\mu\log(2+\mu)$ such that
\begin{equation}\label{eq:asym}
 R(r)=a_{\ell,\mu}\, r^{-(\gamma+n-1)/2}
       \exp\big(-r^p/p+O((1+\mu) r^{1-\gamma})\big)
                 \quad(r\ge C_1(1+\mu)^{1/(2\gamma)}).
\end{equation}
On that interval $|R'(r)|\le C r^\gamma |R(r)|$.
Globally $|R|/\Phi\le\exp(C U_\mu\log(2+\mu))$.
\end{lemma}
\begin{proof}
With $f=r^{(n-1)/2}R$ and $\nu_\ell=\ell+(n-2)/2$,
\[
 f''=(r^{2\gamma}+(\nu_\ell^2-1/4)/r^2-\mu)f.
\]
Beyond $r_2=C_1(1+\mu)^{1/(2\gamma)}$ the coefficient lies
between $r^{2\gamma}/2$ and $2r^{2\gamma}$ for large $C_1$.
A zero there would give growth at least linear in absolute value.
With our choice of sign $f$ is positive, convex and decreasing
to zero, with $f'\to0$. Ordinary uniqueness and \eqref{eq:regular}
give the assertion on zeros. Integrating twice to $r+r^{-\gamma}$
gives
$0<f(r+r^{-\gamma})\le f(r)+r^{-\gamma}f'(r)+Cf(r)$.
This proves the derivative bound. Hence \eqref{eq:vector} at
$r_2$ with $\Lambda=2+\mu$ implies
$R(r_2)\ge\exp(-C U_\mu\log(2+\mu))$.

For $W_b=r^{-\gamma/2}\exp(-r^p/p-b r^{1-\gamma}/(\gamma-1))$
one computes
\[
 \frac{W_b''}{W_b}
   =r^{2\gamma}-2b+\frac{\gamma(\gamma+2)}{4r^2}
                   -2\gamma b r^{-\gamma-1}+b^2 r^{-2\gamma}.
\]
For $B=C_2(1+\mu)$ with $C_2$ large, then $C_1$ sufficiently
large, $W_B''/W_B\le f''/f\le W_{-B}''/W_{-B}$ on $[r_2,\infty)$.
Indeed $(1+\nu_\ell^2)/r_2^2\le C C_1^{-2}(1+\mu)$ and
$B^2 r_2^{-2\gamma}\le C_2^2 C_1^{-2\gamma}(1+\mu)$.
The Wronskian $f'W_b-fW_b'$ vanishes at infinity and has derivative
$(f''/f-W_b''/W_b) f W_b$. Thus $f/W_B$ decreases and $f/W_{-B}$
increases. Since $W_B/W_{-B}\to1$, these two ratios have the
same positive finite limit $a_{\ell,\mu}$. Comparing the ratios
at $r$ with this limit gives \eqref{eq:asym}. At $r_2$ we use
the lower bound just proved, Lemma~\ref{lem:count} and
$r_2^p+(1+\mu)r_2^{1-\gamma}\le C U_\mu$ to bound the logarithm
of the limit. Applying \eqref{eq:asym} to $\Phi$ and using its
positivity on compact intervals gives the global comparison,
with the supremum bound for $R$ inside $r_2$.
\end{proof}

\subsection{A short observation on a spectral subspace}
We now prove the measurable-set inequality used in
Lemma~\ref{lem:delay}. For $n\ge2$ we first estimate angular
polynomials. The power of the area in this estimate accounts
for the loss from concentration in angle.

\begin{lemma}\label{lem:remez}
For $n\ge2$, $Q\in\PP_k$ and $A\subset\sphere$ of area
$\sigma(A)=b>0$,
\[
       \|Q\|_\infty^2\le(C/b)^{C(k+1)}\int_A |Q|^2\dd\sigma .
\]
\end{lemma}
\begin{proof}
On a subset of $A$ of measure at least $b/2$ the modulus is at
most $(2/b)^{1/2}\|Q\|_{L^2(A)}$. At least half this subset
lies in a closed hemisphere. Stereographic projection from the
opposite pole maps that hemisphere to the unit ball with Jacobian
bounded above and below. In these coordinates
$Q=P(y)/(1+|y|^2)^k$ with $\deg P\le2k$. On a set of volume at
least $cb$ in the unit ball we have
$|P|\le2^k(2/b)^{1/2}\|Q\|_{L^2(A)}$.
Applying \eqref{eq:ray} on a cube circumscribing the unit ball
costs a factor $(C/b)^{2k}$. For $|y|>1$ interpolation on the segment of the
ray of lengths in $[0,1]$ costs at most $(C|y|)^{2k}$.
Division by $(1+|y|^2)^k$ and continuity at the pole give the
result.
\end{proof}

The next estimate separates different angular degrees before
using the gaps of Lemma~\ref{lem:count}.
\begin{lemma}\label{lem:band}
Let $L\ge1$, $E\subset B_L$ be measurable of positive volume,
$u>0$, $\Lambda\ge2$, and $g=\ind_{[0,\Lambda]}(H)g$. Then
\begin{equation}\label{eq:band}
 \begin{split}
 \|g\|^2 &\le \e^{B}\int_0^u\|\ind_E\e^{-tH}g\|^2\dd t,\\
 B&=C L^p+C\Lambda^{1/s}
  \big(1+\log L+\log^+(1/|E|)+\log\Lambda+\log^+(1/u)\big).
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
We estimate the mass of each radial factor on a common set of
radii and then separate the time exponents.

\step{1}{Radial mass}
For $I\subset[\eta,L]$ of length $d>0$, $0<\eta\le1$, let
$b_0$ denote the right hand side of \eqref{eq:vector}. Where
$|R|<\epsilon b_0$, $0<\epsilon\le1/2$, we have
$|R'|\ge\sqrt\Lambda\,b_0/2$. Each component of this sublevel
set on $[\eta,L]$ has length at most $4\epsilon/\sqrt\Lambda$
and contains a zero unless it meets an endpoint. Consecutive
zeros are at least $\Lambda^{-1/2}$ apart by \eqref{eq:poincare}
and integration of the radial equation between them. Thus the
sublevel set has length at most $C(L+1)\epsilon$. Taking
$\epsilon=c d/(L+1)$ gives
\begin{equation}\label{eq:radmass}
        \int_I |R|^2\dd\beta
              \ge c\eta^{n-1}d(\epsilon b_0)^2.
\end{equation}

\step{2}{Angular separation}
For $n\ge2$ discard the ball about zero of volume $|E|/4$,
and the radii at which the observed fraction is less than
$|E|/(4|B_L|)$. At least half the volume of $E$ remains.
The remaining radii form a set $I\subset[\eta,L]$. Taking $\eta$
to be the discarded radius capped at one, we have
$\min(\eta,|I|)\ge\exp(-C(1+\log L+\log^+(1/|E|)))$
since the radial density is at most $C L^{n-1}$.
At each such radius and each time,
Lemma~\ref{lem:remez} applies with angular degree at most
$C\Lambda^{1/s}$. Hence the full angular integral over $I$ is
bounded by the observed integral times
$\exp(C\Lambda^{1/s}(1+\log L+\log^+(1/|E|)))$.
Orthogonality now separates the harmonics.

For $n=1$ choose a half-line containing at least half the measure
of $E$ and discard $|z|<\min(1,|E|/8)$. Use its remaining radii
as $I$, with counting of the single observed sign. In this case
we retain the two parities in a single time sum.

\step{3}{Time interpolation}
In each resulting sum write the solution as
$v(t)=\sum_{j=1}^m\e^{-\mu_jt}v_j$ in $L^2(I,\dd\beta)$.
The vectors $v_j$ are multiples of the corresponding radial
factors. Any fixed normalization for the single sign in dimension
one is absorbed into $C$. We have $m\le C\Lambda^{1/s}$ and
all gaps are at least $c\Lambda^{-C}$.
Let $\tau=\min(\Lambda^{-1},u/m)$, $z_j=\e^{-\tau\mu_j}$.
Then $|z_i-z_j|\ge c\tau\Lambda^{-C}$ for $i\ne j$. For
$0\le t<\tau$, the values $v(t+l\tau)$ for $0\le l<m$ are
the Vandermonde transform of $(\e^{-t\mu_j}v_j)_j$. The inverse
rows are the coefficient lists of the polynomials
$\prod_{i\ne j}(z-z_i)/(z_j-z_i)$, with absolute row sums at
most $(C\Lambda^C/\tau)^{m-1}$. Squaring and integrating in $t$,
using $\e^{-t\mu_j}\ge\e^{-1}$, yields
\[
 \sum_j\|v_j\|^2\le
 \exp\big(C\Lambda^{1/s}(\log\Lambda+\log^+(1/u))\big)
                    \int_0^u\|v(t)\|^2\dd t .
\]
We apply \eqref{eq:radmass} to each coefficient, sum over
harmonics and use the estimate in Step~2. The exponent is
bounded by that in \eqref{eq:band}.
\end{proof}

\subsection{Extending an angular inequality to higher degrees}
\label{sec:amplification}
The factor $\log(1/|E|)$ in \eqref{eq:band} can be costly when
the observed area on each sphere is exponentially small.
For Theorem~\ref{thm:sharp} we improve the estimate at high degrees
using a lower bound at one degree. We treat bounded probability
densities relative to $\sigma$.

\begin{lemma}\label{lem:amplify}
Let $n\ge2$, $\nu$ a probability on $\sphere$ with
$\dd\nu\le M\dd\sigma$, and put
\[
 A_j=\log\sup_{0\ne P\in\PP_j}
       \frac{\int |P|^2\dd\sigma}{\int |P|^2\dd\nu}.
\]
For integers $D\ge l\ge n$,
\begin{equation}\label{eq:amplify}
       A_D\le C_n(D/l)\big(A_l+\log M+\log(2+D)\big).
\end{equation}
\end{lemma}

\begin{proof}
Write $d=n-1$. The norms are nondegenerate by
Lemma~\ref{lem:remez} on the set where the density is at least
$1/2$. Real and complex polynomials give the same constants.
Choose a real polynomial attaining $A_D$, with $\|P\|_\infty=1$.
By rotation and a sign change assume $P$ equals one at the
north pole. Use the parametrization and polynomial
\[
 \theta(x)=\frac{(2x,1-|x|^2)}{1+|x|^2},\qquad
 p(x)=(1+|x|^2)^D P(\theta(x)),\qquad x\in\R^d.
\]
We construct a polynomial of smaller degree on $\C^d$ from the
holomorphic extension of $p$. We then estimate its restriction to
the real chart outside small sets determined by univariate roots.

\step{1}{Bounds in the complex chart}
The polynomial $p$ has degree at most $2D$ and $p(0)=1$. For a
small $c=c_d>0$ and $r_0=cD^{-4}$ we have
\begin{equation}\label{eq:chart}
 \sup_{|z-x|\le r_0}|p(z)|\le C(1+|x|^2)^D,\qquad
                 |p(z)|\ge1/2\quad(|z|\le r_0).
\end{equation}
Indeed on a real cube of side $1/D$ centred at $x$ the first
bound follows from the bounded gradient of $\log(1+|x|^2)$.
In each coordinate the derivative of a polynomial of degree
$\le2D$ on a segment of length $b$ has supremum at most $C D^3/b$
times that of the polynomial. On $[-1,1]$ this follows by cosine
expansion after $x=\cos t$, since each coefficient is bounded by
twice the supremum and $|\sin(jt)/\sin t|\le j$.
Iterating on the cube bounds the sum of the nonconstant terms
of the Taylor expansion on the complex ball by
$C(\exp(C_d c)-1)(1+|x|^2)^D$. This gives both assertions.

\step{2}{Reduction of degree}
Put $\tau=l/(2D)$. We claim that some polynomial $Q$ of degree
at most $l$, $Q(0)=1$, satisfies
\begin{equation}\label{eq:qint}
 \int_{\C^d}|Q|^2|p|^{-2\tau}(1+|z|^2)^{-d-1}\dd V(z)
                      \le C D^C,
\end{equation}
where $V$ denotes Lebesgue measure in this proof.
We use the weighted $\bar\partial$ estimate of H\"ormander
\cite[Lemma~4.4.1]{Hor}. We include its short whole-space argument
to account for the singular weight and the degree bound.
For $0<\varepsilon\le1$ let
\[
 \phi=\tau\log(|p|^2+\varepsilon^2)+d\log(|z|^2+\varepsilon^2)
                   +\log(1+|z|^2),\qquad b(z)=(1+|z|^2)^{-2}.
\]
The complex Hessian is at least $bI$, by Cauchy--Schwarz for
the first two terms and differentiation of the last. In the
spaces with measure $\e^{-\phi}\dd V$ let $T,S$ be the maximal
distributional $\bar\partial$ operators on functions and on
$(0,1)$-forms, respectively. For smooth compactly supported
$v=\sum v_j\dd\bar z_j$, integration by parts gives
\[
 \|T^*v\|_\phi^2+\|Sv\|_\phi^2
  =\sum_{j,k}\|\partial_{\bar z_k}v_j\|_\phi^2+
    \int\sum_{j,k}\phi_{z_j\bar z_k} v_j\bar v_k\e^{-\phi}\dd V
  \ge\|\sqrt b\,v\|_\phi^2 .
\]
In fact $T^*v=\sum_j(-\partial_{z_j}+\phi_{z_j})v_j$.
Commuting these derivatives past $\partial_{\bar z_k}$ gives the
Hessian term and cancels the cross terms of
$\sum_{j<k}\|\partial_{\bar z_k}v_j-\partial_{\bar z_j}v_k\|_\phi^2$.
The inequality extends to the joint domain by
cutting off on expanding balls, then convolving on compact sets.
The cutoff errors are bounded in norm by $C/R$ times $\|v\|_\phi$
at radius $R$. On a fixed compact set convolution approximates the
constant-coefficient differential parts and the smooth zeroth-order
part separately. The same density argument for $T$ identifies its
adjoint with the maximal distributional expression.

For $f\in\ker S$ the orthogonal projection $v_0$ of
$v\in\operatorname{Dom}T^*$ onto $\ker S$ satisfies
$T^*v_0=T^*v$, since $\operatorname{ran}T\subset\ker S$. Hence
\[
 |(v,f)_\phi|=|(v_0,f)_\phi|
      \le \|T^*v\|_\phi\|f/\sqrt b\|_\phi.
\]
Representing this functional of $T^*v$ gives a solution
$Tu=f$ with $\|u\|_\phi\le\|f/\sqrt b\|_\phi$ whenever the latter
is finite. Take $f=\bar\partial\chi$ for a smooth cutoff equal
to one on $|z|\le r_0/2$, supported in $|z|\le r_0$ and with
gradient bounded by $C/r_0$. By \eqref{eq:chart} the bound on
$\|u\|_\phi$ is $C/r_0$ independently of $\varepsilon$.
Passing to a weak local $L^2$ limit as $\varepsilon\downarrow0$
gives $\bar\partial u=f$ and
\[
 \int |u|^2 |p|^{-2\tau}|z|^{-2d}(1+|z|^2)^{-1}\dd V
                           \le C/r_0^2 .
\]
Indeed the densities are locally bounded below, and one may take
the weak lower limit first for each fixed larger regularization,
then use monotone convergence. The solution is holomorphic at
zero, where the nonintegrable factor $|z|^{-2d}$ implies $u(0)=0$.
Thus $Q=\chi-u$ is entire and satisfies \eqref{eq:qint}.
Since $|p(z)|\le C_p(1+|z|^2)^D$, the integral of
$|Q|^2(1+|z|^2)^{-l-d-1}$ is finite. The homogeneous Taylor terms
are orthogonal on complex spheres by simultaneous rotations.
A nonzero term of degree $j$ requires
$\int_1^\infty t^{2j-2l-3}\dd t<\infty$, so $j\le l$.

\step{3}{Restriction to real points}
Set $q(\theta(x))=Q(x)/(1+|x|^2)^l$. Each monomial of the
quotient has the form $2^{-l}\theta'{}^\beta
(1+\theta_n)^{l-|\beta|}$, where $\theta'$ consists of the first
$d$ coordinates. Thus $q\in\PP_l$ after complexification.
Since $q$ equals one at the north pole and
$\|q\|_\infty^2\le(\dim\PP_l)\|q\|_{L^2(\sigma)}^2$
by rotation invariance, we have
\begin{equation}\label{eq:qtest}
 \int|q|^2\dd\nu\ge\e^{-A_l}\|q\|_{L^2(\sigma)}^2
                              \ge c l^{-d}\e^{-A_l}.
\end{equation}
For $0<t\le1$, the submean inequality on the complex ball of
radius $t$ about $x$, followed by \eqref{eq:qint}, gives
\[
 |q(\theta(x))|^2\le C D^C t^{-2d}(1+|x|^2)^{d+1-l}
 \left(\frac{\sup_{|z-x|\le t}|p(z)|}{(1+|x|^2)^D}\right)^{2\tau}.
\]
Since $l\ge d+1$, taking $t=r_0$ gives $|q|^2\le C D^C$ by
\eqref{eq:chart}.

Fix $0<\delta<1$. For each partial derivative $P_0$ of $p$,
including $p$ itself, and each direction $j$ of the coordinate
axes, discard the points at which
\[
          |\partial_j P_0|>(2D/\delta)|P_0|.
\]
On each line parallel to that axis this removes length at most
$4D\delta$. Indeed a nonzero polynomial on the line has
logarithmic derivative equal to a sum of at most $2D$ simple
fractions, with multiplicities counted. Outside distance
$\delta$ from the real parts of its roots the inequality cannot
hold. An identically zero polynomial removes no points.
Since the density of area in the chart is $C_d(1+|x|^2)^{-d}$,
integration over the other coordinates and summation over all
derivatives give an exceptional area of at most $C D^C\delta$.
On the remaining set each derivative of order $m$ is bounded by
$(2D/\delta)^m |p(x)|$. Taylor expansion gives
$\sup_{|z-x|\le\delta/D}|p(z)|\le C_d|p(x)|$.

Use $t=\delta/D$ on this set. By H\"older's inequality and
$\int |P|^2\dd\nu\le \e^{-A_D}$ we obtain
\[
  \int|q|^2\dd\nu\le C D^C\big(M\delta+
                                \delta^{-2d}\e^{-\tau A_D}\big).
\]
Take $\delta=\exp(-C_1(A_l+\log M+\log(2+D)))$ with $C_1$ large
enough that the first contribution is at most half the lower
bound in \eqref{eq:qtest}. The second must account for at least
the other half, proving \eqref{eq:amplify}.
\end{proof}

%% file: arithmetic.tex
\section{Sign computations and intersection volumes}\label{sec:arithmetic}

In Theorem~\ref{thm:fixed} we count arithmetic operations and
comparisons with $p$ and the powers in Section~C.1 as real constants.
For fixed real $p>2$ we also count bit operations on dyadic readings
and parameter approximations. The binary choices of $d,W,R,D_0$
before measurement may change the annuli $R J_l$. Even on fixed
annuli, rounding need not preserve $b_N$. Both counts exclude
obtaining moments or intersection volumes.

\subsection{Signs on the full frequency interval}
The number of spatial indices in \eqref{eq:basis} is
$O(Q^{n-1}d^2)$. The time array has $O(d\log Q)$ entries per
index, and the endpoint equalities are linear. Matrix assembly
from \eqref{eq:moments}, \eqref{eq:integrals} and integration of
the monomials in $\zeta_I$ costs polynomially many operations.
For each of the $N^2$ grid times the coefficients of
$\det(zI+B(u))$ from Section~\ref{sec:spatial} are polynomials
in $u$ of degree at most twice the matrix size. They can be
computed by interpolation on integer grids in $u,z$.

We give a sign algorithm that avoids any spacing assumptions on
polynomial roots. To check $P\ge0$ on $[1,2^p]$ test the endpoints.
If $\deg P\ge2$, we must also exclude a real root $v$ of $P'$
at which the three polynomials
\[
                 q_1=u-1,\qquad q_2=2^p-u,\qquad q_3=-P
\]
are all positive. In the real algebra $\R[u]/(P')$ form for each
$J=\prod_{j=1}^3 q_j^{e_j}$, $e_j\in\{1,2\}$, the symmetric
matrix in the power basis of
\[
           (f,g)\longmapsto\tr(\text{multiplication by }Jfg).
\]
Its signature is the sum of $\operatorname{sgn}J(v)$ at the
distinct real roots of $P'$. Indeed, on a real primary factor
the trace is the multiplicity times evaluation, and on a conjugate
pair it is twice the multiplicity times the real part of evaluation.
The latter bilinear form has signature zero, also when its
coefficient vanishes. The nilpotent directions contribute zero
in each factor. Since
$\ind_{\{x>0\}}=((\operatorname{sgn}x)^2+\operatorname{sgn}x)/2$,
the sum of the eight signatures divided by eight counts precisely
the unwanted roots. Polynomial division and symmetric elimination
compute these numbers in polynomially many operations. A nonzero
off-diagonal entry with zero diagonal entries gives an invertible
two by two pivot with one eigenvalue of each sign. This applies
also to the bisection in \eqref{eq:rounded}. All powers used
in the exact calculation can be formed by multiplication and
division from $2^p,3^p,2^{\alpha/2},2^{1/p},2^{\alpha/p},2^\nu$,
$\sqrt2$ and rational numbers. The ceilings and the dyadic
choices in \eqref{eq:rings} and \eqref{eq:E} require only
polynomially many comparisons.

\subsection{Recovering the quadratic forms from volumes}
Write $\varphi(v)$ for the column of the observed spatial functions,
that is, \eqref{eq:basis} with the Taylor replacements of
Definition~\ref{def:trial}. Its length $D$ is polynomial in $N$,
and its entries are bounded by two for large $N$. We seek an
upper estimate for the matrix
\begin{equation}\label{eq:matrix}
 A=\eta I+\int q(R_{N,Q} v)\varphi(v)\varphi(v)^t\dd\pi(v),
                \qquad \eta=2^{-3d}.
\end{equation}
If $A\le B\le(1+1/Q)A$ in quadratic form order, use $B$ in the
observation term of \eqref{eq:den} in place of the integral
matrix. The added $\eta I$ costs at most
$T(d+1)\eta |c|^2$ since $|\zeta_I|\le1$. For $T\le N$ this
is $o(2^{-d}/Q)|c|^2$. Thus the resulting denominator lies between
the original and $(1+O(1/Q))$ times the original. This suffices for
\eqref{eq:perturb}.

We construct $B$ by refining upper estimates of $A$. Each
refinement uses only volumes of sets of the form
\begin{equation}\label{eq:volumes}
 \frac{1}{|B_{R_{N,Q}}|}
 \left|\omega\cap R_{N,Q} J_l\cap
       \{x: |y^t\varphi(x/R_{N,Q})|^2\ge t\}\right|,\qquad t>0 .
\end{equation}
On each ring the test is one polynomial inequality of degree
$O_p(d)$ besides the two radial bounds. The choices of $y,t$
can depend on earlier readings.

\step{1}{Evaluating a bounded quadratic form}
Start with $B=(4D+1)I$. At any step $B\ge A\ge\eta I$.
Using a triangular factorization with a positive diagonal and
a rescaling by powers of two, choose an invertible $W$ with
\[
                   I\le W^t B W\le4I .
\]
For a column $y=W e_i$ or a sum $y=W(e_i+e_j)$ with $i<j$, we have $y^t A y\le8$ and
$|y^t\varphi|^2\le32D/\eta$. Put $f=|y^t\varphi|^2$. We estimate
$\int q(R_{N,Q}v)f(v)\dd\pi(v)$ by rounding $f$ down to the levels
\[
 \zeta\,2^j (1+i\zeta),\qquad j\ge0,\qquad
                 0\le i<1/\zeta,\qquad i,j\in\Z,
\]
up to $32D/\eta$. We take $1/\zeta$ to be the smallest power of
two at least $1024 DQ$. Values below $\zeta$ are replaced by zero.
On $f\ge\zeta$ the loss is at most $\zeta f$, so the absolute
integration error is at most $\zeta+8\zeta$. The integral of the rounded function is a sum
of level increments times the volumes \eqref{eq:volumes}, summed
over the rings. It uses $O(d\zeta^{-1}\log(2D/(\eta\zeta)))$
readings. Errors of $2^{-C d}$ per normalized reading add at most
$40d(32D/\eta)2^{-C d}$ up to a fixed factor. This is $o(1/(DQ))$
for $C$ large. The weights in \eqref{eq:volumes} for a general
$q$ are interpreted as integrals against $q$.

\step{2}{Improving the upper estimate}
Combine the readings with $\eta\|y\|^2$ and use polarization to
estimate $W^t A W$ entrywise. Since $3\cdot9/(2\cdot1024)<1/32$,
Step~1 gives an error at most $1/(32DQ)$ per entry and operator
error at most $1/(32Q)$. Conjugate back by $W^{-1}$. The resulting
symmetric matrix $\widehat A$ satisfies
\[
             -B/(32Q)\le \widehat A-A\le B/(32Q) .
\]
Take $\widehat A+B/(16Q)$ and round symmetrically to a dyadic grid
of size at most $\eta/(100DQ)$ in each entry. The new upper bound
$B'$ satisfies
\begin{equation}\label{eq:refine}
               A\le B'\le A+B/(4Q).
\end{equation}
In particular $B'$ is positive definite. Iteration gives an
upper bound $(1+1/(2Q))A+4^{-j}(4D+1)I$ after $j$ steps.
For $j=O(d+\log(2DQ))$ sufficiently large this is at most
$(1+1/Q)A$, since $A\ge\eta I$.
The number of readings and the number of operations to choose
them are polynomial in $N$.

\subsection{Binary data and arbitrary real exponents}\label{sec:binarydata}
The test is stable under approximation of the fixed constants.
In particular, it does not require decisions about equality of
a real power to an integer, or exact evaluation of an irrational
matrix entry. We give the details because the sign of an individual
polynomial need not be stable.

\clause{Choice of integers}
For \eqref{eq:equivalent} we choose $Q$ using $2^\nu$ in exact
arithmetic and take $\nu$ rational in the binary test. Put
$d_*=NQ^\alpha$ and choose integers $d,W$ and a dyadic $R$ with
\[
 d_*\le d\le 2d_*,\quad NQ^{\alpha/2}\le W\le2NQ^{\alpha/2},
 \qquad
 \frac{d_*^{1/p}}{64\sqrt N}\le R\le\frac{d_*^{1/p}}{16\sqrt N}.
\]
For $D_0/d$ take any integer in $[p+20,p+23]$. We fix $d,W,R,D_0$
before taking readings and use them throughout. The $40d$
sampling annuli in \eqref{eq:moments} are then $R J_l$.
The estimates of Lemmas~\ref{lem:taylor} and~\ref{lem:trial}
are uniform over these choices. In particular \eqref{eq:major}
uses only the upper bound on $R$ for the last inequality.
The choice of $A$ after \eqref{eq:size} absorbs a factor of two
in $d$. Thus the same proof gives \eqref{eq:two}. Coarse intervals
for $p$ of width $O((\log Q)^{-2})$ suffice for these choices
at all large scales, since the exponents of two change by
$O((\log Q)^{-1})$.

\clause{Approximation of the forms}
Reparametrize $u=1+(2^p-1)z$ with $0\le z\le1$.
Before restricting to admissible arrays, approximate the entries
of $E$ and the three coefficient matrices of $A_q$ in $z$ by
symmetric dyadic matrices. For the moment version
we can achieve absolute error
$2^{-6d}$ in the forms on all unit arrays using $C d$ fractional
bits in $p,T$ and the moments for a sufficiently large constant.
Here $T\le N$ and time grid points $j/N$ can be used exactly.

To verify this bound, keep the integer choices fixed. In the
unweighted integrals \eqref{eq:integrals}, the radii are
$0,1/2,1$. Each nonzero differentiated term of \eqref{eq:basis}
through order two has nonnegative total radial exponent.
The positive denominators $\lambda$ in \eqref{eq:integrals}
are therefore at least one. The powers at the positive radii
and their first derivatives in $p$ are polynomially bounded.
So are the factors $N^p R^{2\gamma}$ and their parameter
derivatives. In the observed term the Taylor coefficients in
$2^lt$ and their $p$ derivatives are bounded by $2^{C_1d}$.
For the derivative use the same circle as in
Lemma~\ref{lem:taylor}, with extra factor
$k(\log z-l\log 2)$. The unweighted angular integrals are rational.
For an explicit allowance, fix an integer $P>p+1$. Summing
the binomial expansions in Lemma~\ref{lem:taylor} costs at most
$(5/4)^{Pd}\sum_{j=0}^{D_0} (7/2)^j$, up to a polynomial factor
for a derivative. Thus $C=100(P+30)$ suffices for all large
scales, by the mean value theorem, the product of two such
bounds, $W=o(d)$ and the polynomial number of terms. For the
volume calculation round
the observed polynomials in $2^lt$ before forming the sets
\eqref{eq:volumes}. Their uniform errors can likewise be taken
below $2^{-10d}$. We apply the argument for \eqref{eq:refine}
to these polynomials, whose moduli are still at most two for
large $N$. The change of the exact integral matrix is at most
$2^{-8d}$ in operator norm, uniformly for $0\le q\le1$.

Since $A_q\ge2^{-d}$ on unit arrays, the errors in the denominator
are relatively $O(1/Q)$ including the volume alternative, and an
absolute error $2^{-6d}$ in the numerator contributes at most
$2^{1-5d}$ to the quotient. Taking the positive part after
maximization gives \eqref{eq:perturb}. As a precaution at the
initial scales, test the computed denominator for a lower bound
of $2^{-d-1}$ on unit arrays by the sign procedure. Use zero
outputs if this bound fails.

\clause{Bit cost}
For fixed $n,p$ all arrays have polynomial size in $N$. The
powers of two and three needed for the entries have exponents of
magnitude $O_p(d^2)$, including $lpk$ on the last rings. They
can be evaluated with certified error in polynomial bit cost.
For example use the series for
$2\operatorname{arctanh}((b-1)/(b+1))=\log b$ at $b=2,3$, then
the exponential series with the factorial tail bound. Polynomially
many guard bits suffice, or one can compute powers of the fixed
constants by rational interval arithmetic after rounding the input
parameters. The binomial factors, the angular factors in
\eqref{eq:integrals} and the time integrals then involve products
and sums of polynomially many rationals of polynomial bit length.
In \eqref{eq:refine} each
stored $B$ has polynomial bit length by the rounding in Step~2
and $\eta I\le B\le C(D+1)I$. The diagonal rescaling can be done
by comparisons with powers of four after rational elimination.
The levels in Step~1 are dyadic with polynomial bit length. Expansion of the query polynomials in physical
coordinates adds only polynomially many bits, since both $l$
and the degrees are $O_p(d)$.

Finally a rational basis for the endpoint constraints follows by
elimination. Determinants and minors of polynomial order have
polynomial bit length after clearing denominators, by the determinant
expansion. Elimination by Schur complements uses ratios of minors.
Interpolation uses a linear system of polynomial size on integer
points. To form the trace matrices it suffices to compute powers
of the companion matrix through polynomial order, with a common
denominator raised to at most the same order. Thus the sign
procedure and bisection have polynomial bit cost. All these
bounds refer to a single scale in Theorem~\ref{thm:fixed}.
Construction~\ref{con:lp} uses a different, much larger
discretization.

%% file: separation.tex
\section{Separated energies in prescribed angular degrees}
\label{sec:separation}

We prove Proposition~\ref{prop:separated} for every real
$\gamma>1$. We will keep almost all radial levels in each degree of a short
block of consecutive degrees. To this end we count close pairs
of energies for two fixed degrees in the block. We use finite-order
Bohr--Sommerfeld quantization, for which we give a reduction to
the harmonic oscillator, and a determinant argument for points
near a curve. For the underlying methods see \cite{CdV} and
\cite[pp.~4--5 of the author's version]{BP}. We need uniform estimates as the angular degree
varies and the curve itself changes with the energy.

\subsection{Radial count and the action}
For energy $E>0$ let
\[
 h=E^{-1/s},\qquad \nu_\ell=\ell+(n-2)/2,\qquad
 w=h\nu_\ell,\qquad r=E^{1/(2\gamma)}\e^t .
\]
Here $w$ denotes scaled angular momentum. At an eigenvalue,
$U(t)=r^{(n-2)/2}R(r)$ for the radial factor in \eqref{eq:radial}
satisfies
\begin{equation}\label{eq:phaseode}
 -h^2 U''+(w^2-V(t))U=0,\qquad V(t)=\e^{2t}-\e^{2pt}.
\end{equation}
The positive maximum $M_0$ of $V$ is nondegenerate. Denote its
two inverse branches on $(0,M_0)$ by $t_-(x)<t_+(x)$. Put
\begin{equation}\label{eq:action}
 I(w)=\frac1\pi\int_{t_-(w^2)}^{t_+(w^2)}
                 \sqrt{V(t)-w^2}\dd t,\qquad 0<w<\sqrt{M_0}.
\end{equation}
The function $I$ is positive and strictly decreasing. It is real
analytic, as is seen by an affine change to a fixed interval and
factoring out square roots of the distances to the endpoints.

Uniformly for $w$ in a compact subinterval of this range,
\begin{equation}\label{eq:countaction}
        \#\{j:\lambda_{\ell,j}<E\}
                   = h^{-1}I(w)+O(h^{-3/4}).
\end{equation}
Indeed the radial form minus $E$ times the squared norm becomes,
up to a positive factor,
\[
   \int_\R \big(h^2|U'|^2+(w^2-V)|U|^2\big)\dd t .
\]
The change of variables preserves the maximal dimension of a
negative subspace on smooth compactly supported tests. These
give the count by form approximation. For large $E$ we have
$\ell>0$, so the centrifugal term bounds the cost of cutting
off at zero. Outside a fixed interval the potential $w^2-V$
is nonnegative. On that interval use Dirichlet and Neumann
bracketing on cells of length comparable to $\sqrt h$. With
the two extrema of the potential on each cell, the elementary
one-dimensional count differs by at most one per cell from the
corresponding sum for
$(\pi h)^{-1}\int(V-w^2)_+^{1/2}\dd t$.
The integrand before division by $\pi h$ is uniformly
$1/2$-H\"older, giving total error $O(h^{-1/2}+h^{-3/4})$.

\subsection{The nonalgebraic graph of the action derivative}
To compare nearby degrees we express $I'$ in the coordinate $z=I(w)/w$.
Put
\[
  S(w)=I(w)/w,\qquad W=S^{-1},\qquad T(z)=I'(W(z)).
\]
These functions are real analytic since $I>0$ and $S'<0$.
In \eqref{eq:quant} the continuous coordinate $z$ agrees up to
higher order corrections with $(k+1/2)/\nu_\ell$ for an integer $k$.
We prove that the graph of $T$ is nonalgebraic by continuing
$I'$ to a logarithmic singularity.

\begin{lemma}\label{lem:transcend}
No nonzero polynomial $P$ satisfies $P(z,T(z))=0$ on a nonempty
open subinterval of the range of $S$.
\end{lemma}
\begin{proof}
For $F(z)=I(\sqrt z)$, splitting \eqref{eq:action} at the maximum
gives
\begin{equation}\label{eq:abel}
 F'(z)=-\frac1{2\pi}\int_z^{M_0}
           \frac{t_-'(x)-t_+'(x)}{\sqrt{x-z}}\dd x .
\end{equation}
The two derivatives have integrable square-root singularities at
$M_0$. We continue around zero through the angle $2\pi/\gamma$
to separate them. Write $\zeta=\exp(2\pi\ii/\gamma)\ne1$.

In terms of $y=\e^{2t}$ the inverse equation is
$x=y(1-y^\gamma)$. Near zero on the positive ray put $v=y^\gamma$
on the left branch and $u=1-y^\gamma$ on the right. Then
\[
 \begin{array}{ll}
 v=x^\gamma(1-v)^{-\gamma},&
 t_-(x)=\tfrac12(\log x-\log(1-v)),\\
 u=x(1-u)^{-1/\gamma},&
 t_+(x)=(2\gamma)^{-1}\log(1-u).
 \end{array}
\]
The power series for $v$ in $x^\gamma$ and for $u$ in $x$
have nonnegative coefficients and converge absolutely up to
$|x|=M_0$. To see this, iterate from zero. The coefficients
increase and stabilize in each degree. At $M_0$ the iterations
are bounded by the fixed points $1/p$ and $\gamma/p$, respectively.
Monotone convergence gives the assertions. At $\zeta M_0$ the
strict inequality $|u(\zeta M_0)|<\gamma/p$ follows since the
coefficients of $x,x^2$ are positive. The derivative of
$u(1-u)^{1/\gamma}$ there is nonzero, so $t_+$ extends
holomorphically across $\zeta M_0$. On the other branch,
$x^\gamma$ returns to the positive ray under the chosen
continuation, and
\[
 t_-'(\zeta x)=\zeta^{-1}t_-'(x)
       =\zeta^{-1}\big(c_0(M_0-x)^{-1/2}+O(1)\big)
       \quad(x\uparrow M_0),\qquad c_0>0 .
\]

Fix $z_0\in(0,M_0)$. Move $z$ along the circular arc from $z_0$
to $\zeta z_0$, then along the ray to $\zeta t$,
$z_0<t<M_0$. In \eqref{eq:abel} integrate back along the traversed
path to $z_0$ and then on $[z_0,M_0]$, continuing the branches.
This gives analytic continuation, since the path is simple and
meets the original interval only at $z_0$. Locally one may
keep the contour fixed except for an initial piece in a disk of
regularity, where $x=z+\xi^2$ removes the endpoint singularity.
Deformation within the disk gives agreeing germs.
As $t\uparrow M_0$ the arc and the positive ray contribute
bounded terms, as does the bounded remainder of the numerator
on the rotated ray. The remaining term is a nonzero constant
times
\[
 \int_{z_0}^{t}\frac{\dd x}{\sqrt{(M_0-x)(t-x)}}
     =2\operatorname{arsinh}\sqrt{\frac{t-z_0}{M_0-t}}
     =\log\frac1{M_0-t}+O(1).
\]
Along this continuation $w=\sqrt z$ tends to a nonzero limit,
so $I'(w)=2wF'(z)$ has the same logarithmic growth with a nonzero
coefficient. By integration $S(w)$ tends to some $z_*$, with
$S(w)-z_*=O(b\log(1/b))$ for $b=M_0-t$. If
$P(S(w),I'(w))=0$, divide out the common powers of $S(w)-z_*$
from the coefficients in the second variable. The identity
persists since $S$ is nonconstant. Divide now by the highest
power of $I'(w)$ whose coefficient is nonzero at $z_*$. All
other terms tend to zero, a contradiction.
\end{proof}

\subsection{Quantization with a uniform remainder}
For a compact interval $J_0\subset(0,\sqrt{M_0})$ and an integer
$q\ge1$, we claim that there are real analytic functions $C_i$
near $J_0$ such that, writing
$I_h=I-\frac12\sum_{i=1}^q h^{2i}C_i$, every large eigenvalue
with $w\in J_0$ satisfies
\begin{equation}\label{eq:quant}
        h(k+1/2)=I_h(w)+O_{J_0,q}(h^{2q+2})
                   \quad\text{for some integer } k\ge0.
\end{equation}
Only inclusion in these intervals is needed. We transform the
leading potential, correct successive powers of $h$ and estimate
the residual on an actual eigenfunction.

\step{1}{A common interval across the turning points}
Put $A=2I(w)$. Between the turning points define $t=t(z,w)$ by
\[
 \int_{t_-(w^2)}^t\sqrt{V(\xi)-w^2}\dd\xi
                =\int_{-\sqrt A}^z\sqrt{A-\eta^2}\dd\eta .
\]
The complete integrals agree. Each side at the left endpoint
is the distance to the endpoint raised to $3/2$ times a positive
analytic factor. Raising to the power $2/3$ gives analytic
inversion there. Using the complementary integrals gives
inversion at the right endpoint. Thus the increasing analytic
diffeomorphism extends a uniform distance past both endpoints,
and $(t')^2(w^2-V(t))=z^2-A$ on the extension. The substitution
$U(t(z))=\sqrt{t'}\,v(z)$ in \eqref{eq:phaseode} gives the
potential
\[
    z^2-A-\frac{h^2}{2}
         \left(\frac{t'''}{t'}-\frac32(t''/t')^2\right).
\]

\step{2}{Constant corrections}
Suppose all correction terms through order $h^{2i-2}$ are
constant in $z$ and the next term is $h^{2i}b_i(z,w)$.
The change $z=x+h^{2i}g(x,w)$ with the same amplitude rule
replaces its coefficient by
$b_i+2(x^2-A)g_x+2xg$. To obtain a constant take
\begin{align*}
 C_i(w)&=\frac1\pi\int_{-\sqrt A}^{\sqrt A}
                       \frac{b_i(y,w)}{\sqrt{A-y^2}}\dd y,\\
 g(x,w)&=\frac1{2\sqrt{A-x^2}}
             \int_{-\sqrt A}^x
              \frac{b_i(y,w)-C_i(w)}{\sqrt{A-y^2}}\dd y .
\end{align*}
Differentiating $2\sqrt{A-x^2}g$ verifies the equation.
The numerator vanishes at both endpoints, so factoring the
square roots gives analytic extension. Scaling to $[-1,1]$
shows analytic dependence of $C_i$ on $w$. Each transformation
is analytic in $h^2$ with derivative bounded above and away
from zero for small $h$. After finitely many decreases of the
extension lengths, Taylor expansion gives the final potential
$x^2-2I_h(w)+O_{J_0,q}(h^{2q+2})$ a uniform distance past
$[-\sqrt A,\sqrt A]$.

\step{3}{Cutting off an eigenfunction}
By \eqref{eq:regular} and Lemma~\ref{lem:tails}, $U,U'$ belong
to $L^2(\R,\dd t)$, since $\ell>0$ here. Normalize $\|U\|=1$.
Outside a slightly enlarged allowed interval $D$ one has
$w^2-V\ge c>0$ uniformly. Choose $D$ within the transformation
domain with fixed margins. For
$\varphi=\delta\min(\dist(t,D),L)$, $\delta^2<c/2$, testing
\eqref{eq:phaseode} with $\e^{2\varphi/h}U$ gives
\[
 \int_\R\big(h^2|(\e^{\varphi/h}U)'|^2+
       (w^2-V-|\varphi'|^2)\e^{2\varphi/h}|U|^2\big)\dd t=0 .
\]
The negative part is bounded uniformly in $L$. Hence $U,hU'$
are exponentially small in norm at fixed positive distance
outside $D$. The coordinate and amplitude changes and their
inverses have uniform derivative bounds on the compact intervals.
Cutting off the transformed function in the two extensions,
with derivatives supported a fixed distance from the preimage
of $D$, gives a norm bounded above and away from zero. The
residual for $-h^2\partial_x^2+x^2$ at energy $2I_h(w)$ has
norm $O(h^{2q+2})$. By the spectral theorem this energy is within
$O(h^{2q+2})$ of $h(2k+1)$ for some $k\ge0$. Indeed the
oscillator factors as $(-h\partial_x+x)(h\partial_x+x)+h$.
For an eigenfunction $v$ of energy $\lambda$,
$(h\partial_x+x)v$ is either zero or an eigenfunction of energy
$\lambda-2h$, by reversing the factors. Since $\lambda\ge h$,
iteration ends at a Gaussian of energy $h$.
This proves \eqref{eq:quant}.

\subsection{Close energies in two nearby degrees}
In a block of $R^{1-a/2}$ consecutive degrees it suffices to
lose $O(R^{a/4})$ levels for each pair of degrees. Keeping the
two degrees fixed allows a determinant estimate on a curve.

\begin{proof}[Proof of Proposition~\ref{prop:separated}]
We first choose an interval of slopes, then count near
coincidences and apply the radial count.

\step{1}{A nonsingular determinant}
Set $\epsilon=a/4$ and take an integer $d$ so large that
\[
 \epsilon L(L-1)/2>S_0,\qquad L=(d+1)(d+2)/2,\qquad
 S_0=d(d+1)(d+2)/3 .
\]
Here $L$ counts the monomials $z^i y^j$, $i+j\le d$, and $S_0$
is the sum of their total degrees. By Lemma~\ref{lem:transcend}
the analytic functions $z^i T(z)^j$ are linearly independent.
Their Wronskian is nonzero at some point. Indeed, elimination
on Taylor coefficients gives a basis with distinct orders of
vanishing at an interior point. The leading Wronskian coefficient
is nonzero by the Vandermonde determinant of these orders.

Choose a short compact interval $I_0$ of positive length about
a point of nonvanishing Wronskian. Form the matrix
\begin{equation}\label{eq:difference}
 \big([z_1,\ldots,z_b](z^i T_1(z)^j)\big)_{1\le b\le L,\ i+j\le d}
\end{equation}
of divided differences at distinct $z_b\in I_0$.
For small enough $I_0$ and all $T_1$ sufficiently close to $T$
in $C^{L-1}(I_0)$ the entries are bounded and the determinant is
bounded away from zero. Indeed each entry is a derivative of
order $b-1$ somewhere in $I_0$ divided by $(b-1)!$, so this
follows by continuity.

\step{2}{The curve for two degrees}
Choose $0<b_1<b_2$ so that $[b_1,b_2]$ lies in the interior
of $W(I_0)$. Take $\eta_0>0$ so small that for
$b_1R\le\ell\le b_2R$ and $R^s\le E\le(1+\eta_0)R^s$,
$w=E^{-1/s}\nu_\ell$ stays in a fixed compact subinterval of
that interior for large $R$. Use \eqref{eq:quant} on a compact
interval containing $W(I_0)$ in its interior, taking $q>L$
large enough as specified below. Each integer $k$ occurring in
\eqref{eq:quant} identifies at most one energy in a given degree
in this range. Indeed with $v=E^{1/s}$,
\[
 \frac{d}{dv}\big(v I_{1/v}(\nu_\ell/v)\big)
            = I(w)-wI'(w)+O(R^{-2})\ge c>0.
\]
For a given $k$ the possible values of $v$ thus differ by
$O(R^{-2q-1})$. The corresponding energy difference is
$O(R^{s-2q-2})$. For $q$ large this is less than the gap
in Lemma~\ref{lem:count}.

Fix degrees $\ell<\ell'$ in a block as in the proposition.
Write $\nu=\nu_\ell$, $\nu'=\nu_{\ell'}$, $u=(\nu'-\nu)/\nu$,
so $c/R\le u\le C R^{-a/2}$. For each pair of energies
$E,E'$ of these degrees in the range with $|E-E'|\le R^{-A}$,
put
\[
       z=\frac{k+1/2}{\nu},\qquad y=\frac{k'-k}{\nu'-\nu}.
\]
By \eqref{eq:quant}, for $h=E^{-1/s}$,
\begin{equation*}\tag{D.6a}\label{eq:paircoords}
 z=I_{w/\nu}(w)/w+O(R^{-2q-2}),\qquad
 y=\frac{I_{w/\nu}((1+u)w)-I_{w/\nu}(w)}{uw}
                +O(R^{-2q-1}).
\end{equation*}
To obtain $y$ in \eqref{eq:paircoords} we replace $(E')^{-1/s}$
by $h$ in \eqref{eq:quant} at $E'$ before subtracting the two relations.
This costs $O(R^{-A-s})$ before division by $uw$, since
$k',\nu'=O(R)$. Take $A+s>2q+2$.

In particular $z\in I_0$. Let $W_\nu$ be the inverse of
$w\mapsto I_{w/\nu}(w)/w$ there. It exists for large $R$ by
$S'<0$ and converges in every fixed derivative to $W$ by the
implicit function theorem with parameter $1/\nu$. Then
\[
 y=T_{\nu,u}(z)+O(R^{-2q-1}),\qquad
 T_{\nu,u}(z)=\int_0^1 I'_{W_\nu(z)/\nu}
                        ((1+tu)W_\nu(z))\dd t .
\]
Here the prime differentiates the action argument only. The
integral is the divided difference in \eqref{eq:paircoords}
with $w$ replaced by $W_\nu(z)$ at a cost $O(R^{-2q-2})$.
These functions converge to $T$ in $C^{L-1}(I_0)$ uniformly
for the allowed degrees. Only the fixed order $q$ is used.

\step{3}{Counting the pairs}
By the gap in a fixed degree, increasing $A$ if necessary,
a given $E$ has at most one such $E'$. The $z$ values for
distinct pairs are separated by at least $1/\nu\ge c/R$.
Thus the bounds in \eqref{eq:difference} with $T_1=T_{\nu,u}$
persist on replacing its values by the actual $y$ values. Indeed
the coefficients of a divided difference of order $b-1$ are
$O(R^{b-1})$, and $2q+1>L$.

If $L$ such points had $z$ in an interval of length $R^{-\epsilon}$,
the evaluation determinant of our monomials would be nonzero.
It equals the divided difference determinant times
$\prod_{i<j}(z_j-z_i)$, so its modulus would be at most
$C R^{-\epsilon L(L-1)/2}$. At all these points the denominators of $z$ and $y$ divide
the fixed integers $2\nu$ and $\nu'-\nu$, respectively.
Clearing the denominators column by column gives a lower bound
$(c/R)^{S_0}$, a contradiction. Covering $I_0$ gives at most
$C R^{a/4}$ pairs for the two degrees.

\step{4}{The remaining levels}
In each degree remove every level involved in these pairs with
any other degree of the block. This discards at most
$C R^{1-a/4}$ levels per degree. The others have the required
separation, including within a degree by Lemma~\ref{lem:count}.
Apply \eqref{eq:countaction} at the endpoints of each middle
half in Proposition~\ref{prop:separated}. The increase in $E^{1/s}$
is at least $c\eta R/m$. Since $I$ is decreasing and bounded
below on our momentum interval, the increase in
$E^{1/s}I(E^{-1/s}\nu_\ell)$ is at least $c'\eta R/m$.
For fixed $\eta$ both the count error $O(R^{3/4})$ and the
discarded count $O(R^{1-a/4})$ are $o(\eta R/m)$. This proves
the assertion with a constant independent of $\eta$.
\end{proof}

%% file: interpolation.tex
\section{Simultaneous approximation of the ground state signal}
\label{sec:interp}

We prove Proposition~\ref{prop:interpolation}. The angular points
will serve two purposes. They must allow positive quadrature, and
the values of the harmonics there must allow approximation in time.
We first arrange the radial levels and harmonics in lists of
length $J$. A determinant estimate will allow us to prescribe
small neighbourhoods for all the points before choosing them.
We then use the determinant to bound the error of approximation
in a Hilbert space of time signals.

\subsection{Lists of modes and their angular frequencies}
Write $\Lambda=R^s$ and take a small fixed
$0<\eta\le\min(\eta_0,1/16)$, to be chosen below.
For $\Lambda\le\mu\le(1+\eta)\Lambda$ put
\[
                     u_\mu=(\mu-\Lambda)/(\eta\Lambda).
\]
The constants in the next estimates are independent of $\eta$
for all sufficiently large $R$ depending on $\eta$.

Use spherical coordinates with azimuth $\theta_1$ in the first
plane. In passing from $\mathbb S^{j-1}$ to $\mathbb S^j$ write
$(x',t)=(\sin\theta_j\,\omega,\cos\theta_j)$, where
$\omega\in\mathbb S^{j-1}$. We allow all angles to run through
$[0,2\pi]$. For every tuple
\[
       1\le k_1\le\cdots\le k_{n-1}=\ell,\qquad P\mid k_1 ,
\]
there is a complex harmonic $H_{\mathbf k}$ of degree $\ell$
whose highest Fourier tuple in lexicographic order is $\mathbf k$,
with coefficient one. We can require vanishing on $\mathcal M_P$.
For $\ell\asymp R$ we can take
\begin{equation}\label{eq:leading}
             \|H_{\mathbf k}\|_\infty+\Lip(H_{\mathbf k})
                    \le \exp(C R\log R).
\end{equation}
In the first plane use $\e^{\ii k_1\theta_1}$ if $P=1$ and
$2\ii\sin(k_1\theta_1)$ if $P>1$. Given a homogeneous harmonic
$H_m$ in $j$ variables, extend from degree $m=k_{j-1}$ to degree
$l=k_j$ by taking
\[
 H_m(x')\sum_{b=0}^{\lfloor(l-m)/2\rfloor}
            c_b |x'|^{2b}t^{l-m-2b},\quad
 c_0=1,\quad c_{b+1}=
   -\frac{(l-m-2b)(l-m-2b-1)}{2(b+1)(2m+j+2b)}c_b .
\]
The recurrence follows by applying the Laplacian, since
$\Delta(|x'|^{2b+2}H_m)=2(b+1)(2m+j+2b)|x'|^{2b}H_m$.
The highest coefficient in $\theta_j$ of the new factor is
$2^{-l}\ii^{-m}\sum_b(-1)^b c_b$, of modulus at least $2^{-l}$.
Normalize it to one. The recurrence gives \eqref{eq:leading}
since there are at most $O(R)$ factors of polynomial size per
coordinate, and the Lipschitz bound follows on great circles.
Vanishing on the meridians persists under every extension.

For $n\ge3$ take the first $n-2$ indices up to $b_1 R/2$.
There are at least $cR^{n-2}/P$ choices, by using successive
disjoint subintervals of length comparable to $R$ and $P=o(R)$.
For $n=2$ the lower tuple is empty, and $P=1$. For each such
tuple partition the available degrees in $[b_1R,b_2R]$
into consecutive blocks of length
\[
                  q=\lceil C_0 J/(\eta R)\rceil ,
\]
ignoring a last incomplete block. For fixed $\eta$ we have
$q\le R^{1-a/2}$ for large $R$, since $s=2-a$ and
$J\le R^{s+a/4}$. By Proposition~\ref{prop:separated} we can
take $J$ indices $i=(\ell,j)$ per block, distributed as evenly
as possible over the $m$ middle halves, if $C_0$ is sufficiently
large depending on $n,\gamma$. Each such list
of $J$ modes consists of a harmonic $H_{\mathbf k}$ paired with
a radial index $i$ for every entry. The lists, ordered by the
lower tuple and then by the block, have strictly ordered Fourier
tuples across their boundaries. Their number is at least
\[
       c R^{n-1}/(Pq)\ \ge\ c'\eta R^n/(P J)\ \gg\ d^{n-1},
\]
where the ratio in the last comparison tends to infinity by
\eqref{eq:batch}.

Within any list the Vandermonde determinant of the $u_{\mu_i}$
has modulus at least $\e^{-C J^2}$. Indeed the middle halves
contain at most $2J/m$ entries each. In the same interval the
normalized gaps are at least $R^{-A-s}$, and between intervals
$l$ places apart they are at least $l/(2m)$. Thus for a fixed
entry the sum of the logarithms of reciprocal gaps is at most
\[
 C\frac{J}{m}\left(\log R+\sum_{l=1}^{m-1}\log\frac{2m}{l}\right)
                           \le C'J
\]
by the factorial bound. The constant is uniform in $\eta$.

\subsection{Choosing directions by a volume estimate}
We first prescribe small neighbourhoods whose points admit a
quadrature formula. We then choose the points so that the
columns corresponding to one point retain a lower volume bound
after projection away from all other points.

There are $M\le C d^{n-1}$ points of $\sphere$ and positive
weights summing to one which integrate $\PP_{2d}$ exactly.
Indeed the mean of a vector of basis evaluations belongs to
the convex hull of its values, so this follows by
Carath\'eodory's theorem. For $Q\in\PP_d$ of mean zero and
unit $L^2(\sigma)$ norm the weighted first and second moments
of the values are zero and one. By rotation invariance
$\|Q\|_\infty\le\sqrt{\dim\PP_d}\le Cd^{(n-1)/2}$. The weighted
mean of $|Q|$ is at least $1/\|Q\|_\infty$, so both signs occur
with modulus at least $c d^{-(n-1)/2}$. Since
$\Lip(Q)\le C(1+d)^2\|Q\|_\infty$ on great circles, the signs
persist under displacements of at most $2d^{-C_1}$ for $C_1$
large depending only on $n$.

For each $b\in\mathcal B$ use a copy of the $M$ closed caps of
radius $d^{-C_1}$ about these points. Choose any one point in
each cap of this copy. Replacing evaluations at the chosen points
by uniform averages on caps of radius $\epsilon$ centred there
still preserves both signs, since $\epsilon<d^{-C_1}$.
Consequently the uniform moments on $\PP_d$ belong to the convex
hull of the moment vectors of the latter averages. Otherwise
separation and subtraction of the uniform mean would contradict
the two signs. Thus every choice admits weights giving
\eqref{eq:design}, with the density bound coming from the
reciprocal of one cap area.

Put $B=|\mathcal B|$ and take $2BM$ of the ordered lists of
modes. Use their $2BMJ$ entries as row indices $\rho$. Write
$i(\rho)$ for the radial index, $\mathcal Y_\rho$ for the corresponding
harmonic and $\mu_\rho=\mu_{i(\rho)}$ for its energy.
For a point $x=(b,\ang)$ define
\begin{equation}\label{eq:nodecolumns}
 v_\rho(x)=\xi_{i(\rho),b}\mathcal Y_\rho(\ang),\qquad
 W_x(c)_{\rho,j}=\overline{v_\rho(x)}(u_{\mu_\rho}-c)^j,
                         \qquad 0\le j<J.
\end{equation}
For a matrix $U$ let $\operatorname{vol}(U)=\sqrt{\det(U^*U)}$.
We show that one can choose a representative in every prescribed
cap of each copy so that, if $P_x$ projects orthogonally off the
columns at the other representatives, then
\begin{equation}\label{eq:nodevolume}
 \operatorname{vol}(P_xW_x(c))\ge\e^{-2C_2J^2},\qquad
       \|W_x(c)\|\le\e^{C_3 J}\qquad(|c|\le1).
\end{equation}
Here and below the norm of a matrix is its Euclidean operator
norm. The upper bound follows from \eqref{eq:leading},
$|\log|\xi_{i,b}||=o(J)$ and the polynomial dimensions.
Changing $c$ multiplies each group of columns on the right by
a triangular matrix with unit diagonal. Thus the projection and
volume are independent of $c$.

\step{1}{A square determinant}
Start with $2M$ unrestricted points in each copy. At $c=0$ the
concatenated matrix $W$ of all their columns is square.
Its determinant has modulus at least $\e^{-C BM J^2}$ somewhere.
To see this, consider its conjugate as a Fourier polynomial in
the separate angles of all points. At the first point the largest
possible tuple in a determinant term is the sum of the largest
$J$ leading tuples. This requires the last list of rows, since
the tuples are strictly ordered across lists. It also requires
the leading coefficient of each chosen harmonic. Continuing
with the other points assigns a whole list to each in reverse
order. Summing over permutations within each list gives its
Vandermonde determinant times the product of the corresponding
$\xi_{i,b}$, up to sign. Since each Vandermonde has modulus
at least $\e^{-CJ^2}$ and $|\log|\xi_{i,b}||=o(J)$, the
coefficient has modulus at least $\e^{-C BM J^2}$. The
supremum dominates this coefficient.

\step{2}{One representative in each cap}
We allow up to $2M$ points per copy, each assigned to at most
one prescribed cap of that copy containing it. A cap is occupied
if at least one point is assigned to it. For each such configuration
use all its columns at $c=0$ to form $W$, with volume one for
the empty configuration. We maximize
\[
 \log\operatorname{vol}(W)+C_2 J^2
            \big(\#\text{points}+\#\text{occupied caps}\big).
\]
The maximum exists by compactness and finiteness of the assignment
choices. Moving one point into any prescribed cap in its copy
can be done at a loss of at most $C RJ\log R=o(J^2)$ in the log
volume. Indeed the exterior product of the columns is polynomial
of degree at most $C RJ$ in this point. Pair with a unit vector
giving its original norm and apply Lemma~\ref{lem:remez} on the
cap, whose area is at least $R^{-C}$. This also works for complex
coefficients by taking a suitable real part.

Move the points of Step~1 to occupy all the caps. The resulting
objective is at least $(3C_2-C)BMJ^2$ for a constant $C$
independent of $\eta,C_2$. On the other hand, every configuration
has log volume at most $o(BMJ^2)$ by the column norms at $c=0$.
If any copy has at most $M$ points, the bonus is at most
$(3B-1)M C_2 J^2$. Choose $C_2>2C+2$, recalling $B\le2$.
At a maximizer every copy then has more than $M$ points.
If a cap is unoccupied, a spare point can be moved into it
without losing any occupied cap. This would increase the
objective. Thus all caps are occupied.

Deletion of any one point loses at most $2C_2 J^2$ of the bonus.
The ratio of the volume before deletion to that after deletion
equals the volume of the deleted columns projected off the
others, by orthogonalization. Maximality gives the lower bound
in \eqref{eq:nodevolume}. Retaining only one representative per
cap preserves this lower bound since projecting off fewer
columns increases the Gram matrix in quadratic form order.
This proves \eqref{eq:nodevolume}.

\subsection{Time approximation with the quadrature weights}
For each copy we choose weights giving \eqref{eq:design} on the
chosen cap averages. Dividing these weights by $B$ gives numbers
$p_x$ of total sum one over the $BM$ points. We will
estimate the error with these weights, since the rate $J/\Lambda$
can grow more slowly than $\log M$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:interpolation}]
Use counting measure on the points and row indices. In
$L^2((0,\infty),\C^{BM})\oplus\C^{2BMJ}$ consider the target
and the family
\[
  v=\big((\sqrt{p_x}\,\e^{-\la t})_x,0\big),\qquad
  V_\rho=\big((\sqrt{p_x}\,\e^{-\mu_\rho t}v_\rho(x))_x,
                                    \e^{-C_5 J}e_\rho\big),
\]
where $e_\rho$ is a coordinate vector. We prove that the distance
of $v$ to the span of the $V_\rho$ is at most
$\Delta=\exp(-c_0 J/\Lambda)$. First take
$C_4>10(1+C_2+C_3)$ with the constants in \eqref{eq:nodevolume}.
We take $\eta$ small enough in terms of $C_4$, then $C_5$ large
and $c_0>0$ small. The estimates below specify the choices.

\step{1}{One large Laplace transform}
Suppose a unit vector $(f,g)$ perpendicular to the span has
pairing with $v$ of modulus greater than $\Delta$. For
$\operatorname{Re} z>0$ put
\[
 F_x(z)=\sqrt{p_x}\int_0^\infty f_x(t)\e^{-zt}\dd t,\qquad
 a_x=\sqrt{p_x}\|f_x\|_2 .
\]
These transforms are holomorphic with
$|F_x(z)|\le a_x/\sqrt{2\operatorname{Re}z}$ and
$\sum_x a_x\le1$. We have
\begin{equation}\label{eq:dualsmall}
 \left|\sum_x F_x(\la)\right|>\Delta,\qquad
 \left|\sum_x\overline{v_\rho(x)} F_x(\mu_\rho)\right|
                                  \le\e^{-C_5J}\quad\text{for all }\rho .
\end{equation}
For some $x_0$ we must have
\[
     a_{x_0}\ge c\Delta/(BM),\qquad
            |F_{x_0}(\la)|\ge c\Delta\,a_{x_0}
\]
with a fixed small $c>0$. The points violating the first inequality
contribute at most $c\Delta/\sqrt{2\la}$ in total, and those
violating the second at most $c\Delta$.

Apply the three-circles inequality to $F_{x_0}/a_{x_0}$ about
$\Lambda$ with radii
$\eta\Lambda/2,\Lambda-\la,\Lambda-\la/2$. The outer maximum
is bounded by a constant, and the middle maximum is at least
$c\Delta$. The weight on the logarithm of the inner maximum is
\[
 \frac{\log((\Lambda-\la/2)/(\Lambda-\la))}
      {\log((\Lambda-\la/2)/(\eta\Lambda/2))}
                    \ge \frac{c'}{\Lambda\log(2/\eta)} .
\]
Thus for some $z_0=\Lambda+\eta\Lambda c_*$ with $|c_*|\le1/2$,
\begin{equation}\label{eq:inner}
 \log|F_{x_0}(z_0)|
     \ge\log\frac{c\Delta}{BM}
             -C\log(2/\eta)(\Lambda+c_0J)\ge-J.
\end{equation}
For the last inequality take $c_0$ sufficiently small after
fixing $\eta$ and use $\Lambda+\log M=o(J)$. It is important here
that the factor $1/(BM)$ enters only outside the three-circles
estimate.

\step{2}{Many approximate linear relations}
Expand
\[
   F_x(z_0+\eta\Lambda w)=\sum_{j\ge0}a_{x,j}w^j,\qquad
                    |a_{x,j}|\le C(4\eta)^j
\]
by Cauchy's estimate at radius $\Lambda/4$ in the $z$ variable.
Put $l=\lfloor J/2\rfloor$. For $0\le k<l$ multiply the series
by $w^k$ and truncate before degree $J$. Put these $l$ coefficient
columns in a $J$ by $l$ matrix $D_x$. At
$w=u_{\mu_\rho}-c_*$ we have $|w|\le2$ and the omitted part is
bounded by
\[
              C 2^k\sum_{j\ge J-k}(8\eta)^j .
\]
Choose $\eta$ small enough that this is at most
$\e^{-(C_4+4)J}$ for large $J$. Multiplication in the second
bound of \eqref{eq:dualsmall} costs at most $2^J$. Thus by
taking $C_5>C_4+5$ we obtain
\begin{equation}\label{eq:approxnull}
          \left\|\sum_x W_x(c_*) D_x\right\|\le\e^{-C_4 J}.
\end{equation}
Indeed $\max_{\rho,x}|v_\rho(x)|\le\e^{o(J)}$ and all dimensions
are polynomial in $R$.

Applying $P_{x_0}$ on the left in \eqref{eq:approxnull} gives
$\|U D_{x_0}\|\le\e^{-C_4 J}$ for $U=P_{x_0}W_{x_0}(c_*)$.
The first $l$ rows of $D_{x_0}$ form a triangular matrix with
diagonal $F_{x_0}(z_0)$. By Cauchy--Binet and \eqref{eq:inner},
the full $J$ by $l$ matrix has column volume
$\operatorname{vol}(D_{x_0})\ge |F_{x_0}(z_0)|^l\ge\e^{-Jl}$.
Orthogonalizing the columns gives an orthonormal basis of
$\operatorname{ran}D_{x_0}\subset\C^J$ whose images under $U$
have volume at most $\e^{-(C_4-1)Jl}$.
Completing the basis and using \eqref{eq:nodevolume} gives
\[
     \log\operatorname{vol}(U)
       \le -(C_4-1)Jl+C_3 J(J-l)<-2C_2 J^2 ,
\]
a contradiction. This proves the distance bound.

\step{3}{From points to caps}
Project $-v$ onto the span of the $V_\rho$, writing the projection
as $\sum_\rho b_\rho V_\rho$. The second component gives
$\|(b_\rho)\|_2\le\e^{C_5 J}\Delta$. For each index $i$ take
\[
       Y_i=\operatorname{Re}\sum_{\rho:\,i(\rho)=i}
                                   b_\rho \mathcal Y_\rho .
\]
The factors $\xi_{i,b}$ are real, so taking real parts cannot
increase the residual norm. The vanishing and size bounds in
\eqref{eq:harmonic} follow from \eqref{eq:leading} and the
polynomial number of summands. In each copy the weighted mean
of the squared time errors at the centres is at most $B\Delta^2$.
Moving from a centre to any point of its cap changes the time
signal by at most $C\epsilon\e^{C J}$ in $L^2(0,\infty)$,
by \eqref{eq:harmonic}, the bounds on $\xi_{i,b}$ and
$\|\e^{-\mu_i t}\|_2=(2\mu_i)^{-1/2}$. This is $o(\Delta)$
by the hypothesis on $\epsilon$. Averaging with the chosen
weights gives \eqref{eq:distance} after decreasing its constant
$c$, since $J/\Lambda\to\infty$.
\end{proof}